\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage[margin=27mm]{geometry}
\usepackage{needspace}
\usepackage{hyperref}
\hypersetup{pdfborder={0 0 0},pdftitle={Complemented translation-invariant subspaces of Lp on compact abelian groups}}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}

\theoremstyle{plain}
\newcommand{\N}{\mathbb N}
\newcommand{\K}{\mathbb K}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cc}{\mathfrak c}
\newcommand{\Id}{I}
\newcommand{\comp}{\mathrel{\stackrel{c}{\hookrightarrow}}}
\newcommand{\one}{\mathbf 1}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\B}{\mathcal L}
\newcommand{\F}{\mathcal F}
\newcommand{\I}{\mathcal I}
\newcommand{\Ainf}{[\N]^\infty}
\newcommand{\norm}[1]{\left\|#1\right\|}

\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ran}{ran}
\newcommand{\byref}[1]{\overset{\text{\eqref{#1}}}{\le}}
\newcommand{\eqby}[1]{\overset{\text{\eqref{#1}}}{=}}
\newcommand{\opnorm}[3]{\left\|#1\right\|_{#2\to #3}}

\title[Complemented translation-invariant subspaces of $L_p$]{Complemented translation-invariant subspaces of $L_p$ on compact abelian groups}

\author[G. Cai]{Gang Cai}
\address[G. Cai]{School of Mathematical Sciences, Chongqing Normal University, Chongqing 401331, China}
\email{caigang-aaaa@163.com}

\author[L.Sun]{Longfa Sun}
\address[L. Sun]{Hebei Key Laboratory of Physics and Energy Technology, School of Mathematics and Physics, North China Electric Power University, Baoding 071003, China}
\email{sun.longfa@ncepu.edu.cn}

\thanks{This work is supported by the National Natural Science Foundation of China (Grant No. 12571141), and the Natural Science Foundation of Chongqing (Grant No. CSTB2026NSCQ-GPX308) and the Fundamental Research Funds for the Central Universities (Grant No. 2025MS178).}

\date{}
\ifcsname subjclassname@2020\endcsname\else
  \expandafter\def\csname subjclassname@2020\endcsname{\textup{2020} Mathematics Subject Classification}
\fi

\begin{document}
\begin{abstract}
Let $G$ be an infinite compact abelian group. We show that, for
every $1<p<\infty$ with $p\ne2$, $L_p(G)$ contains a continuum of
pairwise nonisomorphic complemented translation-invariant subspaces.
This answers a question of Pe\l czy\'nski and Problems~6.9 and~6.10
in Schechtman's ICM survey. More precisely, we construct
pairwise disjoint countably infinite symmetric sets
$\Lambda_n\subseteq\widehat G$. For $A\subseteq\N$, let $P_A$ be
the Fourier projection associated with $\bigcup_{n\in A}\Lambda_n$
and put $X_A^p=P_A L_p(G)$. For each $1<p<\infty$, the projections
$P_A$ are uniformly bounded on $L_p(G)$ as $A$ varies. For $p\ne2$
and infinite $A,B\subseteq\N$, the space $X_A^p$ is isomorphic to a
complemented subspace of $X_B^p$ if and only if $A\setminus B$ is
finite. Moreover, $X_A^p$ and $X_B^p$ are isomorphic if and only
if $A\triangle B$ is finite.
\end{abstract}

\maketitle
\section{Introduction}\label{sec:intro}
Let $1<p<\infty$, $p\ne2$. How many isomorphism classes of
infinite-dimensional complemented subspaces of $L_p(0,1)$ are
there? For an infinite compact abelian group $G$, we ask the same
question for $L_p(G)$ with the additional requirement that the
subspaces be translation invariant.

Throughout, the scalar field $\K$ is either $\mathbb R$ or $\mathbb C$.
We write $\N=\{1,2,\ldots\}$ and $\cc=2^{\aleph_0}$.

\subsection{Three questions on complemented subspaces}
For $1<p<\infty$, let $\mathfrak n_p$ denote the number of
isomorphism classes of infinite-dimensional complemented subspaces
of $L_p(0,1)$. Clearly, $\mathfrak n_2=1$. For $p\ne2$, Bourgain,
Rosenthal, and Schechtman \cite[Theorem~A]{BRS} constructed
$\aleph_1$ pairwise nonisomorphic complemented subspaces of $L_p(0,1)$.
Since $L_p(0,1)$ is separable, it has cardinality $\cc$ and each
of its closed subspaces is the closed linear span of a sequence.
Thus there are at most $\cc^{\aleph_0}$ such subspaces. Hence
\[
 \aleph_1\le\mathfrak n_p\le\cc^{\aleph_0}=\cc\qquad(p\ne2).
\]
Under the continuum hypothesis these bounds coincide. Bourgain,
Rosenthal, and Schechtman \cite[p.~193, footnote]{BRS} asked whether
the upper bound is attained. Schechtman restated the question in
his ICM survey.
\begin{problem}\label{prob:count}
\cite[Problem~6.9]{S} Let $1<p<\infty$, $p\ne2$. Does $L_p(0,1)$
contain a continuum of mutually nonisomorphic complemented subspaces?
\end{problem}

Let $G$ be a compact abelian group equipped with normalized Haar
measure. A subspace $X$ of $L_p(G)$ is \emph{translation invariant}
if $f(\cdot+y)\in X$ for every $f\in X$ and $y\in G$.

Bourgain, Rosenthal, and Schechtman \cite[pp.~226--227]{BRS} showed
that their spaces can be realized as closed linear spans of Walsh
characters on $\{-1,1\}^{\N}$. Since every translate of a character
is a scalar multiple of that character, these subspaces are translation
invariant. See also Bourgain \cite{B}. Although $\{-1,1\}^{\N}$ and
the circle $\T=\mathbb R/\mathbb Z$ are isomorphic as probability spaces
modulo null sets, a measure space isomorphism need not intertwine
the two translation actions. Thus the Walsh construction leaves
open the following question, restated by Schechtman.
\begin{problem}\label{prob:circle}
\cite[Problem~6.10]{S} Let $1<p<\infty$, $p\ne2$. Does $L_p(\T)$
contain uncountably many mutually nonisomorphic complemented
translation-invariant subspaces?
\end{problem}
The following question of Pe\l czy\'nski, recorded
by Bourgain, Rosenthal, and Schechtman, reduces
to Problem~\ref{prob:circle} when $G=\T$.
\begin{problem}\label{prob:pelczynski}
\cite[p.~227, Problem~2]{BRS} Let $G$ be an infinite compact abelian
group and let $1<p<\infty$, $p\ne2$. Does $L_p(G)$ contain
uncountably many mutually nonisomorphic complemented
translation-invariant subspaces?
\end{problem}

The following example illustrates the distinction between
counting subspaces and counting their isomorphism classes in
Problem~\ref{prob:circle}. Fix $2<p<\infty$ and work over
$\mathbb C$. For $E\subseteq\Z$ and $2\le t<\infty$, let $H_t(E)$
denote the closed linear span in $L_t(\T)$ of the characters with frequencies in $E$.
Recall that $E$ is a $\Lambda(r)$-set, $2<r<\infty$, if
$H_r(E)=H_2(E)$. By Bourgain's theorem \cite[Theorem~2]{BL}, for
each $p\le r<\infty$ there is a $\Lambda(r)$-set $E_r$ which is
not a $\Lambda(s)$-set for any $s>r$. If $r<s$, then $E_s$ is a
$\Lambda(s)$-set whereas $E_r$ is not, so $E_r\ne E_s$. Moreover,
each $E_r$ is infinite, since a finite set is a $\Lambda(s)$-set
for every $s>2$.

The inclusions $L_r(\T)\subseteq L_p(\T)\subseteq L_2(\T)$ are
continuous, and hence
\[
 H_r(E_r)\subseteq H_p(E_r)\subseteq H_2(E_r)=H_r(E_r).
\]
Thus the inclusion of $H_p(E_r)$ into $H_2(E_r)$ is a bounded
bijection between Banach spaces. By the bounded inverse theorem,
$\|g\|_p\le C_{p,E_r}\|g\|_2$ for every $g\in H_2(E_r)$. If $Q_r$
is the orthogonal projection of $L_2(\T)$ onto $H_2(E_r)$, then
\[
 \|Q_r f\|_p\le C_{p,E_r}\|Q_r f\|_2\le C_{p,E_r}\|f\|_2
             \le C_{p,E_r}\|f\|_p,\qquad f\in L_p(\T).
\]
Since $Q_r$ fixes $H_p(E_r)$, its restriction to $L_p(\T)$ is a
bounded projection onto this space. The spaces $H_p(E_r)$ are
translation invariant, since each character is an eigenvector
of every translation. They are pairwise distinct, since a character
with frequency outside $E_r$ is orthogonal to $H_2(E_r)$.
Thus we obtain a continuum of distinct complemented translation-invariant
subspaces of $L_p(\T)$, all isomorphic to $\ell_2$ because each
$H_2(E_r)$ has a countably infinite orthonormal basis.

\subsection{Main results}
We answer Problems~\ref{prob:count}--\ref{prob:pelczynski} in the
affirmative. In fact, for every infinite compact abelian group $G$ and
every $1<p<\infty$, $p\ne2$, we obtain a continuum of pairwise nonisomorphic
complemented translation-invariant subspaces of $L_p(G)$. We construct
a family of Fourier projections indexed by the subsets of $\N$.
Their frequency sets are independent of $p$. For $p\ne2$ and infinite
index sets, we characterize both complemented embeddability and
isomorphism of the corresponding ranges.

For Banach spaces $E$ and $F$, let $\B(E,F)$ denote the space of
bounded linear operators from $E$ to $F$. Write $\B(E)=\B(E,E)$ and
let $\Id_E$ denote the identity on $E$. We write $E\comp F$ if $E$
is isomorphic to a complemented subspace of $F$. Equivalently, there
exist $T\in\B(E,F)$ and $R\in\B(F,E)$ such that $RT=\Id_E$.
Indeed, if $RT=\Id_E$, then $\|x\|\le\|R\|\|Tx\|$ for every $x\in E$,
so $T$ is an isomorphic embedding. Moreover, $TR$ maps $F$ into
$T(E)$ and fixes every vector in $T(E)$, so it is a projection onto
$T(E)$. Conversely, if $T$ maps $E$ isomorphically onto the range
of a projection $P$ on $F$, we may take $R=T^{-1}P$.
In particular, complemented embeddability is transitive. Indeed,
if $H$ is a Banach space, $RT=\Id_E$, and bounded operators
$S:F\to H$ and $V:H\to F$ satisfy
$VS=\Id_F$, then $(RV)(ST)=R(VS)T=RT=\Id_E$.

Let $\widehat G$ be the dual group of $G$. For $\gamma\in\widehat G$
write $\chi_\gamma$ for the corresponding character and
$\widehat f(\gamma)=\int_G f\overline{\chi_\gamma}$ for $f\in L_1(G)$.
We use complex characters even when $\K=\mathbb R$. For
$\Lambda\subseteq\widehat G$, assumed symmetric when $\K=\mathbb R$,
put
\[
 L_p(G;\Lambda)=\{f\in L_p(G):\supp\widehat f\subseteq\Lambda\}
\]
and define the Fourier projection $\Pi_\Lambda$ on trigonometric
polynomials by
\[
 \widehat{\Pi_\Lambda f}(\gamma)=\one_\Lambda(\gamma)\widehat f(\gamma),
 \qquad \gamma\in\widehat G.
\]
Whenever $\Pi_\Lambda$ extends to a bounded operator on $L_p(G)$, we
use the same notation for its extension.

Denote by $\Ainf$ the family of infinite subsets of $\N$. For
$A,B\subseteq\N$ write
\[
 A\subseteq^*B\quad\Longleftrightarrow\quad |A\setminus B|<\infty,
 \qquad
 A=^*B\quad\Longleftrightarrow\quad |A\triangle B|<\infty.
\]
Our main result is the following.
\begin{theorem}\label{main}
Let $G$ be an infinite compact abelian group. There exist pairwise
disjoint countably infinite symmetric sets
$\Lambda_n\subseteq\widehat G\setminus\{0\}$, $n\in\N$, satisfying the
following conditions. For $A\subseteq\N$, put
\[
 \Lambda(A)=\bigcup_{n\in A}\Lambda_n,\qquad
 P_A=\Pi_{\Lambda(A)},\qquad X_A^p=L_p(G;\Lambda(A)).
\]
\begin{enumerate}
\item For every $1<p<\infty$,
\begin{equation}\label{main:proj}
 \sup_{A\subseteq\N}\opnorm{P_A}{L_p(G)}{L_p(G)}<\infty.
\end{equation}
\item For every $1<p<\infty$, $p\ne2$, and $A,B\in\Ainf$,
\begin{align}
 X_A^p\comp X_B^p &\quad\Longleftrightarrow\quad A\subseteq^*B,
                                                     \label{main:ord}\\
 X_A^p\simeq X_B^p &\quad\Longleftrightarrow\quad A=^*B.
                                                     \label{main:iso}
\end{align}
\end{enumerate}
\end{theorem}

Thus, for infinite $A$ and $B$ and $1<p<\infty$, $p\ne2$,
inclusion and equality modulo finite sets characterize complemented
embeddability and isomorphism, respectively. In \eqref{main:ord}
neither the embedding nor the projection onto its range is required
to commute with translations.

We recall why \eqref{main:proj} implies that $X_A^p$ is a complemented
translation-invariant subspace of $L_p(G)$. The characters separate points of $G$
\cite{Ru}. By the Stone--Weierstrass theorem and regularity of Haar
measure, trigonometric polynomials are dense in $L_s(G)$ for
$1\le s<\infty$. The real case follows by taking real parts.
If $\Lambda=-\Lambda$, then $\Pi_\Lambda$ commutes with complex
conjugation on polynomials. Suppose that $\Pi_\Lambda$ extends
boundedly to $L_p(G)$, where $1\le p<\infty$. Since
$|\widehat f(\gamma)|\le\|f\|_1\le\|f\|_p$, its defining multiplier
identity holds for every $f\in L_p(G)$ by density.

Recall that the Fourier coefficients of $f\in L_1(G)$ determine
$f$ up to equality almost everywhere. Indeed, if they all vanish,
the functional $g\mapsto\int_G fg$ vanishes on trigonometric
polynomials and hence on $C(G)$ by uniform density. Uniqueness of
the representing measure gives $f=0$ almost everywhere. Thus, if
$\Pi_\Lambda$ is also bounded on $L_s(G)$ with $1\le s<\infty$,
the two extensions agree on $L_p(G)\cap L_s(G)$.

The multiplier identity shows that $\Pi_\Lambda f\in L_p(G;\Lambda)$
for every $f\in L_p(G)$. If $f\in L_p(G;\Lambda)$, then $\Pi_\Lambda f$
and $f$ have the same Fourier coefficients, so $\Pi_\Lambda f=f$.
Moreover, $\Pi_\Lambda$ commutes with translations on trigonometric
polynomials and hence on $L_p(G)$. Taking $\Lambda=\Lambda(A)$ gives
the assertion about $X_A^p$.

For $G=\T$ and $1<p<\infty$, $p\ne2$, we can interpret
\eqref{main:iso} in terms of the classification of closed subspaces
of $L_p(\T)$ up to isomorphism. Equip $\{0,1\}^{\N}$ with the
product topology and write $\sigma\,E_0\,\tau$ if $\sigma_n=\tau_n$
for all but finitely many $n$. For background
on $E_0$ and Borel reducibility, see Ferenczi and Rosendal
\cite[pp.~260--262]{FR} and Cuellar Carrera, de Rancourt, and
Ferenczi \cite[pp.~3540--3541]{CRF}. For $\sigma\in\{0,1\}^{\N}$ put
\[
 B_\sigma=\{2n:n\in\N\}\cup\{2n-1:n\in\N,\ \sigma_n=1\},
 \qquad \Psi(\sigma)=X_{B_\sigma}^p .
\]
Each $B_\sigma$ is infinite, and
$B_\sigma\triangle B_\tau=\{2n-1:\sigma_n\ne\tau_n\}$. Hence
\[
 \sigma\,E_0\,\tau
 \quad\Longleftrightarrow\quad B_\sigma=^*B_\tau
 \quad\overset{\text{\eqref{main:iso}}}{\Longleftrightarrow}\quad
 \Psi(\sigma)\simeq\Psi(\tau).
\]

It remains to check that $\Psi$ is Borel. The Effros Borel
structure on the closed subspaces of $L_p(\T)$ is generated by
the sets $\{X:X\cap U\ne\varnothing\}$, where $U$ is open in
$L_p(\T)$. Let $\mathcal P$ be the set of trigonometric polynomials
over the scalar field under consideration. Since $P_{B_\sigma}$ is
a bounded projection onto $\Psi(\sigma)$ and $\mathcal P$ is dense
in $L_p(\T)$, the set $P_{B_\sigma}(\mathcal P)$ is dense in
$\Psi(\sigma)$. Thus, for each open set $U\subseteq L_p(\T)$,
\[
 \{\sigma:\Psi(\sigma)\cap U\ne\varnothing\}
 =\bigcup_{f\in\mathcal P}\{\sigma:P_{B_\sigma}f\in U\}.
\]
For fixed $f\in\mathcal P$, only finitely many of the disjoint
sets $\Lambda_n$ meet $\supp\widehat f$. In fact, $P_{B_\sigma}f$
depends on $\sigma$ only through those $\sigma_j$ for which
$\Lambda_{2j-1}$ meets $\supp\widehat f$, since $B_\sigma$ contains all even indices.
Each set on the right is therefore open, and so is their union.
Hence $\Psi$ is a Borel reduction of $E_0$ to isomorphism of closed
subspaces of $L_p(\T)$. Every subspace in its image is complemented
and translation invariant.

We now return to an arbitrary infinite compact abelian group $G$.
Applying \eqref{main:ord} to an almost disjoint family of infinite
subsets of $\N$ gives the following answers to the three questions.

\begin{corollary}\label{cardinality}
For $1<p<\infty$, $p\ne2$, one has $\mathfrak n_p=\cc$.
For every infinite compact abelian group $G$, there are
$\cc$ complemented translation-invariant subspaces of $L_p(G)$,
no two of which admit a complemented embedding in either direction.
\end{corollary}
\begin{proof}
Fix an injection $\rho:\bigcup_{k\ge1}\{0,1\}^k\to\N$. For
$\sigma\in\{0,1\}^{\N}$ let $\sigma|_k$ denote its first $k$ terms
and put
\[
 A_\sigma=\{\rho(\sigma|_k):k\ge1\}.
\]
Let $\sigma,\tau\in\{0,1\}^{\N}$, $\sigma\ne\tau$, and set
$j=\min\{k:\sigma_k\ne\tau_k\}$. Since $\rho$ is one-to-one,
\[
 \rho(\sigma|_k)=\rho(\tau|_l)
 \quad\Longleftrightarrow\quad k=l<j.
\]
Hence $|A_\sigma\cap A_\tau|=j-1$. Both sets are infinite, so
$A_\sigma\not\subseteq^*A_\tau$ and $A_\tau\not\subseteq^*A_\sigma$.
By \eqref{main:ord}, neither $X_{A_\sigma}^p$ nor $X_{A_\tau}^p$
is isomorphic to a complemented subspace of the other.

To see that $X_{A_\sigma}^p$ is infinite dimensional over either
scalar field, choose a sequence $(\gamma_k)_{k\ge1}$ in $\Lambda(A_\sigma)$
such that the sets $\{\gamma_k,-\gamma_k\}$ are pairwise disjoint.
This is possible since $\Lambda(A_\sigma)$ is infinite. The functions
$\Rea\chi_{\gamma_k}=(\chi_{\gamma_k}+\chi_{-\gamma_k})/2$ belong
to $X_{A_\sigma}^p$. Suppose that a finite linear combination of these functions
is zero. Since the frequency sets are pairwise disjoint, taking the Fourier
coefficient at $\gamma_k$ gives $c_k\widehat{\Rea\chi_{\gamma_k}}(\gamma_k)=0$,
where $c_k$ is the coefficient of $\Rea\chi_{\gamma_k}$. The second factor is
$1$ if $\gamma_k=-\gamma_k$ and $1/2$ otherwise. Hence $c_k=0$ for every $k$.

As $|\{0,1\}^{\N}|=\cc$, this proves the second assertion and
answers \mbox{Problems}~\ref{prob:circle} and~\ref{prob:pelczynski}.
Taking $G=\T$ and using the isometry between $L_p(\T)$ and $L_p(0,1)$
gives $\mathfrak n_p\ge\cc$. The reverse inequality follows from
separability, as observed above. This answers Problem~\ref{prob:count}.
\end{proof}

For $G=\T$, one may ask whether the projections in
\eqref{main:proj} can all be chosen to have norm one when nonzero,
or whether they can all be bounded on $L_1(\T)$ as well.
In the complex case either requirement leaves only countably
many possibilities. Indeed, fix $1<p<\infty$, $p\ne2$, and let
$\varnothing\ne\Lambda\subseteq\mathbb Z$. By
\cite[Theorem~1.1]{BOS}, $\Pi_\Lambda$ is contractive on $L_p(\T)$
if and only if $\Lambda$ is a coset of a subgroup of $\mathbb Z$.

Now suppose that $\Pi_\Lambda$ is bounded on $L_1(\T)$. If $K_n$
is the $n$th Fej\'er kernel, then $\|K_n\|_1=1$, so the measures
$(\Pi_\Lambda K_n)\,dt$ are bounded in $C(\T)^*$. Since $C(\T)$ is
separable, a subsequence converges in the weak$^*$ topology to
a measure $\mu$. For $k\in\mathbb Z$ we have
$\widehat\mu(k)=\one_\Lambda(k)$, since $\widehat K_n(k)\to1$.
Thus $\mu*\mu=\mu$ by uniqueness of Fourier coefficients.
By the idempotent theorem, $\Lambda$ belongs to the coset ring of
$\mathbb Z$. This case is due to Helson. For the general theorem
of Cohen \cite{Co} and its quantitative version, see Green and
Sanders \cite[Theorems~1.1 and~1.2]{GS}. Since the cosets of
subgroups of $\mathbb Z$ form a countable family, the ring they
generate is countable. On the other hand, the sets $\Lambda(A)$
in Theorem~\ref{main} are distinct for distinct $A\subseteq\N$.

\subsection{Outline of the proof}
We first treat the case $2<p<\infty$ and put $1/r=1/2-1/p$.
The main difficulty in proving \eqref{main:ord} is to
show that $A\setminus B$ is finite whenever $X_A^p$ is
isomorphic to a complemented subspace of $X_B^p$. We
reduce this question to estimating the factorization
constants of the identity operators on certain matrix spaces.

Starting with Rosenthal's space $X_p$ \cite{R}, Schechtman
\cite{Sch} obtained a sequence of pairwise nonisomorphic complemented
subspaces of $L_p(0,1)$ by taking successive tensor powers of $X_p$.
For the definition of the tensor product and a description of this
construction, see also Johnson, Phillips, and Schechtman
\cite[pp.~9--10]{JPS}. We work with the matrix norm associated with
the second tensor power $X_p\otimes X_p$. In Section~\ref{sec:model}
we restrict the support of the matrices to the edges of certain
bipartite graphs. This gives a sequence of spaces $E_n$ and, for
each $A\in\Ainf$, a space $Y_p(A)$. For
$n\in A$, the space $E_n$ is isometric to the range of a contractive
coordinate projection on $Y_p(A)$.

For $A\in\Ainf$, let $\gamma_n(A)$ be the infimum of $\|R\|\|T\|$
over all bounded operators $T:E_n\to Y_p(A)$ and $R:Y_p(A)\to E_n$
such that $RT=\Id_{E_n}$.
Combining the coordinate projections with Proposition~\ref{quant},
we obtain
\[
 \gamma_n(A)=
 \begin{cases}
  1,&n\in A,\\
  n^{1/r}+o(1),&n\notin A,
 \end{cases}
\]
where the error tends to zero uniformly in $A$ as $n\to\infty$.
Suppose that $A,B\in\Ainf$ and $Y_p(A)\comp Y_p(B)$. For $n\in A$
we compose the coordinate embedding and projection with a fixed
factorization of $\Id_{Y_p(A)}$ through $Y_p(B)$. The resulting
factorizations of $\Id_{E_n}$ through $Y_p(B)$ give
$\sup_{n\in A}\gamma_n(B)<\infty$. The estimate above then forces
$A\setminus B$ to be finite.
Conversely, if $A\setminus B$ is finite, then $A\cap B$ is infinite.
The subspace supported on any nonempty finite set of levels is
isomorphic to $\ell_2$. We may therefore absorb the levels in
$A\setminus B$ into a single level of $A\cap B$. This gives
$Y_p(A)\simeq Y_p(A\cap B)\comp Y_p(B)$. If $A\triangle B$ is
finite, the same argument gives $Y_p(B)\simeq Y_p(A\cap B)$ as well.

To prove the lower bound, let $n\notin A$ be sufficiently large
and consider a factorization $RT=\Id_{E_n}$ through $Y_p(A)$.
By rescaling we may assume that $\|T\|=1$. We may also assume
that $\|R\|\le n^{1/r}$, since otherwise the lower bound is immediate.
The columns of the graph defining $E_n$ are indexed by pairs
$(a,j)$ with $j\in\N$. For each fixed $a$, the columns $(a,j)$,
$j\in\N$, are incident to the same $m=m_n$ rows.
For all but finitely many source rows $i$, Lemma~\ref{loc}
provides a finite set $U_i$ of target rows. Denote the corresponding
coordinate projection by $P_{U_i}$. For each $a$ the lemma also gives
a nonempty finite set $J(a)$ such that, for every nonexceptional row
$i$ incident to the columns $(a,j)$, the real parts of the $(i,a,j)$-diagonal
coefficients of $RP_{U_i}T$ have average at least $1-\eta$ over
$j\in J(a)$, where $\eta=2^{-n/(2pr)}$. By Lemma~\ref{ram} we can
choose $a$ so that all $m$ rows are nonexceptional and the corresponding
sets $U_i$ are pairwise disjoint. The lemma also bounds the number of
rows in their union incident to any given target column.
Since the same $J(a)$ works for all $m$ rows, we can sum over the
rows before choosing a single $j$ for which the sum is at least
$(1-\eta)m$. In Section~\ref{sec:sep} we use these estimates to obtain
$\|R\|\|T\|\ge(1-\eta)n^{1/r}$.

For the upper bound we use a
single level $l\in A$ with $l>n$. We replace each entry of a source
matrix by a constant square block at level $l$. Blocks from the
same source row use the same target rows, whereas distinct blocks
use disjoint sets of target columns. Averaging over each block
gives a contractive projection onto the range of this embedding.
The factor $n^{1/r}$ comes from applying H\"older's inequality to the
$m_n$ entries in each source column, since $\delta_n m_n^{1/r}=n^{1/r}$.

It remains to realize $Y_p(A)$, up to isomorphism, as a complemented
translation-invariant subspace of $L_p(G)$. We first carry out the construction
for two classes of product groups in Section~\ref{sec:product}. In
Section~\ref{sec:transfer} we pass to an arbitrary $G$, treating separately
the cases in which $\widehat G$ has bounded and unbounded exponent.
The frequency sets are independent of $p$. Thus for $1<p<2$ we
can use the same multiplier on $L_p(G)$ and $L_{p'}(G)$, where
$1/p+1/p'=1$. The symmetry of $\Lambda(A)$ allows us to identify
$(X_A^p)^*$ with $X_A^{p'}$ under the bilinear integral pairing.
The result for $1<p<2$ then follows by duality.

Finally, in Section~\ref{sec:ideals} we show that, for
$2<p<\infty$, $X_A^p$ embeds into $X_B^p$ for every
$A,B\in\Ainf$. Thus the assumption in \eqref{main:ord} that
the range of the embedding be complemented is essential. For
$1<p<2$, $X_A^p$ is isomorphic to a quotient of $X_B^p$. We also characterize
the projections $P_A$ that belong to the closed two-sided
ideal generated by a given subfamily of these projections.
\section{Matrix spaces associated with bipartite graphs}\label{sec:model}

We begin with the matrix spaces used in the proof of
Theorem~\ref{main}. Throughout Sections~\ref{sec:model}--\ref{sec:sep}
we assume that
\[
                   2<p<\infty,\qquad \frac1r=\frac12-\frac1p .
\]
For a finite or countable set $I$, we write $\|\cdot\|_s$ for the
norm on $\ell_s(I)$ when $I$ is clear from the context. For
$a,b\ge0$, we write $a\lesssim_p b$ if $a\le Cb$ for some constant
$C$ depending only on $p$, and $a\asymp_p b$ if both $a\lesssim_p b$
and $b\lesssim_p a$. We use the same convention for other subscripts.

\medskip
Let $L\subseteq\N$. For each $l\in L$, fix a bipartite graph
$\mathcal G_l\subseteq I_l\times J_l$ with countable vertex sets and a weight
$0<\lambda_l\le1$. We regard the elements of $I_l$ as rows and
those of $J_l$ as columns. An array $z=(z_{luv})$ on the edges
is extended by zero whenever $(u,v)\notin \mathcal G_l$. Let $Y$ be the
completion of the finitely supported arrays in the following norm.
\begin{equation}\label{ynorm}
 \begin{aligned}
 b(z)_{lu}&=\lambda_l\Big(\sum_v|z_{luv}|^2\Big)^{1/2},\qquad
 c(z)_{lv}=\lambda_l\Big(\sum_u|z_{luv}|^2\Big)^{1/2},\\
 H(z)&=\left(\sum_{l,u,v}\lambda_l^4|z_{luv}|^2\right)^{1/2},\\
 \|z\|_Y&=\max\{\|z\|_p,\|b(z)\|_p,\|c(z)\|_p,H(z)\}.
 \end{aligned}
\end{equation}
We refer to the four terms in the maximum as the edge, row, column,
and global norms, respectively. In particular, the global norm is a
single Hilbert space norm involving all levels.
For $S\subseteq\{(l,u):l\in L,\ u\in I_l\}$, put
\[
 S_l=\{u:(l,u)\in S\},\qquad (P_Sz)_{luv}=\one_S(l,u)z_{luv}.
\]
Every coordinate restriction is contractive. We identify $Y$ with
the space of all arrays for which the maximum in \eqref{ynorm} is
finite. Indeed, let $(z_j)$ be a Cauchy sequence of finitely supported
arrays. Since the edge norm dominates the modulus of every entry,
$(z_j)$ has a coordinatewise limit $z$. Given $\epsilon>0$, choose
$j_0$ so that $\|z_j-z_k\|_Y\le\epsilon$ for $j,k\ge j_0$. Fix
$j\ge j_0$. For each of the four expressions $\nu$ in \eqref{ynorm},
Fatou's lemma gives
\[
 \nu(z_j-z)\le\liminf_{k\to\infty}\nu(z_j-z_k)\le\epsilon .
\]
For the row and column norms we apply Fatou's lemma first to the
inner sums of squares and then to the outer sums after raising the
inner sums to the power $p/2$. Thus $z$ has finite norm and $z_j\to z$ in that norm.
Conversely, if the maximum is finite, restrict $z$ to an increasing
sequence of finite sets exhausting the edges. The row and column
norms of the discarded entries tend to zero by dominated convergence,
with summable majorants $b(z)_{lu}^p$ and $c(z)_{lv}^p$ for the outer
sums. The same conclusion for the edge and global norms follows
directly from summability. In particular, if $y\in Y$ and
$|x|\le|y|$ coordinatewise, then $x\in Y$ and $\|x\|_Y\le\|y\|_Y$.

For a single graph $G$ with weight $0<\delta\le1$, write
$E=E(G,\delta)$. Then
\begin{equation}\label{norm}
 \|x\|_E=
 \max\left\{\|x\|_p,\
 \delta\left(\sum_i\Big(\sum_j |x_{ij}|^2\Big)^{p/2}\right)^{1/p},
 \ \delta\left(\sum_j\Big(\sum_i |x_{ij}|^2\Big)^{p/2}\right)^{1/p},
 \ \delta^2\|x\|_2\right\}.
\end{equation}
In particular $\delta^2\|x\|_2\le\|x\|_{E(G,\delta)}\le\|x\|_2$.
Indeed, $\|\cdot\|_p\le\|\cdot\|_2$ on sequences, and the
$\ell_2$-sum of the row norms, or of the column norms, is $\|x\|_2$
before multiplication by $\delta$. Thus the identity on finite arrays
extends to an isomorphism between $\ell_2(G)$ and $E(G,\delta)$.

The four terms in \eqref{norm} are the restrictions to the edges
of $G$ of the four terms in the usual matrix norm associated with
the tensor product of two Rosenthal spaces \cite[Section~1]{A}.
For a more general class of norms defined by partitions and weights,
see Alspach and Tong \cite{AT}.

For $M\subseteq\N$ and positive integers $d,m$, set
\begin{align*}
 [M]^d&=\{(i_1,\ldots,i_d)\in M^d:i_1<\cdots<i_d\},\\
 W_d(a)&=\{(a_t,\ldots,a_{t+d-1}):1\le t\le m\},
                                 \qquad a\in[M]^{d+m-1}.
\end{align*}
We call the members of $W_d(a)$ the consecutive $d$-windows of $a$.
The graph $G(d,m)$ has row set $[\N]^d$ and column set
$[\N]^{d+m-1}\times\N$. Its edge set is
\begin{equation}\label{graph}
 G(d,m)=\{(i,(a,j)):a\in[\N]^{d+m-1},\ i\in W_d(a),\ j\in\N\}.
\end{equation}
Thus each column $(a,j)$ contains exactly $m$ entries. Varying $j$
gives infinitely many columns with the same set of incident rows.
We write $e_{iaj}$ for the unit vector at $(i,(a,j))$ and $e_{iaj}^*$
for the corresponding coordinate functional.

For example, if $d=2$, $m=3$ and $a=(a_1,a_2,a_3,a_4)$, then the
admissible entries in the column $(a,j)$ are indexed by
$(a_1,a_2)$, $(a_2,a_3)$ and $(a_3,a_4)$, independently of $j$.

We now specify the graphs and weights at each level. Choose sequences
of positive integers $(N_n)_{n\ge1}$ and $(h_n)_{n\ge1}$ satisfying
\begin{equation}\label{growth}
 N_n\ge 2^{n^2},\quad h_n\ge N_n\quad(n\ge1),\qquad
 N_{n-1}/N_n\le 4^{1-n}\quad(n\ge2).
\end{equation}
In Section~\ref{sec:product} we use $N_n=2^{n^2}+1$, $h_n=2N_n$
in the first model and $N_n=q^{n^2}$, $h_n=\min\{q-1,2\}N_n$
for a fixed prime $q$ in the second. In the first case, for $n\ge2$,
\[
 \frac{N_{n-1}}{N_n}\le
 \frac{2\cdot 2^{(n-1)^2}}{2^{n^2}}=4^{1-n}.
\]
In the second case the ratio is $q^{1-2n}\le 2^{1-2n}<4^{1-n}$.
Thus both choices satisfy \eqref{growth}. Put
\begin{equation}\label{scales}
 \begin{gathered}
 \delta_n=N_n^{-1/r},\qquad m_n=nN_n,\qquad
 d_0=1,\qquad d_n=(d_{n-1}+1)m_n,\\
 G_n=G(d_n,m_n),\qquad E_n=E(G_n,\delta_n).
 \end{gathered}
\end{equation}
Thus
\begin{equation}\label{conditions}
 (\delta_n/\delta_{n-1})^r\le4^{1-n}\ (n\ge2),\qquad
 \delta_n m_n^{1/r}=n^{1/r},\qquad d_l>d_n m_l\ (l>n).
\end{equation}

Indeed, $\delta_n^r=1/N_n$ and $m_n/N_n=n$. Moreover, if $l>n$,
then $d_{l-1}\ge d_n$, and hence
$d_l=(d_{l-1}+1)m_l\ge(d_n+1)m_l>d_nm_l$.

Write $[h]=\{1,\ldots,h\}$. Replacing every vertex of $G_n$ by $h_n$
copies and every edge by the complete bipartite graph between the
two sets of copies gives the graph
\[
 \widetilde G_n=
 \{((u,\alpha),(v,\beta)):(u,v)\in G_n,\ \alpha,\beta\in[h_n]\}.
\]
For $A\subseteq\N$ let $Y_p(A)$ be the space in \eqref{ynorm}
with $L=A$, $\mathcal G_l=\widetilde G_l$ and $\lambda_l=\delta_l$.
For each $n\in A$ we have maps
\begin{equation}\label{coordinate}
 \iota_n:E_n\to Y_p(A),\quad \rho_n:Y_p(A)\to E_n,\quad
 \rho_n\iota_n=\Id_{E_n},\quad \|\rho_n\|=\|\iota_n\|=1 .
\end{equation}
Indeed, $\iota_n$ places each entry at level $n$ on the edge joining
the first copies of its endpoints and sets all other entries equal
to zero. The map $\rho_n$ reads off precisely these entries.
The first map preserves each of the four norms in \eqref{ynorm}
and the second is contractive in each of them. Since
$\rho_n\iota_n=\Id_{E_n}$, both maps have norm one.

Unless otherwise specified, $(\varepsilon_j)$ denotes a sequence of
independent random variables with
$\mathbb P(\varepsilon_j=1)=\mathbb P(\varepsilon_j=-1)=1/2$.
We write $\E_\varepsilon$ for expectation with respect to these signs.
In Section~\ref{sec:loc} we shall use the following square function
estimate. It is important here that the lower estimate holds with
constant one.

\begin{lemma}\label{square}
There is a constant $C_p$ depending only on $p$ such that for every
$z_1,\ldots,z_k\in Y$, with $Z=(\sum_{j=1}^k|z_j|^2)^{1/2}$
defined coordinatewise, we have
\begin{equation}\label{sq}
   \|Z\|_Y
   \le\left(\E\Big\|\sum_{j=1}^k\varepsilon_j z_j\Big\|_Y^p\right)^{1/p}
   \le C_p\|Z\|_Y .
\end{equation}
\end{lemma}
\begin{proof}
Put $S=\sum_{j=1}^k\varepsilon_jz_j$. Since
$0\le Z\le\sum_{j=1}^k|z_j|$, we have $Z\in Y$. Let
\[
 \nu_1(z)=\|z\|_p,\quad \nu_2(z)=\|b(z)\|_p,\quad
 \nu_3(z)=\|c(z)\|_p,\quad \nu_4(z)=H(z).
\]
For each $i$ we write $\nu_i$ as an $\ell_p$-sum of Hilbert space
norms. For $i=1,2,3$, let $(A_tz)_t$ consist, respectively, of the
individual entries of $z$, the rows multiplied by $\lambda_l$, or
the columns multiplied by $\lambda_l$, where $l$ is the level of
the row or column. For $i=4$ there is just one vector,
$(\lambda_l^2z_{luv})_{l,u,v}$. In each case we have
\[
 \nu_i(z)^p=\sum_t\|A_tz\|_2^p,\qquad
 \|A_tZ\|_2^2=\sum_{j=1}^k\|A_tz_j\|_2^2 .
\]
For example, for $i=2$ and $t=(l,u)$, the second equality follows from
\[
 \|A_t Z\|_2^2
 =\lambda_l^2\sum_v\sum_{j=1}^k|(z_j)_{luv}|^2
 =\sum_{j=1}^k\lambda_l^2\sum_v|(z_j)_{luv}|^2.
\]
For fixed $t$ write $y_j=A_tz_j$. For $1\le j,l\le k$, we have
\begin{equation}\label{signs}
 \E_\varepsilon(\varepsilon_j\varepsilon_l)
 =\frac1{2^k}\sum_{\omega\in\{-1,1\}^k}\omega_j\omega_l
 =\begin{cases}1,&j=l,\\0,&j\ne l.\end{cases}
\end{equation}
Hence
\begin{align*}
 \E_\varepsilon\|A_tS\|_2^2
 &=\E_\varepsilon\Big\|\sum_{j=1}^k\varepsilon_jy_j\Big\|_2^2\\
 &=\sum_{j,l=1}^k\E_\varepsilon(\varepsilon_j\varepsilon_l)
                         \langle y_j,y_l\rangle
 \eqby{signs}\sum_{j=1}^k\|y_j\|_2^2=\|A_tZ\|_2^2 .
\end{align*}
Since $p>2$, it follows that
$\|A_tZ\|_2^2\le(\E_\varepsilon\|A_tS\|_2^p)^{2/p}$.
Conversely, writing $y_j=(y_j(b))_b$, we have
\begin{align*}
 \left(\E_\varepsilon\|A_tS\|_2^p\right)^{2/p}
 &=\left\|\sum_b\Big|\sum_j\varepsilon_j y_j(b)\Big|^2
                                      \right\|_{L_{p/2}}\\
 &\overset{\text{Minkowski}}{\le}
      \sum_b\Big\|\sum_j\varepsilon_j y_j(b)\Big\|_{L_p}^2\\
 &\overset{\text{Khintchine}}{\le}
      K_p^2\sum_b\sum_j |y_j(b)|^2=K_p^2\|A_tZ\|_2^2 .
\end{align*}
For infinitely many coordinates, we first apply Minkowski's inequality
to finite sums and then pass to the limit by monotone convergence.
The same constant $K_p\ge1$ works over both scalar fields.
Indeed, for a complex random variable $X$,
$\|X\|_p^2\le\|\Rea X\|_p^2+\|\operatorname{Im} X\|_p^2$
by the triangle inequality in $L_{p/2}$. Applying the real scalar
inequality to both parts gives the estimate above. The same argument
applies to any finite family of vectors $y_j$ in a Hilbert space,
by taking coordinates in an orthonormal basis of their span.
Raising the estimates for $A_tS$ to the power $p/2$ and summing
over $t$, we obtain by Tonelli's theorem
\[
 \nu_i(Z)^p\le \sum_t\E_\varepsilon\|A_tS\|_2^p
 =\E_\varepsilon\nu_i(S)^p\le K_p^p\nu_i(Z)^p.
\]
Thus, by \eqref{ynorm},
\begin{align*}
 \|Z\|_Y^p
 &\le\max_{1\le i\le4}\E_\varepsilon\nu_i(S)^p
 \le\E_\varepsilon\|S\|_Y^p\\
 &\le\sum_{i=1}^4\E_\varepsilon\nu_i(S)^p
 \le K_p^p\sum_{i=1}^4\nu_i(Z)^p\le4K_p^p\|Z\|_Y^p.
\end{align*}
This proves \eqref{sq} with $C_p=4^{1/p}K_p$.
\end{proof}

\section{Localization of diagonal coefficients}\label{sec:loc}

Let $d,m$ be positive integers and put $E=E(G(d,m),\delta)$,
where $0<\delta\le1$. Let $Y$ be as in \eqref{ynorm}, with target
graphs $\mathcal G_l\subseteq I_l\times J_l$, $l\in L$. We assume
that each target column has only finitely many entries, that is,
\[
          |\{u:(u,v)\in\mathcal G_l\}|<\infty
                  \qquad(l\in L,\ v\in J_l).
\]
Suppose that $\Id_E$ factors through $Y$, say $RT=\Id_E$, and fix
$0<\eta<1$. The next lemma gives conditions under which, for all
but finitely many source rows $i$, one can restrict $Te_{iaj}$
to a finite set $U_i$ of target rows so that the real part of
the $(i,a,j)$-coordinate of $RP_{U_i}Te_{iaj}$ is at least $1-\eta$
on average over $j\in J(a)$. Here $J(a)$ is a finite set of
indices. We shall need $U_i$ to work for every $a$ with $i\in
W_d(a)$ and $J(a)$ to work for every nonexceptional $i\in W_d(a)$.

\begin{lemma}\label{loc}
Suppose that
\begin{equation}\label{factor}
 T\in\B(E,Y),\quad R\in\B(Y,E),\qquad RT=\Id_E,\quad
 \|T\|\le1,\quad \|R\|\le K .
\end{equation}
Let $C_p$ be as in \eqref{sq}. For $0<\eta<1$ and $0<\tau\le1$ assume
\begin{equation}\label{precision}
 D=C_pK,\qquad D(4^{1/p}\tau^{2/r}+3\delta)\le\eta/2 .
\end{equation}
Set
\[
 x_{iaj}=Te_{iaj},\qquad s_l=(\delta/\lambda_l)^r,\qquad
 B=\tau^{-p}\big\lceil(2D/\eta)^r\big\rceil .
\]
There exist a cofinite subset $I_0\subseteq[\N]^d$, finite sets of
target rows $U_i$ for $i\in I_0$, and sets $J(a)\subseteq\N$ of
cardinality $N=\lceil(2/\delta^2)^r\rceil$ for $a\in[\N]^{d+m-1}$
such that
\begin{align}
 \sup_{i\in I_0}\sum_{l\in L}|(U_i)_l|/s_l&\le B, \label{budget}\\
 \#\{i\in I_0:U_i\cap F\ne\varnothing\}&<\infty
                 \quad(F\text{ a finite set of target rows}).\label{escape}
\end{align}
For $a\in[\N]^{d+m-1}$ and $i\in W_d(a)\cap I_0$,
\begin{align}
 \sup_{j\in\N} H(x_{iaj})&\le2\delta^2,\label{global}\\
 \frac1{|J(a)|}\sum_{j\in J(a)}
        \Rea e_{iaj}^* R P_{U_i} x_{iaj}&\ge1-\eta .\label{trace}
\end{align}
\end{lemma}
\begin{proof}
By \eqref{factor}, $1=\|RT\|\le\|R\|\|T\|\le K$. We use the
constant $C_p=4^{1/p}K_p$ from the proof of Lemma~\ref{square}.
In particular, $D\ge1$ and $B\ge1$. We shall first control the
global norm and the contribution of any prescribed finite set of
target rows, uniformly over the entries of a source row.

Fix a finite set $F$ of target rows. We claim that
\begin{equation}\label{avoid}
 \sup_{a,j:\ i\in W_d(a)}
 \max\{H(x_{iaj}),\|\one_F b(x_{iaj})\|_p\}\le2\delta^2
\end{equation}
for all but finitely many $i$. Suppose to the contrary that the set
$\mathcal I$ of rows for which \eqref{avoid} fails is infinite. Assume
that we have chosen $(i_t,a_t,j_t)$, $1\le t<k$, so that the maximum
on the left exceeds $2\delta^2$ at each of these entries. Choose
\[
 i_k\in\mathcal I\setminus\bigcup_{t<k}W_d(a_t).
\]
This is possible since the union has at most $(k-1)m$ elements.
Since $i_k\in\mathcal I$, we can choose $a_k,j_k$ with $i_k\in W_d(a_k)$
so that the same maximum exceeds $2\delta^2$. By the choice of $i_k$,
we have $i_k\ne i_t$ and $a_k\ne a_t$ for $t<k$. Thus the vectors
$e_k=e_{i_k a_k j_k}$ lie in distinct rows and distinct columns.

At least one of the two terms in the maximum exceeds $2\delta^2$
for infinitely many $k$. Passing to the corresponding subsequence,
we may use the same term for every $k$. If it is the first term,
put $v_k=H(Te_k)$, viewed as a vector with one coordinate. Otherwise
put $v_k=\one_F b(Te_k)\in\ell_p(F)$.
In either case the vectors $v_k$ have nonnegative coordinates and
$2\delta^2<\|v_k\|_p\le\|Te_k\|_Y\le1$. They lie in the unit ball
of a fixed finite-dimensional space, so a further subsequence
converges to some $v$ with $\|v\|_p\ge2\delta^2$.
Passing to this subsequence in both $(e_k)$ and $(v_k)$, we retain
the same notation. For $s\in\N$, put $Z_s=(\sum_{k=1}^s|Te_k|^2)^{1/2}$.
By \eqref{ynorm}, $H(Z_s)^2=\sum_{k=1}^sH(Te_k)^2$ and
$b(Z_s)^2=\sum_{k=1}^s b(Te_k)^2$ coordinatewise. Hence
\[
 \Big\|\Big(\sum_{k=1}^s v_k^2\Big)^{1/2}\Big\|_p
 =\begin{cases}
 H(Z_s),& v_k=H(Te_k),\\
 \|\one_F b(Z_s)\|_p,&v_k=\one_F b(Te_k)
 \end{cases}
 \ \le\|Z_s\|_Y .
\]
Since the $e_k$ belong to distinct rows and distinct columns, we
have, for every choice of signs,
\[
 \Big\|\sum_{k=1}^s\varepsilon_ke_k\Big\|_E
 \eqby{norm}\max\{s^{1/p},\delta s^{1/p},\delta^2\sqrt{s}\}
 =\max\{s^{1/p},\delta^2\sqrt{s}\}.
\]
Thus
\begin{align*}
 \left\|\left(\frac1s\sum_{k=1}^s v_k^2\right)^{1/2}\right\|_p
 &\le s^{-1/2}\|Z_s\|_Y\\
 &\byref{sq}s^{-1/2}
 \left(\E_\varepsilon\Big\|T\sum_{k=1}^s\varepsilon_ke_k\Big\|_Y^p\right)^{1/p}\\
 &\byref{factor}\max\{s^{-1/r},\delta^2\}.
\end{align*}
Since $v_k(u)\to v(u)$ and $v(u)\ge0$ for each coordinate
$u$, we have $(s^{-1}\sum_{k=1}^s v_k(u)^2)^{1/2}\to v(u)$ by
Ces\`aro convergence. As there are only finitely many
coordinates, we may pass to the limit in the preceding inequality
to obtain $2\delta^2\le\|v\|_p\le\delta^2$, a contradiction.

Let $I_0$ be the cofinite set of rows satisfying \eqref{avoid}
for $F=\varnothing$ and enumerate it without repetitions as
$\{i_1,i_2,\ldots\}$. Choose finite sets
$\varnothing=F_0\subseteq F_1\subseteq\cdots$ exhausting the target
rows. For $i=i_k$ put
\[
 s(i)=\max\{0\le s\le k:\eqref{avoid}\text{ holds for }i
                               \text{ and }F_s\},\qquad F(i)=F_{s(i)} .
\]
Since $i_k\in I_0$, the choice $s=0$ is admissible. For each
fixed $s$, only finitely many $i_k$ fail \eqref{avoid} for $F_s$.
Once $k\ge s$ and $i_k$ lies outside this finite set, we have
$s(i_k)\ge s$. Thus $s(i_k)\to\infty$. In particular, every
finite set of target rows is contained in $F(i_k)$ for all
sufficiently large $k$.

We next choose the repetitions of each column. Fix
$a\in[\N]^{d+m-1}$ and put $N=\lceil(2/\delta^2)^r\rceil$.
We claim that one can choose $J(a)\subseteq\N$ of cardinality $N$
so that, for all $i\in W_d(a)$,
\begin{equation}\label{rms}
 Z_{ia}=\left(N^{-1}\sum_{j\in J(a)}|x_{iaj}|^2\right)^{1/2},
 \qquad \max\{\|Z_{ia}\|_p,\|c(Z_{ia})\|_p\}\le\delta^2 .
\end{equation}
Since $RT=\Id_E$ and $E$ is infinite dimensional, so is $Y$.
As each target column has only finitely many entries, there are
infinitely many nonempty target columns. Enumerate these columns,
counting columns at different levels separately. Let $Q_t$
be the projection onto the first $t$ columns and put $Q_0=0$.
For fixed $i\in W_d(a)$ the sequence $(e_{iaj})_{j\ge1}$ is
orthonormal in $\ell_2(G(d,m))$ and hence weakly null there.
The isomorphism following \eqref{norm} carries this sequence to
the corresponding weakly null sequence in $E$.
Since each of the first $t$ target columns has only finitely many
entries, $Q_tT$ has finite rank. Thus $\|Q_tTe_{iaj}\|_Y\to0$
as $j\to\infty$ for each fixed $t$. Also, $Q_tz\to z$ for every
$z\in Y$, since the projections are contractive and eventually fix
every finitely supported array.
The finiteness of $W_d(a)$ now gives
\begin{align*}
 \lim_{j\to\infty}\max_{i\in W_d(a)}\|Q_t x_{iaj}\|_Y&=0
                        &&\text{for each fixed }t,\\
 \lim_{t\to\infty}\max_{i\in W_d(a)}\|(\Id_Y-Q_t)x_{iaj}\|_Y&=0
                        &&\text{for each fixed }j.
\end{align*}
Put $t_0=j_0=0$. Once $t_{k-1}$ and $j_{k-1}$ have been
chosen, the first limit allows us to choose $j_k>j_{k-1}$
and the second to choose $t_k>t_{k-1}$ so that
\[
 \max_{i\in W_d(a)}\|Q_{t_{k-1}}x_{iaj_k}\|_Y\le\delta^2/4,\qquad
 \max_{i\in W_d(a)}\|(\Id_Y-Q_{t_k})x_{iaj_k}\|_Y\le\delta^2/4.
\]
For $1\le k\le N$ and $i\in W_d(a)$ put
$y_{ik}=(Q_{t_k}-Q_{t_{k-1}})x_{iaj_k}$. Since $Q_{t_k}-Q_{t_{k-1}}$
is a coordinate restriction, $\|y_{ik}\|_Y\le\|Te_{iaj_k}\|_Y\le1$.
Moreover,
\begin{equation}\label{cut-error}
 \|x_{iaj_k}-y_{ik}\|_Y
 \le\|Q_{t_{k-1}}x_{iaj_k}\|_Y+
      \|(\Id_Y-Q_{t_k})x_{iaj_k}\|_Y\le\delta^2/2.
\end{equation}
Set $J(a)=\{j_1,\ldots,j_N\}$. Fix $i\in W_d(a)$, and let
$\nu(z)=\|z\|_p$ or $\nu(z)=\|c(z)\|_p$. For any finite family
$(z_k)_{k\in I}$ in $Y$ we have
\begin{equation}\label{mink}
 \nu\left(\Big(\sum_{k\in I}|z_k|^2\Big)^{1/2}\right)^2
 \le\sum_{k\in I}\nu(z_k)^2.
\end{equation}
Indeed, for the column norm the left-hand side equals
$\|\sum_k c(z_k)^2\|_{p/2}$, which is at most
$\sum_k\|c(z_k)^2\|_{p/2}=\sum_k\|c(z_k)\|_p^2$. The same argument
with $|z_k|$ in place of $c(z_k)$ gives the other estimate.

Write $w_{ik}=x_{iaj_k}-y_{ik}$. The intervals of target columns
$(t_{k-1},t_k]$ are pairwise disjoint. Thus at each entry at most
one $y_{ik}$ is nonzero, and at each column at most one $c(y_{ik})$
is nonzero. It follows for either choice of $\nu$ that
\[
 \nu\left(\Big(\sum_k|y_{ik}|^2\Big)^{1/2}\right)^p
 =\sum_k\nu(y_{ik})^p .
\]
Applying the triangle inequality in $\ell_2^N$ at each entry and
then using monotonicity and the triangle inequality for $\nu$, we get
\begin{align*}
 \sqrt N\,\nu(Z_{ia})
 &\le \nu\left(\Big(\sum_k|y_{ik}|^2\Big)^{1/2}\right)
      +\nu\left(\Big(\sum_k|w_{ik}|^2\Big)^{1/2}\right)\\
 &\byref{mink}\Big(\sum_k\nu(y_{ik})^p\Big)^{1/p}
          +\Big(\sum_k\nu(w_{ik})^2\Big)^{1/2}\\
 &\byref{cut-error}N^{1/p}+\sqrt N\,\delta^2/2 .
\end{align*}
Dividing by $\sqrt N$ and using
$N^{-1/r}\le((2/\delta^2)^r)^{-1/r}=\delta^2/2$ proves \eqref{rms}.
We make this choice for every $a$. The sets $J(a)$ need not be
pairwise disjoint, but the same $J(a)$ must work for every
$i\in W_d(a)$, as ensured by \eqref{rms}.

Fix $i\in I_0$. We shall construct $U_i$ using only those $a$ for
which $i\in W_d(a)$. For each such $a$ put $g_a=b(Z_{ia})$,
suppressing the dependence on $i$. Since the $N$ vectors $e_{iaj}$,
$j\in J(a)$, are supported in one row and in distinct columns, we have
\begin{align*}
 \|Z_{ia}\|_Y
 &\byref{sq}N^{-1/2}
 \left(\E_\varepsilon\Big\|T\sum_{j\in J(a)}
                  \varepsilon_j e_{iaj}\Big\|_Y^p\right)^{1/p}\\
 &\byref{factor}N^{-1/2}
 \left(\E_\varepsilon\Big\|\sum_{j\in J(a)}
                     \varepsilon_j e_{iaj}\Big\|_E^p\right)^{1/p}\\
 &\eqby{norm}N^{-1/2}\max\{N^{1/p},\delta\sqrt N,
                         \delta N^{1/p},\delta^2\sqrt N\}\\
 &=\max\{N^{-1/r},\delta\}=\delta ,
\end{align*}
since $N^{-1/r}\le\delta^2/2\le\delta\le1$. Also, coordinatewise,
$g_a^2=N^{-1}\sum_{j\in J(a)}b(x_{iaj})^2$.
By the choice of $F(i)$ and \eqref{avoid},
\begin{align*}
 \|\one_{F(i)}g_a\|_p^2
 &=\left\|\frac1N\sum_{j\in J(a)}\one_{F(i)}b(x_{iaj})^2
                                      \right\|_{p/2}
 \le\frac1N\sum_{j\in J(a)}\|\one_{F(i)}b(x_{iaj})\|_p^2\le4\delta^4,\\
 H(Z_{ia})^2&=\frac1N\sum_{j\in J(a)}H(x_{iaj})^2\byref{avoid}4\delta^4.
\end{align*}
Consequently,
\begin{equation}\label{profile}
 \|g_a\|_p\le\delta,\qquad \|\one_{F(i)}g_a\|_p\le2\delta^2,\qquad
 \left(\sum_{l,u}\lambda_l^2g_a(l,u)^2\right)^{1/2}
     =H(Z_{ia})\le 2\delta^2 .
\end{equation}

Let $\mathcal U$ denote the set of target rows. With $i$ still
fixed, define, for $S\subseteq\mathcal U$,
\begin{equation}\label{mu-def}
 \mu_a(S)=\frac1N\sum_{j\in J(a)}\Rea e_{iaj}^* R P_S x_{iaj}.
\end{equation}
For disjoint sets $S$ and $S'$ we have $P_{S\cup S'}=P_S+P_{S'}$.
Thus $\mu_a$ is a finitely additive real-valued set function.
We do not assume that it is positive. Moreover,
\[
 \mu_a(\mathcal U)=\frac1N\sum_{j\in J(a)}\Rea e_{iaj}^*RTe_{iaj}
 \eqby{factor}\frac{|J(a)|}{N}=1 .
\]
For distinct $a_1,\ldots,a_k$ with $i\in\bigcap_{b=1}^k W_d(a_b)$
and arbitrary sets $S_1,\ldots,S_k$ of target rows, we claim that
\begin{equation}\label{average}
  \frac1k\left|\sum_{b=1}^k\mu_{a_b}(S_b)\right|
 \le C_p K\max\left\{
   \frac{1}{\delta\sqrt k}
   \left\|\left(\sum_{b=1}^k\one_{S_b}g_{a_b}^2\right)^{1/2}\right\|_p,
   2\delta\right\}.
\end{equation}
To prove \eqref{average}, let $\varepsilon_{bj}$ be independent signs and put
\[
 y=\sum_{b=1}^k\sum_{j\in J(a_b)}
            \varepsilon_{bj}P_{S_b} x_{i a_b j},\qquad
 f=\sum_{b=1}^k\sum_{j\in J(a_b)}
            \varepsilon_{bj} e_{i a_b j}^* .
\]
For each $x\in E$, we have
\[
 |f(x)|\le\sqrt{kN}\left(\sum_{b=1}^k\sum_{j\in J(a_b)}
            |x_{i a_b j}|^2\right)^{1/2}
 \byref{norm}\frac{\sqrt{kN}}{\delta}\|x\|_E.
\]
The pairs $(a_b,j)$ are distinct even when the sets $J(a_b)$ overlap.
We index the signs by $\mathcal J=\{(b,j):1\le b\le k,\ j\in J(a_b)\}$,
so that two occurrences of the same $j$ with different $b$ carry
independent signs. Using \eqref{signs}, we obtain
\begin{align*}
 \E_\varepsilon\Rea f(Ry)
 &=\sum_{\substack{(b,j)\in\mathcal J\\(c,t)\in\mathcal J}}
   \E_\varepsilon(\varepsilon_{bj}\varepsilon_{ct})
       \Rea e_{i a_b j}^*RP_{S_c}x_{i a_c t}\\
 &=\sum_{b=1}^k\sum_{j\in J(a_b)}
       \Rea e_{i a_b j}^*RP_{S_b}x_{i a_b j}
 \eqby{mu-def}N\sum_{b=1}^k\mu_{a_b}(S_b).
\end{align*}
The bound for $\|f\|_{E^*}$ is independent of the signs. Thus,
taking absolute values and applying H\"older's inequality, we obtain
\begin{equation}\label{mean-y}
 \begin{aligned}
 \frac1k\Big|\sum_{b=1}^k\mu_{a_b}(S_b)\Big|
 &=\frac1{kN}\big|\E_\varepsilon\Rea f(Ry)\big|\\
 &\le\frac1{kN}\E_\varepsilon
      \big(\|f\|_{E^*}\opnorm{R}{Y}{E}\|y\|_Y\big)\\
 &\le\frac{K}{\delta\sqrt{kN}}
           (\E_\varepsilon\|y\|_Y^p)^{1/p}.
 \end{aligned}
\end{equation}
Put $Z=(\sum_{b=1}^k|P_{S_b}Z_{ia_b}|^2)^{1/2}$. Since
$|P_Sx|^2=\one_S|x|^2$ coordinatewise, with the indicator acting
on the row index, we have
\[
 \sum_{(b,j)\in\mathcal J}|P_{S_b}x_{ia_bj}|^2
 =\sum_{b=1}^k \one_{S_b}\Big(\sum_{j\in J(a_b)}|x_{ia_bj}|^2\Big)
 \eqby{rms}N Z^2 .
\]
This identity does not require the sets $S_b$ to be disjoint. Applying
Lemma~\ref{square} to the $kN$ vectors $P_{S_b}x_{ia_bj}$, we obtain
\begin{equation}\label{random-y}
 (\E_\varepsilon\|y\|_Y^p)^{1/p}\le C_p\sqrt N\,\|Z\|_Y.
\end{equation}
Let $\nu$ denote either the edge norm or the column norm.
Applying \eqref{mink} to the arrays $P_{S_b}Z_{ia_b}$, we obtain
\[
 \nu(Z)^2\le\sum_{b=1}^k\nu(P_{S_b}Z_{ia_b})^2
 \le\sum_{b=1}^k\nu(Z_{ia_b})^2\byref{rms}k\delta^4.
\]
On the other hand, by the definitions of $H$ and $b$ in \eqref{ynorm},
\[
 \begin{aligned}
 H(Z)^2&=\sum_{b=1}^k H(P_{S_b}Z_{ia_b})^2
 \le\sum_{b=1}^k H(Z_{ia_b})^2\byref{profile}4k\delta^4,\\
 b(Z)_{lu}^2&=\lambda_l^2\sum_v\sum_{b=1}^k
       \one_{S_b}(l,u)|(Z_{ia_b})_{luv}|^2
 =\sum_{b=1}^k\one_{S_b}(l,u)g_{a_b}(l,u)^2 .
 \end{aligned}
\]
Substituting \eqref{random-y} into \eqref{mean-y} yields
\begin{align*}
 \frac1k\Big|\sum_{b=1}^k\mu_{a_b}(S_b)\Big|
 &\le\frac{K}{\delta\sqrt{kN}}C_p\sqrt N\,\|Z\|_Y\\
 &\byref{ynorm}\frac{C_pK}{\delta\sqrt k}
        \max\{\|b(Z)\|_p,2\delta^2\sqrt k\},
\end{align*}
which proves \eqref{average}.

For each $a$ with $i\in W_d(a)$ we shall find a finite set $D_a$
of rows such that $|\mu_a(S)|\le\eta/2$ for every $S$ disjoint
from $D_a$. To this end, put
\[
                 V_a=\{(l,u):g_a(l,u)\ge\tau\delta s_l^{-1/p}\}.
\]
For $(l,u)\in V_a$ we have $1/s_l\le g_a(l,u)^p/(\tau\delta)^p$.
Consequently,
\begin{equation}\label{costva}
 \sum_l\frac{|(V_a)_l|}{s_l}
 \le(\tau\delta)^{-p}\|g_a\|_p^p\byref{profile}\tau^{-p}.
\end{equation}
Since $(p-2)/p=2/r$, we have
$s_l^{-(p-2)/p}=(\lambda_l/\delta)^2$. Thus
\begin{align*}
 \|\one_{V_a^c}g_a\|_p^p
 &=\sum_{(l,u)\notin V_a}g_a(l,u)^{p-2}g_a(l,u)^2\\
 &\le(\tau\delta)^{p-2}\sum_{l,u}s_l^{-(p-2)/p}g_a(l,u)^2\\
 &=(\tau\delta)^{p-2}\delta^{-2} H(Z_{ia})^2
   \byref{profile}4\tau^{p-2}\delta^p.
\end{align*}
The bound in \eqref{costva} does not imply that $V_a$ is finite.
Since $g_a\in\ell_p$, we can choose a finite subset $V'_a$ of $V_a$
with $\|\one_{V_a\setminus V'_a}g_a\|_p\le\delta^2$ and put
$D_a=V'_a\setminus F(i)$. Since
$D_a^c\subseteq V_a^c\cup(V_a\setminus V'_a)\cup F(i)$,
the preceding estimate and \eqref{profile} give
\begin{align*}
 \|\one_{D_a^c}g_a\|_p
 &\le \|\one_{V_a^c}g_a\|_p+
 \|\one_{V_a\setminus V'_a}g_a\|_p+\|\one_{F(i)}g_a\|_p\\
 &\le 4^{1/p}\tau^{(p-2)/p}\delta+\delta^2+2\delta^2
 =4^{1/p}\tau^{2/r}\delta+3\delta^2 .
\end{align*}
If $S\subseteq D_a^c$, then
$\|\one_Sg_a\|_p\le\|\one_{D_a^c}g_a\|_p$. Applying
\eqref{average} with $k=1$ and using $D=C_pK$, we obtain
\begin{align}
 |\mu_a(S)|&\byref{average} D\max\{\delta^{-1}\|\one_Sg_a\|_p,2\delta\}
 \notag\\
 &\le D\max\{4^{1/p}\tau^{2/r}+3\delta,2\delta\}
 \byref{precision}\eta/2.\label{small}
\end{align}

We now choose a single finite set $U_i$ that works for all $a$
with $i\in W_d(a)$. Put $U^{(0)}=\varnothing$. Suppose that
$U^{(b-1)}$ has been chosen. If $\mu_a(U^{(b-1)})\ge1-\eta$ for all $a$ with
$i\in W_d(a)$, we stop. Otherwise choose $a_b$ with
$i\in W_d(a_b)$ and $\mu_{a_b}(U^{(b-1)})<1-\eta$, and put
\[
 S_b=D_{a_b}\setminus U^{(b-1)},\qquad
 U^{(b)}=U^{(b-1)}\cup S_b .
\]
The sets $U^{(b-1)},S_b,(U^{(b)})^c$ partition $\mathcal U$.
Since $(U^{(b)})^c\subseteq D_{a_b}^c$, finite additivity and
the choice of $a_b$ give
\begin{equation}\label{new-mass}
 \begin{aligned}
 \mu_{a_b}(S_b)
 &=1-\mu_{a_b}(U^{(b-1)})-\mu_{a_b}((U^{(b)})^c)\\
 &>\eta-|\mu_{a_b}((U^{(b)})^c)|
 \overset{\text{\eqref{small}}}{\ge}\eta/2 .
 \end{aligned}
\end{equation}
If $t\ge b$ and $U^{(t)}$ has been defined, then
$D_{a_b}\subseteq U^{(b)}\subseteq U^{(t)}$. Applying \eqref{small}
to $S=(U^{(t)})^c\subseteq D_{a_b}^c$, we obtain
\[
 \mu_{a_b}(U^{(t)})=1-\mu_{a_b}(S)
 \ge 1-|\mu_{a_b}(S)|\ge1-\eta/2>1-\eta .
\]
In particular, $a_b$ cannot be chosen at any later stage. It would
not suffice here to know that $|\mu_{a_b}(D_{a_b}^c)|\le\eta/2$,
since $\mu_{a_b}$ need not be positive. The estimate for every
subset in \eqref{small} is what allows us to replace $D_{a_b}^c$
by the smaller set $(U^{(t)})^c$.

Suppose that $k\ge1$ choices have been made. Since $a_1,\ldots,a_k$
are distinct, we may apply \eqref{average} to them. Moreover,
$S_b\subseteq (U^{(b-1)})^c$ and $U^{(b-1)}=\bigcup_{t<b}S_t$,
so the $S_b$ are pairwise disjoint. Consequently,
\[
 \left\|\left(\sum_{b=1}^k\one_{S_b}g_{a_b}^2\right)^{1/2}\right\|_p^p
 =\sum_{b=1}^k\|\one_{S_b}g_{a_b}\|_p^p
 \le\sum_{b=1}^k\|g_{a_b}\|_p^p\byref{profile}k\delta^p .
\]
Each summand $\mu_{a_b}(S_b)$ is positive by \eqref{new-mass}.
Consequently,
\begin{align*}
 \eta/2
 &\overset{\text{\eqref{new-mass}}}{<}
   \frac1k\sum_{b=1}^k\mu_{a_b}(S_b)\\
 &\byref{average} D\max\left\{
         \frac{k^{1/p}\delta}{\delta\sqrt k},2\delta\right\}
 =D\max\{k^{-1/r},2\delta\}.
\end{align*}
By \eqref{precision}, $2D\delta\le\eta/3<\eta/2$. Hence
$Dk^{-1/r}>\eta/2$, or equivalently, $k<(2D/\eta)^r$. If the
construction did not terminate, we could choose $\lceil(2D/\eta)^r\rceil$
sets, contradicting this bound. Denote the final set by
$U_i=U^{(k)}$. Here $k\ge1$, since $\mu_a(\varnothing)=0<1-\eta$
and every $i$ is the first window of some $a$. Each $S_b$ is
contained in the finite set $V'_{a_b}\setminus F(i)$. Hence $U_i$
is finite, $U_i\cap F(i)=\varnothing$ and
\[
 \sum_l\frac{|(U_i)_l|}{s_l}
 =\sum_{b=1}^k\sum_l\frac{|(S_b)_l|}{s_l}
 \le\sum_{b=1}^k\sum_l\frac{|(V_{a_b})_l|}{s_l}
 \byref{costva}k\tau^{-p}\le B .
\]
This proves \eqref{budget}. Repeat the construction for each
$i\in I_0$ without changing any of the sets $J(a)$. For every finite
set $F$ of target rows, we have $F\subseteq F(i_j)$ for all
sufficiently large $j$. Since $U_{i_j}\cap F(i_j)=\varnothing$,
this proves \eqref{escape}. For each $i\in I_0$, the stopping
condition gives $\mu_a(U_i)\ge1-\eta$ for all $a$ with
$i\in W_d(a)$. By \eqref{mu-def} this is \eqref{trace}, with the
same $J(a)$ for every $i\in W_d(a)\cap I_0$. Finally,
\eqref{global} follows from \eqref{avoid} with $F=\varnothing$.
\end{proof}

\section{A Ramsey-type lemma for incidence bounds}\label{sec:ram}

Lemma~\ref{loc} gives a weighted bound on the number of target
rows selected for each source row. To prove Proposition~\ref{quant},
we need to control the rows selected for all $m$ entries of a
single source column. More precisely, we shall choose this
column so that, at each level $l$, at most $(2B+1)s_l$ of the
selected rows are incident to any given target column. We begin
with a consequence of the infinite Ramsey theorem \cite{Ram}.

\begin{lemma}\label{hom}
Let $H\subseteq\N$ be infinite, let $d,m$ be positive integers and
let $f:[H]^d\to S$, where $S$ is any set. There is an infinite
$H'\subseteq H$ such that either $f$ is constant on $[H']^d$ or
\[
                |f(W_d(a))|=m\qquad(a\in[H']^{d+m-1}).
\]
\end{lemma}
\begin{proof}
If $m=1$, the second alternative holds with $H'=H$. Let $m\ge2$.
For $1\le h<m$, color each $x\in[H]^{d+h}$ by
\[
 \one_{\{f(x_1,\ldots,x_d)=f(x_{1+h},\ldots,x_{d+h})\}} .
\]
Applying the infinite Ramsey theorem successively to these
$m-1$ colorings, we obtain an infinite set $H'\subseteq H$ on
which each coloring is constant. If all the colors are zero, fix
$a\in[H']^{d+m-1}$ and $1\le s<t\le m$. Apply the coloring for
$h=t-s$ to $(a_s,\ldots,a_{t+d-1})$. Then
\[
 f(a_s,\ldots,a_{s+d-1})\ne f(a_t,\ldots,a_{t+d-1}).
\]
Thus $|f(W_d(a))|=m$.

Otherwise fix $h$ for which the color is one. Put $q=\lceil d/h\rceil$.
For $x\in[H']^{d+qh}$ let $i_j=(x_{1+jh},\ldots,x_{d+jh})$,
$0\le j\le q$. Applying the same coloring to
$(x_{1+jh},\ldots,x_{d+(j+1)h})$ gives
\[
 f(i_j)=f(i_{j+1})\quad(0\le j<q),\qquad
 \text{and hence}\quad f(i_0)=f(i_q).
\]
Let $i,i'\in[H']^d$. Choose $qh$ elements $y_1<\cdots<y_{qh}$ of $H'$
with $y_1>\max\{i_d,i'_d\}$. Apply the preceding equality first to
$(i,y_1,\ldots,y_{qh})$ and then to $(i',y_1,\ldots,y_{qh})$.
Since $qh\ge d$, the last $d$ entries of these two tuples are the
same. Hence
\[
 f(i)=f(y_{qh-d+1},\ldots,y_{qh})=f(i').
\]
This completes the proof.
\end{proof}

Let $L\subseteq\N$. For each $l\in L$ fix positive integers $D_l,M_l$.
Form the target graph at level $l$ from $G(D_l,M_l)$ by replacing
each vertex by a positive finite number of copies and joining every
copy of a row to every copy of each incident column. Denote the
resulting row and column sets by $I_l$ and $J_l$, respectively.
Write $u\sim_l v$ for incidence and let $\pi_l(u)\in[\N]^{D_l}$
be the tuple underlying row $u\in I_l$.

\begin{lemma}\label{ram}
Let $d,m\ge1$ be integers and let $I_0\subseteq[\N]^d$ be cofinite.
Let $B\ge1$ and suppose that $s_l>0$ and $D_l>dM_l$ for each
$l\in L$. For every $i\in I_0$ let $U_i$ be a finite set of target
rows. Assume that the family $(U_i)_{i\in I_0}$ satisfies
\eqref{budget} and \eqref{escape}.
There exists $a\in[\N]^{d+m-1}$ such that, with $W=W_d(a)$,
\begin{align}
 W&\subseteq I_0,\qquad U_i\cap U_{i'}=\varnothing
                           \quad(i,i'\in W,\ i\ne i'),\label{disjoint}\\
 \sum_{i\in W}\#\{u\in (U_i)_l:u\sim_l v\}
               &\le (2B+1)s_l\qquad(l\in L,\ v\in J_l).\label{hits}
\end{align}
\end{lemma}
\begin{proof}
If $m=1$, take $a\in I_0$. The only window is $a$, and for every
$l$ the number of rows under consideration is at most
$|(U_a)_l|\le Bs_l$ by \eqref{budget}. We may therefore suppose
$m\ge2$. We first choose an infinite $H\subseteq\N$ with $[H]^d\subseteq I_0$
such that, for all $i,i'\in[H]^d$,
\begin{equation}\label{under}
 i_d\ne i'_d\quad\Longrightarrow\quad
 \pi_l((U_i)_l)\cap\pi_l((U_{i'})_l)=\varnothing\quad(l\in L).
\end{equation}
Choose $n_*$ so that every coordinate of every tuple outside $I_0$
is at most $n_*$, taking $n_*=0$ if there are no such tuples. We
choose the elements of $H$ in increasing order above $n_*$. If $H_0$
is the finite set already chosen, put
\[
 F=\bigcup_{i\in[H_0]^d}\ \bigcup_{l\in L}
 \{(l,u):\pi_l(u)\in\pi_l((U_i)_l)\}.
\]
Only finitely many levels occur, since each $U_i$ is finite.
Each underlying row has finitely many copies, so $F$ is finite.
By \eqref{escape} the set
\[
 \{n_*\}\cup H_0\cup\{i_d:i\in I_0,\ U_i\cap F\ne\varnothing\}
\]
is finite. Choose the next element $h$ of $H$ larger than its maximum.
Every tuple in $[H_0\cup\{h\}]^d$ has all its entries larger than $n_*$
and hence belongs to $I_0$. Each new tuple $i$ has $i_d=h$, so the
choice of $h$ implies that $U_i\cap F=\varnothing$.
If $i_d>i'_d$, then all the coordinates of $i'$ had already been
chosen when we chose $i_d$. Thus $U_i$ contains no copy of any
underlying row represented in $U_{i'}$. This proves \eqref{under}.
Since distinct windows have distinct last entries, \eqref{disjoint}
holds for every $a\in[H]^{d+m-1}$. In what follows, we continue
to write $H$ for the infinite subsets to which we pass.

We next pass to an infinite subset of $H$ on which \eqref{hits}
holds outside a fixed finite set of levels. For $i\in[H]^d$, put
\[
 \alpha_i(l)=|(U_i)_l|/s_l,\qquad
 \{l\in L:\alpha_i(l)\ge1/m\}=\{l_1(i)<\cdots<l_{k(i)}(i)\}.
\]
Since $\sum_l\alpha_i(l)\le B$, we have $k(i)/m\le B$. Define
\[
 c(i)=\left(k(i),\lceil m\alpha_i(l_1(i))\rceil,\ldots,
                       \lceil m\alpha_i(l_{k(i)}(i))\rceil\right).
\]
The list following $k(i)$ has at most $\lfloor Bm\rfloor$ entries,
each in $\{1,\ldots,\lceil Bm\rceil\}$. Thus $c$ is a finite coloring.
By Ramsey's theorem we may assume that $k(i)=k$ on $[H]^d$ and that
$b_t=m^{-1}\lceil m\alpha_i(l_t(i))\rceil$ is independent of $i$
for $1\le t\le k$. Since
$\alpha_i(l_t(i))\le b_t<\alpha_i(l_t(i))+1/m$, we have
\begin{equation}\label{rounding}
 \sum_{t=1}^k b_t\le\sum_{t=1}^k\alpha_i(l_t(i))+\frac{k}{m}
                  \byref{budget} B+\frac{k}{m}\le2B.
\end{equation}
If $k=0$, put $L_0=\varnothing$. Otherwise apply Lemma~\ref{hom}
successively to $l_1,\ldots,l_k$, which are now defined on all of
$[H]^d$. Both alternatives in the lemma persist when we pass to an
infinite subset. Thus on the final set $H$ each $l_t$ is either
constant on $[H]^d$ or takes $m$ distinct values on $W_d(a)$ for
every $a\in[H]^{d+m-1}$. Let $L_0$ consist of the values of the
constant functions among the $l_t$. In either case $|L_0|\le k$.
Fix $l\in L\setminus L_0$ and $a\in[H]^{d+m-1}$. A constant
$l_t$ takes its value in $L_0$, whereas a nonconstant $l_t$ takes
the value $l$ at most once on $W_d(a)$. Thus
\[
 \sum_{i\in W_d(a)}\one_{\{l_t(i)=l\}}\le1 \qquad(1\le t\le k).
\]
For $i\in W_d(a)$, if $\alpha_i(l)\ge1/m$, then $l=l_t(i)$ for
some $t$ and $\alpha_i(l)\le b_t$. Consequently, for every $v\in J_l$,
\begin{align*}
 \frac1{s_l}\sum_{i\in W_d(a)}\#\{u\in(U_i)_l:u\sim_l v\}
 &\le\sum_{i\in W_d(a)}\alpha_i(l)\\
 &\le\sum_{i\in W_d(a)}\left(\frac1m+
                \sum_{t=1}^k b_t\one_{\{l_t(i)=l\}}\right)\\
 &\le1+\sum_{t=1}^k b_t\byref{rounding}1+2B .
\end{align*}
The term $1$ comes from the $m$ summands $1/m$, and each $b_t$
occurs at most once. This also covers $k=0$, when the sum over $t$
is empty. Thus \eqref{hits} holds for all $l\in L\setminus L_0$
and all $a\in[H]^{d+m-1}$, and remains valid on every infinite
subset of $H$.

It remains to prove \eqref{hits} for $l\in L_0$. Fix such an $l$,
write $D=D_l$ and $M=M_l$, and fix an enumeration of the target
rows at level $l$. By \eqref{budget},
$|(U_i)_l|\le\lfloor Bs_l\rfloor$. Applying Ramsey's theorem to
$i\mapsto |(U_i)_l|$ and listing the rows in the fixed order, we
may write
\[
           (U_i)_l=\{u_1(i),\ldots,u_e(i)\},\qquad e\le Bs_l ,
\]
with $e$ independent of $i$. When $e=0$, the bound is immediate.
Otherwise fix a position $t_0\in[e]$ and put
$w(i)=\pi_l(u_{t_0}(i))$. We shall exclude the overlaps that could
allow two rows in this position, corresponding to distinct windows
of the same $a$, to be incident to a common target column.
When $M=1$, all rows incident to a given column have the same
underlying tuple, so \eqref{under} already excludes this possibility.
Suppose that $M\ge2$. For each pair of integers $h,t$ with
$1\le h<m$ and $0<|t|<M$, define a coloring of $[H]^{d+h}$ as
follows. Given $x\in[H]^{d+h}$, let $i$ and $i'$ be its first and
last $d$-tuples. Assign $x$ color one if the following equality
holds for every admissible $b$, and color zero otherwise.
\begin{equation}\label{shift}
       w(i)_{b+t}=w(i')_b\qquad(1\le b\le D,\ 1\le b+t\le D).
\end{equation}

Apply Ramsey's theorem successively to the finitely many
colorings, passing to an infinite subset at each application.
The resulting set $H$ is homogeneous for each pair $(h,t)$,
even though the length $d+h$ of the tuples varies with $h$.
Suppose that one of the colors is one, so that \eqref{shift}
holds for some $(h,t)$ and every $x\in[H]^{d+h}$.
Let $q=\lceil d/h\rceil$. Since $q\le d$ and $D>dM$,
\[
 q|t|\le d(M-1)<D.
\]
If $t>0$, put $b_0=1$, so that $b_0+qt\le D$. If $t<0$,
put $b_0=D$, so that $b_0+qt\ge1$. In both cases all the indices
$b_0,b_0+t,\ldots,b_0+qt$ belong to $[D]$. For $x\in[H]^{d+qh}$
put $i_j=(x_{1+jh},\ldots,x_{d+jh})$, $0\le j\le q$. The first
and last $d$-tuples of $(x_{1+jh},\ldots,x_{d+(j+1)h})$ are
$i_j$ and $i_{j+1}$. Applying \eqref{shift} to this tuple with
$b=b_0+(q-j-1)t$ and $b+t=b_0+(q-j)t$, we obtain for $0\le j<q$
\[
 w(i_j)_{b_0+(q-j)t}=w(i_{j+1})_{b_0+(q-j-1)t}.
\]
The right-hand side for $j$ is the left-hand side for $j+1$
when $j<q-1$. Chaining the $q$ equalities gives
\begin{equation}\label{endwindows}
 w(i_0)_{b_0+qt}=w(i_q)_{b_0}\qquad(x\in[H]^{d+qh}).
\end{equation}
Let $i,i'\in[H]^d$. Append to each the same $qh$ members of $H$
larger than all entries of $i$ and $i'$, in increasing order.
Since $qh\ge d$, the last $d$-tuple $u$ is the same in both cases.
Applying \eqref{endwindows} twice gives
\[
 w(i)_{b_0+qt}=w(u)_{b_0}=w(i')_{b_0+qt}.
\]
Hence $i\mapsto w(i)_{b_0+qt}$ is constant on $[H]^d$. For any
$x\in[H]^{d+qh}$, applying this observation to $i_0$ and $i_q$ gives
\[
 w(i_q)_{b_0+qt}=w(i_0)_{b_0+qt}\eqby{endwindows}w(i_q)_{b_0}.
\]
Since $qt\ne0$, this contradicts the strict increase of $w(i_q)$.
Thus each of the colorings indexed by $(h,t)$ is identically zero
on the resulting infinite set.

We do this for each $l\in L_0$, first making the length $e_l$ of
the list constant and then treating its positions one at a time.
There are only finitely many levels in $L_0$ and finitely many
positions at each level. Since the enumeration at each level is
fixed, passing to an infinite subset of $H$ leaves the order of
the rows in each remaining list unchanged. All the conclusions
obtained so far, including \eqref{hits} for $l\notin L_0$, therefore
hold on the final infinite set.

Fix $a\in[H]^{d+m-1}$ and $l\in L_0$. The assertion is immediate
if $e_l=0$. Otherwise write $D=D_l$, $M=M_l$ and $e=e_l$.
Fix $v\in J_l$ and a position $t_0\in[e]$, and write
$w(i)=\pi_l(u_{t_0}(i))$ as above. Suppose that $u_{t_0}(i)$ and
$u_{t_0}(i')$ are both incident to $v$
for two distinct windows $i,i'$ of $a$, listed in order of occurrence.
By \eqref{under}, their underlying tuples $w(i),w(i')$ are distinct.
This already rules out $M=1$. Let $(y,j)$ be the column underlying
$v$, and let $s,s'$ be the starting positions of $w(i),w(i')$ in
$y$, respectively. Since $y$ is strictly increasing, these positions
are unique. They are distinct and belong to $\{1,\ldots,M\}$.
Thus $t=s'-s$ satisfies $0<|t|<M$, and for $1\le b\le D$ with
$1\le b+t\le D$ we have
\[
 w(i)_{b+t}=y_{s+b+t-1}=y_{s'+b-1}=w(i')_b.
\]
Write $r_1<r_2$ for the starting positions of $i,i'$ in $a$.
Then $h=r_2-r_1$ satisfies $1\le h<m$, and
$(a_{r_1},\ldots,a_{r_2+d-1})\in[H]^{d+h}$ would have color one
for $(h,t)$ in \eqref{shift}, a contradiction. Thus each position
contributes at most one row. Summing over the positions, we obtain
\[
 \sum_{i\in W_d(a)}\#\{u\in(U_i)_l:u\sim_l v\}
 =\sum_{t_0=1}^{e_l}\sum_{i\in W_d(a)}\one_{\{u_{t_0}(i)\sim_l v\}}
 \le e_l\le Bs_l .\qedhere
\]
\end{proof}

\section{Factorization constants and complemented embeddings}\label{sec:sep}

For $A\in\Ainf$ and $n\in\N$ define
\[
 \gamma_n(A)=\inf\{\|R\|\|T\|: T\in\B(E_n,Y_p(A)),\
 R\in\B(Y_p(A),E_n),\ RT=\Id_{E_n}\},
\]
where $\inf\varnothing=+\infty$. Since $RT=\Id_{E_n}$ implies
$\|R\|\|T\|\ge1$, \eqref{coordinate} gives $\gamma_n(A)=1$ whenever
$n\in A$. We shall estimate $\gamma_n(A)$ for $n\notin A$.
The scale of the estimate is $\delta_n m_n^{1/r}=n^{1/r}$.
Indeed, the norm of the identity from $\ell_p^{m_n}$ to
$\ell_2^{m_n}$ is $m_n^{1/r}$ by H\"older's inequality, with
equality on the vector $(1,\ldots,1)$. The factor $\delta_n$ is
the weight of the column term in \eqref{norm}.

\begin{proposition}\label{quant}
There is $n_0=n_0(p)$ such that for every $n\ge n_0$ and all
$A\in\Ainf$ with $n\notin A$,
\begin{equation}\label{sharp}
      (1-2^{-n/(2pr)})n^{1/r}\le\gamma_n(A)\le n^{1/r}.
\end{equation}
In particular,
$\sup_{A\in\Ainf,\ n\notin A}|\gamma_n(A)-n^{1/r}|\to0$.
\end{proposition}

\begin{proof}
Fix $A\in\Ainf$ and $n\notin A$. We first prove the lower bound
in \eqref{sharp}. Put $K=n^{1/r}$. It suffices to consider
factorizations $RT=\Id_{E_n}$ through $Y_p(A)$ with
$\|R\|\|T\|\le K$, since the required lower bound is less than $K$.
For any such factorization, $T\ne0$. Replacing $T$ by $T/\|T\|$
and $R$ by $\|T\|R$ preserves both $RT$ and $\|R\|\|T\|$. We may
therefore assume that $\|T\|=1$ and $1\le\|R\|\le K$. Put
\[
 \begin{gathered}
 (d,m,\delta)=(d_n,m_n,\delta_n),\qquad
 \lambda_l=\delta_l,\qquad s_l=(\delta/\delta_l)^r=N_l/N_n,\\
 \eta=2^{-n/(2pr)},\qquad\tau=\eta^r,\qquad D=C_pK .
 \end{gathered}
\]
Since $\tau^{2/r}=\eta^2$ and $\delta\le 2^{-n^2/r}$, we have
\[
 \frac{D}{\eta}(4^{1/p}\tau^{2/r}+3\delta)
 \le C_p n^{1/r}\big(4^{1/p}2^{-n/(2pr)}
                 +3\cdot2^{-n^2/r+n/(2pr)}\big)\longrightarrow0.
\]
Thus \eqref{precision} holds for all sufficiently large $n$.
To estimate the constant $B$ in Lemma~\ref{loc}, we use
$\lceil x\rceil\le x+1$, $K^r=n$ and $\tau=\eta^r$ to obtain
\begin{align*}
 B&=\tau^{-p}\left\lceil(2D/\eta)^r\right\rceil
 \le\eta^{-rp}\big(1+(2C_p)^rn\eta^{-r}\big)\\
 &\le (1+(2C_p)^r)n\eta^{-r(p+1)}
 =(1+(2C_p)^r)n\,2^{(p+1)n/(2p)}.
\end{align*}
Write $a_p=(p+1)/(2p)<1$ and $b_p=1+(2C_p)^r$. By
\eqref{growth} and the preceding estimate,
\begin{align*}
 B4^{1-n}&\le 4b_p n\,2^{-(2-a_p)n}\longrightarrow0,\\
 (2B+1)\delta^r&\le(2b_p n\,2^{a_p n}+1)2^{-n^2}\longrightarrow0,\\
 (2\delta n^{1/r})^r&\le 2^r n\,2^{-n^2}\longrightarrow0 .
\end{align*}
Choose $n_0(p)\ge2$ so that, for $n\ge n_0(p)$, \eqref{precision}
holds and
\begin{equation}\label{n-large}
 B4^{1-n}<1,\qquad (2B+1)^{1/r}\delta\le1,\qquad
 2\delta n^{1/r}\le1.
\end{equation}
In particular $n_0(p)$ is independent of $A,T,R$ and of the
sequences satisfying \eqref{growth}.

Suppose now that $n\ge n_0(p)$. At each level $l\in A$ every column
of $\widetilde G_l$ has $m_lh_l$ entries, since each of the $m_l$
underlying rows has $h_l$ copies. Thus the columns are finite.
Our normalization gives \eqref{factor}, and \eqref{precision} holds
by the choice of $n_0(p)$. We may therefore apply Lemma~\ref{loc}
with $L=A$ and $\mathcal G_l=\widetilde G_l$. Write $x_{iaj}=Te_{iaj}$
and let $I_0$, $U_i$ and $J(a)$ be as in that lemma.
For $i\in I_0$ and $l\in A$ with $l<n$, we have
\[
 |(U_i)_l|\byref{budget}Bs_l=B\frac{N_l}{N_n}
 \le B\frac{N_{n-1}}{N_n}\byref{growth}B4^{1-n}
 \overset{\text{\eqref{n-large}}}{<}1.
\]
Since $|(U_i)_l|$ is an integer, $(U_i)_l=\varnothing$ for $l<n$.
As $n\notin A$, all the rows in $U_i$ belong to levels in
$L=\{l\in A:l>n\}$. Thus \eqref{budget} and \eqref{escape} hold
for this smaller index set. Only the levels used in the counting
argument have changed. The projections $P_{U_i}$ still act on
$Y_p(A)$, and both \eqref{global} and \eqref{trace} hold for the
original $T$ and $R$.

For $l\in L$ we have $d_l>d_nm_l$ by \eqref{conditions}.
Since $B\ge1$, Lemma~\ref{ram} with $D_l=d_l$ and $M_l=m_l$ gives
$a$ such that $W=W_d(a)$ satisfies \eqref{disjoint} and \eqref{hits}.
In particular $W\subseteq I_0$. For this $a$, \eqref{trace} holds
with the same set $J(a)$ for every $i\in W$. Summing over these
$m$ rows and interchanging the two finite sums, we obtain
\[
 \frac1{|J(a)|}\sum_{j\in J(a)}\sum_{i\in W}
       \Rea e_{iaj}^* RP_{U_i}x_{iaj}
 =\sum_{i\in W}\frac1{|J(a)|}\sum_{j\in J(a)}
       \Rea e_{iaj}^* RP_{U_i}x_{iaj}
 \overset{\text{\eqref{trace}}}{\ge}(1-\eta)m.
\]
Choose $j\in J(a)$ for which the inner sum on the left is largest.
The maximum is at least the average over $J(a)$. Thus, with this
single choice of $j$ and with $z_i=P_{U_i}x_{iaj}$, we have
\begin{equation}\label{chosenj}
 \sum_{i\in W}\Rea e_{iaj}^*Rz_i\ge(1-\eta)m.
\end{equation}

For each choice of signs $(\varepsilon_i)_{i\in W}$ put
$z=\sum_{i\in W}\varepsilon_i z_i$. Note that
$\|z_i\|_{Y_p(A)}\le\|T\|\|e_{iaj}\|_{E_n}\le1$, since all
coordinate projections are contractive and $\|e_{iaj}\|_{E_n}=1$.
By \eqref{disjoint}, the $z_i$ have pairwise disjoint row supports.
Thus each row of $z$ is either zero or, up to a sign, a row of just
one $z_i$. In particular, the $p$th powers of the edge and row
norms and the square of the global norm are additive on this sum.
We obtain
\begin{align*}
 \|z\|_p^p&=\sum_{i\in W}\|z_i\|_p^p\le m,\qquad
 \|b(z)\|_p^p=\sum_{i\in W}\|b(z_i)\|_p^p\le m,\\
 H(z)^2&=\sum_{i\in W}H(z_i)^2\le\sum_{i\in W}H(x_{iaj})^2
                     \byref{global}4\delta^4m.
\end{align*}
The column supports of the $z_i$ may overlap. To estimate the column
norm, fix $l\in L$ and $v\in J_l$ and put
$F_{lv}=\{u:z_{luv}\ne0\}$. Since $z_i=P_{U_i}x_{iaj}$, we have
\[
 |F_{lv}|\le\sum_{i\in W}\#\{u\in (U_i)_l:u\sim_l v\}
                 \byref{hits}(2B+1)s_l .
\]
If $F_{lv}$ is empty, the column is zero. Otherwise, applying
H\"older's inequality on $F_{lv}$ with conjugate exponents $r/2$
and $p/2$, which satisfy $2/r+2/p=1$, we obtain
\begin{align*}
 \sum_u|z_{luv}|^2
 &=\sum_{u\in F_{lv}}1\cdot|z_{luv}|^2\\
 &\le |F_{lv}|^{2/r}\Big(\sum_u|z_{luv}|^p\Big)^{2/p}.
\end{align*}
Raising both sides to the power $p/2$ yields
\[
 \Big(\sum_u|z_{luv}|^2\Big)^{p/2}
 \le ((2B+1)s_l)^{p/r}\sum_u|z_{luv}|^p .
\]
Multiply by $\delta_l^p$ and sum over $v$ and $l\in L$. Since
$z$ vanishes outside $L$ and
$\delta_l^p s_l^{p/r}=\delta_l^p(\delta/\delta_l)^p=\delta^p$,
we obtain
\begin{align*}
 \|c(z)\|_p^p
 &=\sum_{l\in L}\sum_v\delta_l^p\Big(\sum_u|z_{luv}|^2\Big)^{p/2}\\
 &\le (2B+1)^{p/r}\sum_{l\in L}\delta_l^p s_l^{p/r}
                                \sum_{u,v}|z_{luv}|^p\\
 &=(2B+1)^{p/r}\delta^p\|z\|_p^p .
\end{align*}
Since $\delta m^{1/r}=n^{1/r}$, the preceding estimates give
\begin{align*}
 \|c(z)\|_p&\le (2B+1)^{1/r}\delta m^{1/p}\byref{n-large}m^{1/p},\\
 H(z)&\le 2\delta^2\sqrt m=2\delta n^{1/r}m^{1/p}
                   \byref{n-large}m^{1/p}.
\end{align*}
Consequently, for every choice of the signs,
\begin{equation}\label{signed-z}
 \|z\|_{Y_p(A)}=\max\{\|z\|_p,\|b(z)\|_p,\|c(z)\|_p,H(z)\}
 \le m^{1/p}.
\end{equation}
Put $f=\sum_{i\in W}\varepsilon_i e_{iaj}^*$. Since all the
entries $(i,a,j)$, $i\in W$, belong to the same column, for $x\in E_n$
we have
\[
 |f(x)|\le\sum_{i\in W}|x_{iaj}|
 \le\sqrt m\Big(\sum_{i\in W}|x_{iaj}|^2\Big)^{1/2}
 \byref{norm}\frac{\sqrt m}{\delta}\|x\|_{E_n}.
\]
Now let the signs be independent and uniformly distributed on
$\{-1,1\}$. The vectors $z_i$ and the index $j$ were chosen before
the signs. Using the same signs in $f$ and $z$ eliminates the
off-diagonal terms upon taking expectations. By \eqref{chosenj}
and \eqref{signs},
\begin{align*}
 (1-\eta)m
 &\byref{chosenj}\sum_{i\in W}\Rea e_{iaj}^*Rz_i\\
 &=\sum_{i,k\in W}(\E\varepsilon_i\varepsilon_k)\Rea e_{iaj}^*Rz_k
 =\E\Rea f(Rz)\\
 &\le\E\big(\|f\|_{E_n^*}\|Rz\|_{E_n}\big)\\
 &\le\frac{\sqrt m}{\delta}\E\|Rz\|_{E_n}
 \le\frac{\sqrt m}{\delta}\|R\|\E\|z\|_{Y_p(A)}\\
 &\byref{signed-z}\frac{\sqrt m}{\delta}\|R\|m^{1/p}
 =\frac{m}{\delta m^{1/r}}\|R\|=mn^{-1/r}\|R\|.
\end{align*}
Dividing by $m$ and using $\|T\|=1$ gives
$(1-\eta)n^{1/r}\le\|R\|\|T\|$. This inequality holds for every
factorization, so taking the infimum gives the lower bound in
\eqref{sharp}.

For the upper bound it suffices to assume $n\ge2$. Since $A$ is
infinite, we may fix $l\in A$ with $l>n$. We shall construct a
factorization using only the entries at level $l$. Put
\[
 q=\lfloor N_l/N_n\rfloor,\qquad \theta=\delta_l q^{1/r}.
\]
By \eqref{growth} the sequence $(N_k)$ is increasing and
$N_l/N_n\ge N_{n+1}/N_n\ge4^n$. Since $4^n$ is an integer, we have
$4\le4^n\le q\le N_l\le h_l$. Also,
\[
 0<\theta^r=\delta_l^r q=\frac{q}{N_l}
 \le\frac1{N_n}=\delta_n^r .
\]
Write $(i,j)$ for an edge of $G_n$, where $j$ now denotes the
full column index. All sums over $(i,j)$ below are over the edges
of $G_n$. Choose distinct tuples $u_i\in[\N]^{d_l}$ for
the source rows $i$, and distinct positive integers $t_{ij}$ for
the source edges $(i,j)$. These choices are possible since the
two row sets and the source edge set are countably infinite.
For each $i$ append $m_l-1$ larger integers in increasing order
to $u_i$ to obtain $a(i)\in[\N]^{d_l+m_l-1}$. Then $u_i$ is the
first window of $a(i)$, so \eqref{graph} gives
$(u_i,(a(i),t_{ij}))\in G_l$ for every $(i,j)\in G_n$. Let
\[
 H_i=\{(u_i,\alpha):\alpha\in[q]\},\qquad
 V_{ij}=\{((a(i),t_{ij}),\beta):\beta\in[q]\}.
\]
Since $q\le h_l$, these are sets of $q$ rows and $q$ columns,
respectively, and $H_i\times V_{ij}\subseteq\widetilde G_l$.
The $H_i$ are pairwise disjoint. The choice of the $t_{ij}$ makes
the $V_{ij}$ pairwise disjoint over all source edges, including
edges in the same source column.

For a finitely supported $x\in E_n$ define
\[
       S_lx=q^{-2/p}\sum_{(i,j)\in G_n}x_{ij}\one_{H_i\times V_{ij}} .
\]
Each indicator is extended by zero outside level $l$. For a
fixed $u\in H_i$, each entry $x_{ij}$ in row $i$ contributes $q$
copies of $q^{-2/p}x_{ij}$ to row $u$. For $v\in V_{ij}$, only
the block $H_i\times V_{ij}$ contributes to column $v$. Thus
\[
 \sum_{v'}|(S_lx)_{luv'}|^2=q^{1-4/p}\sum_j|x_{ij}|^2,\qquad
 \sum_{u'}|(S_lx)_{lu'v}|^2=q^{1-4/p}|x_{ij}|^2 .
\]
There are $q$ rows in $H_i$, $q$ columns in $V_{ij}$ and $q^2$
entries in each block. Using
$1+(1-4/p)p/2=p/2-1=p/r$ and $2-4/p=4/r$, we obtain
\begin{align*}
 \|S_lx\|_p^p&=\sum_{i,j}q^2q^{-2}|x_{ij}|^p=\|x\|_p^p,\\
 \|b(S_lx)\|_p^p
 &=\delta_l^p\sum_i q\Big(q^{1-4/p}\sum_j|x_{ij}|^2\Big)^{p/2}
 =\theta^p\sum_i\Big(\sum_j|x_{ij}|^2\Big)^{p/2},\\
 \|c(S_lx)\|_p^p&=\delta_l^p\sum_{i,j}q
                       \big(q^{1-4/p}|x_{ij}|^2\big)^{p/2}
 =\theta^p\|x\|_p^p,\\
 H(S_lx)^2&=\delta_l^4q^{2-4/p}\|x\|_2^2=\theta^4\|x\|_2^2.
\end{align*}
It follows that
\begin{equation}\label{rect}
 \|S_lx\|=\max\left\{\|x\|_p,\ \theta
       \left(\sum_i\Big(\sum_j|x_{ij}|^2\Big)^{p/2}\right)^{1/p},
                       \ \theta\|x\|_p,\ \theta^2\|x\|_2\right\}.
\end{equation}
The row and global terms in \eqref{rect} are bounded by the
corresponding terms in \eqref{norm}, since $\theta\le\delta_n$.
The column term $\theta\|x\|_p$ is bounded by the edge norm
$\|x\|_p$, since $\theta\le1$. Thus $S_l$ extends by density to
a contraction from $E_n$ into $Y_p(A)$. Each term on the right
of \eqref{rect} is continuous in the $E_n$-norm by these same
bounds, so the formula holds for every $x\in E_n$.

For finitely supported $z\in Y_p(A)$ define
\[
 a_{ij}=\frac1{q^2}\sum_{u\in H_i,\ v\in V_{ij}}z_{luv},\qquad
 Qz=\sum_{(i,j)\in G_n}a_{ij}\one_{H_i\times V_{ij}} .
\]
Since the blocks are pairwise disjoint, only finitely many meet the
support of $z$. Thus $Qz$ is finitely supported. For $s\in\{2,p\}$, Jensen's inequality gives
\begin{equation}\label{rectavg}
 q^2|a_{ij}|^s\le\sum_{u\in H_i,\ v\in V_{ij}}|z_{luv}|^s .
\end{equation}
Summing over the rectangles with $s=p$ gives $\|Qz\|_p^p\le\|z\|_p^p$. For $s=2$, we obtain
\[
 H(Qz)^2=\delta_l^4\sum_{i,j}q^2|a_{ij}|^2
 \le\delta_l^4\sum_{u,v}|z_{luv}|^2\le H(z)^2.
\]
To estimate the row norm, fix $i$ and $u\in H_i$. Since the sets
$V_{ij}$ are disjoint as $j$ varies, we have
\begin{align*}
 b(Qz)_{lu}^2
 &=\delta_l^2\sum_{j:(i,j)\in G_n}q|a_{ij}|^2\\
 &\byref{rectavg}\frac{\delta_l^2}{q}
   \sum_{u'\in H_i}\sum_{j:(i,j)\in G_n}\sum_{v\in V_{ij}}|z_{lu'v}|^2
 \le\frac1q\sum_{u'\in H_i} b(z)_{lu'}^2 .
\end{align*}
Using convexity of $t\mapsto t^{p/2}$ on $[0,\infty)$, we obtain
\[
 \sum_{u\in H_i}b(Qz)_{lu}^p
 \le q\Big(\frac1q\sum_{u'\in H_i}b(z)_{lu'}^2\Big)^{p/2}
 \le\sum_{u'\in H_i}b(z)_{lu'}^p .
\]
If $v\in V_{ij}$, the only rectangle contributing to column $v$ is
$H_i\times V_{ij}$. Hence
\[
 c(Qz)_{lv}^2=\delta_l^2 q|a_{ij}|^2
 \byref{rectavg}\frac{\delta_l^2}{q}
 \sum_{v'\in V_{ij}}\sum_{u\in H_i}|z_{luv'}|^2
 \le\frac1q\sum_{v'\in V_{ij}}c(z)_{lv'}^2 .
\]
Raising this estimate to the power $p/2$, summing over the $q$
columns in $V_{ij}$ and using convexity, we get
\[
 \sum_{v\in V_{ij}} c(Qz)_{lv}^p
 \le q\Big(\frac1q\sum_{v'\in V_{ij}}c(z)_{lv'}^2\Big)^{p/2}
 \le\sum_{v'\in V_{ij}}c(z)_{lv'}^p .
\]
The only rows on which $Qz$ can be nonzero are those in the
disjoint sets $H_i$ at level $l$. Similarly, its column support
is contained in the disjoint union of the $V_{ij}$ at that level.
Summing the respective estimates therefore gives
$\|b(Qz)\|_p\le\|b(z)\|_p$ and $\|c(Qz)\|_p\le\|c(z)\|_p$.
By \eqref{ynorm}, $Q$ extends to a contraction on $Y_p(A)$.

We next prove that $S_l$ is bounded below. Let $x\in E_n$. Each
column $j$ of $G_n$ is incident to precisely $m_n$ rows. Applying
H\"older's inequality to $|x_{ij}|^2$ and $1$ on these rows with
exponents $p/2$ and $r/2$, and taking square roots, we obtain
\[
 \Big(\sum_i|x_{ij}|^2\Big)^{1/2}
 \le m_n^{1/r}\Big(\sum_i|x_{ij}|^p\Big)^{1/p}.
\]
Taking the $\ell_p$-norm over $j$, multiplying by $\delta_n$ and
using \eqref{conditions}, we get
\[
 \delta_n\left(\sum_j\Big(\sum_i|x_{ij}|^2\Big)^{p/2}\right)^{1/p}
 \le\delta_n m_n^{1/r}\|x\|_p=n^{1/r}\|x\|_p .
\]
For the row and global norms, \eqref{rect} gives
\[
 \delta_n\Big(\sum_i\Big(\sum_j|x_{ij}|^2\Big)^{p/2}\Big)^{1/p}
 \le\frac{\delta_n}{\theta}\|S_lx\|,\qquad
 \delta_n^2\|x\|_2\le\Big(\frac{\delta_n}{\theta}\Big)^2\|S_lx\|.
\]
To bound these two factors, note that
$\delta_n^r=1/N_n$, $\theta^r=q/N_l$ and
$q\le N_l/N_n<q+1$. Dividing the last inequalities by $q$ gives
\[
 1\le\Big(\frac{\delta_n}{\theta}\Big)^r
   =\frac{N_l}{qN_n}<1+\frac1q\le\frac54 .
\]
Since $(5/4)^2=25/16<2\le n$, it follows that
$1\le(\delta_n/\theta)^{2r}<n$. Taking $r$th roots, we get
\[
 1\le\frac{\delta_n}{\theta}
 \le\Big(\frac{\delta_n}{\theta}\Big)^2\le n^{1/r}.
\]
By \eqref{rect}, $\|x\|_p\le\|S_lx\|$. Thus the edge and column
terms in \eqref{norm} are at most $\|S_lx\|$ and $n^{1/r}\|S_lx\|$,
respectively, and the row and global terms are both at most
$n^{1/r}\|S_lx\|$. Combining these bounds with the contractivity
of $S_l$, we obtain
\[
 \|S_lx\|_{Y_p(A)}\le\|x\|_{E_n}\le n^{1/r}\|S_lx\|_{Y_p(A)} .
\]
In particular, $S_l$ is injective. If $(S_lx_j)$ converges in
$Y_p(A)$, then $(x_j)$ is Cauchy in $E_n$ by the second inequality.
Writing $x=\lim_j x_j$, we obtain $S_lx_j\to S_lx$ by the first
inequality. Thus $S_l(E_n)$ is closed and
\[
 \opnorm{S_l^{-1}}{S_l(E_n)}{E_n}\le n^{1/r} .
\]
For finitely supported $z$, put $x_{ij}=q^{2/p}a_{ij}$ on $G_n$.
Then $x$ is finitely supported and $S_lx=Qz$, since
$q^{-2/p}x_{ij}=a_{ij}$ on each block. By density and closedness
of $S_l(E_n)$, we have $Q(Y_p(A))\subseteq S_l(E_n)$. Conversely,
$S_lx$ is constant on each block and vanishes elsewhere for every
finitely supported $x$. Hence $QS_lx=S_lx$, and the same identity
holds for every $x\in E_n$ by continuity. Thus $Q$ is a projection
onto $S_l(E_n)$. In particular,
\[
 R_l=S_l^{-1}Q:Y_p(A)\longrightarrow E_n,\qquad
 R_lS_l=S_l^{-1}QS_l=S_l^{-1}S_l=\Id_{E_n}.
\]
This factorization gives
\[
 \gamma_n(A)\le\|R_l\|\|S_l\|
 \le\|S_l^{-1}\|\|Q\|\|S_l\|\le n^{1/r}.
\]
Combining the two bounds proves \eqref{sharp}. In particular, for
every $n\ge n_0(p)$,
\[
 \sup_{\substack{A\in\Ainf\\ n\notin A}}
       |\gamma_n(A)-n^{1/r}|
 \le 2^{-n/(2pr)}n^{1/r}\longrightarrow0.\qedhere
\]
\end{proof}

\begin{corollary}\label{order}
For $A,B\in\Ainf$,
\begin{align*}
 Y_p(A)\comp Y_p(B)&\quad\Longleftrightarrow\quad A\subseteq^*B,\\
 Y_p(A)\simeq Y_p(B)&\quad\Longleftrightarrow\quad A=^*B .
\end{align*}
\end{corollary}
\begin{proof}
Suppose $Y_p(A)\comp Y_p(B)$. Take $T\in\B(Y_p(A),Y_p(B))$ and
$R\in\B(Y_p(B),Y_p(A))$ such that $RT=\Id_{Y_p(A)}$. For $n\in A$,
$T\iota_n$ maps $E_n$ into $Y_p(B)$ and
\[
 (\rho_nR)(T\iota_n)=\rho_n(RT)\iota_n=\rho_n\iota_n\eqby{coordinate}\Id_{E_n}.
\]
Hence for every $n\in A$,
\[
 \gamma_n(B)\le\|\rho_nR\|\|T\iota_n\|
 \le\|\rho_n\|\|R\|\|T\|\|\iota_n\|\eqby{coordinate}\|R\|\|T\|.
\]
If $A\setminus B$ were infinite, we could choose a strictly increasing
sequence $(n_j)$ in $A\setminus B$. For $n_j\ge n_0(p)$ we would have
\[
 \|R\|\|T\|\ge\gamma_{n_j}(B)
 \overset{\text{\eqref{sharp}}}{\ge}
 (1-2^{-n_j/(2pr)})n_j^{1/r}\longrightarrow\infty,
\]
a contradiction. Hence $A\subseteq^*B$.

Conversely, assume $A\subseteq^*B$. Each replicated level is
isomorphic to $\ell_2$ by \eqref{norm}. For $C\in\Ainf$, finite
$F\subseteq\N$ and $k\in C$, put $D=\{k\}\cup(F\setminus C)$.
For $z$ supported on $C\cup F$, denote by $z_1$ and $z_2$ its
restrictions to $C\setminus\{k\}$ and $D$, respectively. Then
\[
 \max\{\|z_1\|,\|z_2\|\}\le\|z\|
 \le\|z_1\|+\|z_2\|\le2\max\{\|z_1\|,\|z_2\|\}.
\]
Conversely, any pair of arrays in $Y_p(C\setminus\{k\})$ and
$Y_p(D)$ gives such a $z$ by extension by zero and addition.
Thus the restriction map is an isomorphism onto their direct sum
with the maximum norm. To identify the second summand, write
$z^{(n)}$ for the restriction of $z\in Y_p(D)$ to level $n$.
Since $D$ is finite and contains $k$, \eqref{ynorm} gives
\[
 H(z)^2=\sum_{n\in D}\delta_n^4\|z^{(n)}\|_2^2
 \ge\Big(\min_{n\in D}\delta_n^4\Big)\|z\|_2^2 .
\]
Conversely, all four terms in \eqref{ynorm} are bounded above by
$\|z\|_2$, since the weights are at most one and $p>2$.
Since each level has countably infinitely many edges,
$Y_p(D)\simeq\ell_2\simeq Y_p(\{k\})$, with isomorphism constants that
may depend on $D$. Applying the preceding decomposition and replacing
the summand supported on $D$ by the one supported on $\{k\}$, we obtain
\[
 Y_p(C\cup F)\simeq Y_p(C\setminus\{k\})\oplus_\infty Y_p(D)
 \simeq Y_p(C\setminus\{k\})\oplus_\infty\ell_2\simeq Y_p(C).
\]
Since $A$ is infinite and $A\setminus B$ is finite, $C=A\cap B$
is infinite. Taking $F=A\setminus B$ and using coordinate restriction
onto the levels in $C$ gives
\[
 A\subseteq^*B\ \Longrightarrow\
 Y_p(A)\simeq Y_p(A\cap B)\comp Y_p(B).
\]
If $A=^*B$, the same decomposition with $C=A\cap B$ and
$F=A\setminus B$ or $F=B\setminus A$ shows that both spaces are
isomorphic to $Y_p(C)$. Conversely, an isomorphism gives a
complemented embedding in each direction. Hence $A\subseteq^*B$
and $B\subseteq^*A$, that is, $A=^*B$.
\end{proof}

\section{Fourier projections on product groups}\label{sec:product}

We now show that $Y_p(A)$ is isomorphic to the range of a Fourier projection
on a product of compact abelian groups. To each vertex $v$ of $G_n$ we
associate a space $D_v$ of trigonometric polynomials in the variable
indexed by $v$. The dimension of $D_v$ is the number $h_n$ of copies of
$v$ in $\widetilde G_n$. For each edge $(v,w)$, products of functions
in $D_v$ and $D_w$ represent the corresponding block of matrix entries.

Let $\mathcal V$ and $\mathcal W$ be the disjoint unions, over all
$n\in\N$, of the row and column sets of $G_n$, respectively.
We regard the two sets as disjoint and include the level in the
index of each vertex. Suppose that to each vertex $v$ at level $n$
we have assigned a compact abelian group $\Omega_v$ and a set
$\Sigma_v$ satisfying
\[
 \Sigma_v=-\Sigma_v\subseteq\widehat\Omega_v\setminus\{0\},
 \qquad |\Sigma_v|=h_n .
\]
Let $\Omega=\prod_{v\in\mathcal V\cup\mathcal W}\Omega_v$.
Every character of $\Omega$ depends on only finitely many
coordinates. Indeed, by continuity,
the character maps some basic neighborhood of the identity into
an arc of $\T$ containing no nontrivial subgroup. It is therefore
trivial on the subgroup obtained by setting the finitely many
specified coordinates equal to the identity.

We shall use two properties of Haar probability measure that
hold without any metrizability assumption. On a product of two
compact groups, iterated integration defines a positive,
translation-invariant linear functional on the continuous functions
and sends the constant function $1$ to $1$. By uniqueness of Haar
probability measure, this functional is integration against Haar
probability measure on the product.

It follows by iteration that the integral of a product of continuous
functions of finitely many distinct coordinates is the product of
their integrals. For a Borel set in each of these factors, regularity
of Haar measure gives continuous approximations to its indicator in
$L_1$, with values in $[0,1]$. Pulling these functions back to
$\Omega$ preserves the $L_1$ errors, since the coordinate projections
send Haar probability measure to Haar probability measure. The
$L_1$ error for the product is at most the sum of the individual
errors, by telescoping. Thus the identity also holds for indicators,
which proves independence. The same argument applies to the two
factors obtained by grouping the row and column coordinates separately.

We identify $\widehat\Omega_v$ with its coordinate subgroup in
$\widehat\Omega$. Let $Q_v$ be the Fourier projection on $\Omega_v$
associated with $\Sigma_v$, and let $D_v$ be its range. Since
$\Sigma_v$ is finite, $D_v$ consists of trigonometric polynomials.
For $A\subseteq\N$, put
\begin{equation}\label{productsets}
 \begin{aligned}
 \Sigma(A)&=\bigcup_{n\in A}\ \bigcup_{(v,w)\in G_n}(\Sigma_v+\Sigma_w),
       &Q_A&=\Pi_{\Sigma(A)},\\
 \mathcal Y_p(A)&=L_p(\Omega;\Sigma(A)).
 \end{aligned}
\end{equation}
For $v\in\mathcal V$ and $w\in\mathcal W$, each frequency in
$\Sigma_v+\Sigma_w$ has nonzero coordinates precisely at $v$ and
$w$. Since $\mathcal V$ and $\mathcal W$ are disjoint, the frequency
determines the ordered pair $(v,w)$. Thus the sets $\Sigma_v+\Sigma_w$
are pairwise disjoint.

\begin{lemma}\label{product}
Let $2<p<\infty$ and $1/r=1/2-1/p$, and let $\delta_n=N_n^{-1/r}$
as in \eqref{scales}. Suppose that there is a constant $C\ge1$
such that $\|Q_v\|_{\B(L_p(\Omega_v))}\le C$ for
every $v\in\mathcal V\cup\mathcal W$ and that for each such $v$
at level $n$ there is a linear bijection $S_v:D_v\to\K^{h_n}$ with
\begin{equation}\label{pixels}
 C^{-1}\|S_v f\|_p\le\|f\|_p\le C\|S_v f\|_p,\qquad
 \|f\|_2=\delta_n\|S_v f\|_2\quad(f\in D_v).
\end{equation}
Then each $Q_A$ extends to a bounded projection on $L_p(\Omega)$,
and
\[
 \mathcal Y_p(A)\simeq Y_p(A)\quad(A\subseteq\N),\qquad
 \sup_{A\subseteq\N}\|Q_A\|_{\B(L_p(\Omega))}<\infty .
\]
Both the isomorphism constants and the bound on the projection
norms depend only on $p$ and $C$.
\end{lemma}
\begin{proof}
For $A=\varnothing$ both spaces are zero and $Q_A=0$. Fix a
nonempty $A\subseteq\N$. Recall that for independent mean-zero
random variables $\xi_1,\ldots,\xi_k$ in $L_p$ on a probability
space, Rosenthal's inequality \cite{R} gives
\begin{equation}\label{ros}
 \norm{\sum_j \xi_j}_p\asymp_p
 \left(\sum_j\|\xi_j\|_p^p\right)^{1/p}
 +\left(\sum_j\|\xi_j\|_2^2\right)^{1/2}.
\end{equation}
For completeness, we give the argument for both scalar fields.
Write $M_j=\sum_{i=1}^j\xi_i$, $M_0=0$, $L=\|M_k\|_p$,
$A_0^p=\sum_i\|\xi_i\|_p^p$ and $B_0^2=\sum_i\|\xi_i\|_2^2$.
Orthogonality gives $B_0=\|M_k\|_2\le L$. On a product probability
space take an independent copy $(\xi_i')_i$ of $(\xi_i)_i$ and put
$d_i=\xi_i-\xi_i'$. The $d_i$ are independent and symmetric. Since
$\E(d_i\mid\xi_i)=\xi_i$, conditional Jensen's inequality gives
$\E|\xi_i|^p\le\E|d_i|^p$. Taking the signs independent of both
families and using $p>2$, we obtain
\begin{align*}
 A_0^p&\le \E\sum_i |d_i|^p
 \le \E\Big(\sum_i|d_i|^2\Big)^{p/2}\\
 &\eqby{signs}\E\Big(\E_\varepsilon
           \Big|\sum_i\varepsilon_i d_i\Big|^2\Big)^{p/2}\\
 &\le \E\E_\varepsilon\Big|\sum_i\varepsilon_i d_i\Big|^p
 =\E\Big|\sum_i d_i\Big|^p\le (2L)^p,
\end{align*}
where the last equality follows from the independence and symmetry of
the $d_i$, and the last inequality follows from the triangle inequality.
For the upper estimate, Taylor's formula for $x\mapsto |x|^p$
on $\mathbb R$ or $\mathbb R^2$ gives
\[
 |x+y|^p\le |x|^p+p|x|^{p-2}\Rea(\bar x y)
          +C_p'(|x|^{p-2}|y|^2+|y|^p).
\]
Indeed, the Hessian at $u$ has norm at most $p(p-1)|u|^{p-2}$
and $|x+ty|^{p-2}\lesssim_p |x|^{p-2}+|y|^{p-2}$ for $0\le t\le1$.
Let $\mathcal F_j=\sigma(\xi_1,\ldots,\xi_j)$, with $\mathcal F_0$
trivial. The random variable $|M_{j-1}|^{p-2}\overline{M_{j-1}}$
belongs to $L_{p/(p-1)}$ and is $\mathcal F_{j-1}$-measurable.
Since $\xi_j$ is independent of $\mathcal F_{j-1}$ and has mean zero,
\[
 \E\big(|M_{j-1}|^{p-2}\overline{M_{j-1}}\xi_j\big)
 =\E\big(|M_{j-1}|^{p-2}\overline{M_{j-1}}\,
             \E(\xi_j\mid\mathcal F_{j-1})\big)=0 .
\]
Moreover, $M_{j-1}=\E(M_k\mid\mathcal F_{j-1})$, so that
$\|M_{j-1}\|_p\le L$. By independence and H\"older's inequality,
\[
 \E\big(|M_{j-1}|^{p-2}|\xi_j|^2\big)
 =\E|M_{j-1}|^{p-2}\,\E|\xi_j|^2
 \le L^{p-2}\|\xi_j\|_2^2 .
\]
Applying the preceding Taylor estimate with $x=M_{j-1}$ and $y=\xi_j$,
we obtain
\begin{align*}
 L^p&=\sum_{j=1}^k\big(\E|M_j|^p-\E|M_{j-1}|^p\big)\\
 &\le C_p'\sum_{j=1}^k
       \big(L^{p-2}\|\xi_j\|_2^2+\|\xi_j\|_p^p\big)
 =C_p'(L^{p-2}B_0^2+A_0^p).
\end{align*}
If $L^p\le2C_p'A_0^p$, then $L\le(2C_p')^{1/p}A_0$.
Otherwise $L^p/2\le C_p'L^{p-2}B_0^2$, whence
$L\le(2C_p')^{1/2}B_0$. This proves \eqref{ros}.
 
We next estimate the norm of a trigonometric polynomial $F$ with
spectrum in $\Sigma(A)$. Grouping its Fourier coefficients according
to the pairwise disjoint sets $\Sigma_v+\Sigma_w$, we obtain a finite
sum
\[
 F=\sum_{n\in A}\sum_{(v,w)\in G_n} F_{vw},\qquad
 \supp\widehat F_{vw}\subseteq\Sigma_v+\Sigma_w .
\]
If $F$ is real, then so is each $F_{vw}$, since each of these sets
is symmetric. Set $F_{vw}=0$ for all other pairs. Write $h(v)=h_n$
and $\delta_v=\delta_n$ for a vertex at level $n$.

For each vertex $v$, choose the basis $(f_{vu})_{u=1}^{h(v)}$ of
$D_v$ which $S_v$ maps onto the unit vector basis of $\K^{h(v)}$.
We claim that the products $f_{vu}f_{wb}$ form a basis for the
polynomials with spectrum in $\Sigma_v+\Sigma_w$. Over $\mathbb C$
this holds for the character bases, since $v$ and $w$ are distinct
coordinates, and hence for any choice of bases in the two factors.
Over $\mathbb R$, the symmetry of $\Sigma_v$ implies that the real
and imaginary parts of each complex polynomial with spectrum in
$\Sigma_v$ belong to $D_v$. Thus a real basis of $D_v$ spans the
complex polynomial space over $\mathbb C$ and remains independent
there, as is seen by taking real and imaginary parts of a linear
relation. The same holds for $D_w$. The product basis now consists
of real functions, so conjugating the expansion of a real polynomial
and using uniqueness shows that its coefficients are real.

In particular $F_{vw}\in D_v\otimes D_w$. For $1\le u\le h(v)$
and $1\le b\le h(w)$ put
\[
 z_{vu,wb}=((S_v\otimes S_w)F_{vw})_{ub}.
\]
These are precisely the coefficients of $F_{vw}$ in the product
basis. Consequently $F\mapsto z$ is a linear bijection onto the
finitely supported arrays on the replicated edges at levels in $A$.
Moreover, $\delta_v=\delta_w$ whenever $z_{vu,wb}\ne0$.

Write $\Omega=\Omega_1\times\Omega_2$, where
$\Omega_1=\prod_{v\in\mathcal V}\Omega_v$ and
$\Omega_2=\prod_{w\in\mathcal W}\Omega_w$. We identify functions on
each factor with their pullbacks to the product, and likewise for
the individual coordinates. For $\omega'\in\Omega_2$ put
\[
 f_v=\sum_w F_{vw},\qquad
 g_{vu}(\omega')=(S_v(f_v(\cdot,\omega')))_u .
\]
Fix $\omega'$. As functions of $\omega\in\Omega_1$,
the $f_v(\cdot,\omega')$ are independent and have mean zero. Indeed,
$f_v(\cdot,\omega')$ depends only on $\omega_v$ and belongs to $D_v$,
and $0\notin\Sigma_v$. By \eqref{ros} and \eqref{pixels},
\begin{align*}
 \|F(\cdot,\omega')\|_{L_p(\Omega_1)}
 &\asymp_p
 \left(\sum_v\|f_v(\cdot,\omega')\|_p^p\right)^{1/p}
 +\left(\sum_v\|f_v(\cdot,\omega')\|_2^2\right)^{1/2}\\
 &\asymp_{p,C}
 \left(\sum_{v,u}|g_{vu}(\omega')|^p\right)^{1/p}
 +\left(\sum_{v,u}\delta_v^2|g_{vu}(\omega')|^2\right)^{1/2}.
\end{align*}
Denote the two nonnegative functions of $\omega'$ in the last line
by $a$ and $b$. The constants are independent of $\omega'$, and
\[
 \tfrac12(\|a\|_p+\|b\|_p)\le\max\{\|a\|_p,\|b\|_p\}
 \le\|a+b\|_p\le\|a\|_p+\|b\|_p .
\]
Taking $L_p(\Omega_2)$-norms and using Fubini's theorem, we obtain
\begin{equation}\label{iterate}
 \|F\|_p\asymp_{p,C}
    \left(\sum_{v,u}\|g_{vu}\|_p^p\right)^{1/p}
    +\left\|\left(\sum_{v,u}\delta_v^2|g_{vu}|^2\right)^{1/2}\right\|_p .
\end{equation}
Fix $v$ and $u$. For each $w$ put $h_{vuw}=S_w^{-1}((z_{vu,wb})_b)$.
In the bases chosen above, for each $(v,w)$ we have
\begin{align*}
 F_{vw}(\omega_v,\omega_w)
 &=\sum_{u',b}z_{vu',wb}f_{vu'}(\omega_v)f_{wb}(\omega_w),\\
 (S_v(F_{vw}(\cdot,\omega_w)))_u
 &=\sum_b z_{vu,wb}f_{wb}(\omega_w)=h_{vuw}(\omega_w).
\end{align*}
Summing the second identity over $w$ gives $g_{vu}=\sum_w h_{vuw}$.
The functions $h_{vuw}$ are independent as $w$ varies and have mean
zero since $h_{vuw}\in D_w$ and $0\notin\Sigma_w$. Hence, by
\eqref{ros} and \eqref{pixels},
\begin{align*}
 \|g_{vu}\|_p
 &\asymp_p\Big(\sum_w\|h_{vuw}\|_p^p\Big)^{1/p}
           +\Big(\sum_w\|h_{vuw}\|_2^2\Big)^{1/2}\\
 &\asymp_{p,C}\Big(\sum_{w,b}|z_{vu,wb}|^p\Big)^{1/p}
           +\Big(\sum_{w,b}\delta_w^2|z_{vu,wb}|^2\Big)^{1/2}\\
 &=\Big(\sum_{w,b}|z_{vu,wb}|^p\Big)^{1/p}
           +\delta_v\Big(\sum_{w,b}|z_{vu,wb}|^2\Big)^{1/2},
\end{align*}
where the last equality follows from $\delta_v=\delta_w$ whenever
$z_{vu,wb}\ne0$.
Since $(s+t)^p\asymp_p s^p+t^p$ for $s,t\ge0$, summing over $(v,u)$
gives
\begin{align}
 \sum_{v,u}\|g_{vu}\|_p^p
 &\asymp_{p,C}\sum_{v,u,w,b}|z_{vu,wb}|^p
   +\sum_{v,u}\delta_v^p\Big(\sum_{w,b}|z_{vu,wb}|^2\Big)^{p/2}
 \notag\\
 &=\|z\|_p^p+\|b(z)\|_p^p.\label{firstterm}
\end{align}

For the second term in \eqref{iterate}, introduce independent signs
$\varepsilon_{vu}$ and put
\[
 G_\varepsilon=\sum_{v,u}\varepsilon_{vu}\delta_v g_{vu},\qquad
 a_{wb}=\sum_{v,u}\varepsilon_{vu}\delta_v z_{vu,wb}.
\]
For each choice of signs,
\[
 G_\varepsilon=\sum_w\sum_{v,u}\varepsilon_{vu}\delta_v h_{vuw}
               =\sum_w S_w^{-1}((a_{wb})_b).
\]
For fixed signs the summands in the last sum are independent and
have mean zero, since each belongs to $D_w$ and depends only on
$\omega_w$. In applying \eqref{ros}, we use \eqref{pixels} to
estimate the $L_p$-norm of the $w$th summand by
$\|(a_{wb})_b\|_p$ up to a factor $C$ in either direction. Its
$L_2$-norm is exactly $\delta_w\|(a_{wb})_b\|_2$. Raising the
resulting estimate to the power $p$, we obtain
\begin{equation}\label{signed-g}
 \|G_\varepsilon\|_p^p\asymp_{p,C}
 \sum_{w,b}|a_{wb}|^p+
 \Big(\sum_{w,b}\delta_w^2|a_{wb}|^2\Big)^{p/2}.
\end{equation}
Taking expectations in the first term on the right of
\eqref{signed-g} and using Khintchine's inequality, we obtain
\begin{align*}
 \E_\varepsilon\sum_{w,b}|a_{wb}|^p
 &=\sum_{w,b}\E_\varepsilon
       \Big|\sum_{v,u}\varepsilon_{vu}\delta_v z_{vu,wb}\Big|^p\\
 &\asymp_p\sum_{w,b}\Big(\sum_{v,u}\delta_v^2|z_{vu,wb}|^2\Big)^{p/2}\\
 &=\sum_{w,b}\delta_w^p\Big(\sum_{v,u}|z_{vu,wb}|^2\Big)^{p/2}
 =\|c(z)\|_p^p.
\end{align*}
For the other term put $y_{vu}=(\delta_v\delta_w z_{vu,wb})_{w,b}$.
Since $(\delta_w a_{wb})_{w,b}=\sum_{v,u}\varepsilon_{vu}y_{vu}$,
the Hilbert space estimate proved in Lemma~\ref{square} gives
\begin{align*}
 \E_\varepsilon\Big(\sum_{w,b}\delta_w^2|a_{wb}|^2\Big)^{p/2}
 &=\E_\varepsilon\Big\|\sum_{v,u}\varepsilon_{vu}y_{vu}\Big\|_2^p\\
 &\asymp_p\Big(\sum_{v,u}\|y_{vu}\|_2^2\Big)^{p/2}\\
 &=\Big(\sum_{v,u,w,b}\delta_v^2\delta_w^2|z_{vu,wb}|^2\Big)^{p/2}\\
 &=H(z)^p .
\end{align*}
In the last equality we used the fact that $\delta_v^2\delta_w^2=\delta_n^4$
on each edge at level $n$. Since the constants in
\eqref{signed-g} are independent of the signs, we may take
expectations on both sides and apply the preceding two
estimates. By Khintchine's inequality and Fubini's theorem,
\begin{align*}
 \norm{\Big(\sum_{v,u}\delta_v^2|g_{vu}|^2\Big)^{1/2}}_p^p
 &\asymp_p \int_{\Omega_2}\E_\varepsilon|G_\varepsilon(\omega')|^p
                  \,d\omega'\\
 &=\E_\varepsilon\|G_\varepsilon\|_p^p
 \asymp_{p,C}\|c(z)\|_p^p+H(z)^p .
\end{align*}
Taking $p$th roots here and in \eqref{firstterm}, and substituting
the two estimates in \eqref{iterate}, we obtain
\begin{equation}\label{prod-equivalence}
 \|F\|_p\asymp_{p,C}
 \|z\|_p+\|b(z)\|_p+\|c(z)\|_p+H(z)\asymp\|z\|_{Y_p(A)}.
\end{equation}

It remains to bound $\|Q_A\|$ uniformly in $A$. We first consider
the row variables. For $h\in L_2(\Omega_1)$ put
$h_v=\E(h\mid\omega_v)-\E h$, where we condition on the
$\sigma$-algebra generated by the coordinate map $\omega_v$.
The map $f\mapsto f(\omega_v)$ is an isometry from $L_2(\Omega_v)$
onto the subspace of functions measurable with respect to this
$\sigma$-algebra. Indeed, it preserves norms by the choice of Haar
measure, and its closed range contains all simple functions
measurable with respect to $\omega_v$. Thus $h_v$ is the orthogonal
projection of $h$ onto the mean-zero part of this subspace.
We also regard $h_v$ as a function on $\Omega_v$ under this
identification. Its $L_s$-norm is the same on both spaces whenever
it belongs to $L_s$, including $s=\infty$.

For a finite nonempty $I\subseteq\mathcal V$, define $Th=(h_v)_{v\in I}$
on the disjoint union of the $\Omega_v$, $v\in I$, equipped with the
sum of their Haar measures. We first estimate $T$ over $\mathbb C$
and then restrict to real functions. For $v\ne v'$, independence and
the mean-zero condition give $\langle h_v,h_{v'}\rangle=0$. Moreover,
\[
 \langle h,h_v\rangle
 =\langle\E(h\mid\omega_v),h_v\rangle
 =\langle h_v+\E h,h_v\rangle=\|h_v\|_2^2 .
\]
Consequently,
\begin{equation}\label{section-two}
 \sum_{v\in I}\|h_v\|_2^2
 =\|h\|_2^2-\Big\|h-\sum_{v\in I}h_v\Big\|_2^2\le\|h\|_2^2.
\end{equation}
For $h\in L_\infty(\Omega_1)$, conditional expectation is
contractive in $L_\infty$, so
$\|Th\|_\infty=\max_{v\in I}\|h_v\|_\infty\le2\|h\|_\infty$.
Interpolating this estimate with \eqref{section-two} by the
Riesz--Thorin theorem, with $1/p=(1-\theta)/2$, gives
\begin{equation}\label{section-p}
 \left(\sum_{v\in I}\|h_v\|_p^p\right)^{1/p}
 =\|Th\|_p\le 1^{1-\theta}2^\theta\|h\|_p=2^{1-2/p}\|h\|_p.
\end{equation}
Identify $\widehat\Omega_v$ with its coordinate subgroup in
$\widehat\Omega_1$. For every trigonometric polynomial $h$ on
$\Omega_1$ we then have
\[
 h_v=\sum_{\alpha\in\widehat\Omega_v\setminus\{0\}}
          \widehat h(\alpha)\chi_\alpha,\qquad
 Q_vh_v=\sum_{\alpha\in\Sigma_v}\widehat h(\alpha)\chi_\alpha .
\]
Indeed, a character with a nonzero frequency in a coordinate other
than $v$ has conditional expectation zero given $\omega_v$, by
independence. The subtraction of $\E h$ removes the constant term.
Only finitely many $h_v$ are nonzero. Choose a finite nonempty
$I$ containing their indices. The bounds in \eqref{section-two}
and \eqref{section-p} are independent of this choice. If $h$ is
real, both Fourier sums are real by symmetry. Each $Q_v$ is an
orthogonal projection on $L_2(\Omega_v)$ and has norm at most $C$
on $L_p(\Omega_v)$ over the given scalar field. Since the functions
$Q_vh_v$ are independent and have mean zero, we obtain, for every
choice of signs $(\epsilon_v)_v$,
\begin{align*}
 \norm{\sum_v\epsilon_v Q_vh_v}_p
 &\overset{\text{\eqref{ros}}}{\lesssim}_p
 \Big(\sum_v\|Q_vh_v\|_p^p\Big)^{1/p}
             +\Big(\sum_v\|Q_vh_v\|_2^2\Big)^{1/2}\\
 &\le C\Big(\sum_v\|h_v\|_p^p\Big)^{1/p}
             +\Big(\sum_v\|h_v\|_2^2\Big)^{1/2}\\
 &\overset{\text{\eqref{section-p}, \eqref{section-two}}}{\le}
 C2^{1-2/p}\|h\|_p+\|h\|_2\le(C2^{1-2/p}+1)\|h\|_p .
\end{align*}
The same estimate holds for the column variables. By density, the
two signed sums extend to bounded operators $U_\epsilon$ on
$L_p(\Omega_1)$ and $V_{\epsilon'}$ on $L_p(\Omega_2)$, respectively.
For a trigonometric polynomial $h$ on $\Omega$ we therefore have
\[
 \int_{\Omega_2}\|U_\epsilon(h(\cdot,\omega'))\|_p^p\,d\omega'
 \lesssim_{p,C}\int_{\Omega_2}\|h(\cdot,\omega')\|_p^p\,d\omega'
 =\|h\|_p^p .
\]
The analogous estimate for $V_{\epsilon'}$ follows by interchanging
the two variables. Thus the two operators, acting in their respective
variables, extend boundedly to $L_p(\Omega)$, uniformly in the signs.
Applying the formulas for the coordinate projections to the two
factors of a character $\chi_\alpha(\omega)\chi_\beta(\omega')$,
we get
\[
 U_\epsilon V_{\epsilon'}(\chi_\alpha\chi_\beta)
 =\begin{cases}
 \epsilon_v\epsilon'_w\chi_\alpha\chi_\beta,
      &\alpha\in\Sigma_v,\ \beta\in\Sigma_w,\\
 0,&\text{otherwise}.
 \end{cases}
\]
For real scalars, the formula is read on the real and imaginary
parts of each character. Indeed, the multiplier takes the same
real value at opposite frequencies. Taking all signs equal to one
gives a bounded operator $Q_{\rm all}$. On trigonometric polynomials
it fixes the products in $D_v\otimes D_w$ and discards all other
frequencies. By density it is a projection onto the closed linear
span of these products for $(v,w)\in\mathcal V\times\mathcal W$.
 
For arbitrary signs $(\epsilon_v)_v$ and $(\epsilon'_w)_w$, denote
the composition of the row and column operators by
$T_{\epsilon,\epsilon'}$. For $F_{vw}\in D_v\otimes D_w$ we have
\[
 T_{\epsilon,\epsilon'}F_{vw}=\epsilon_v\epsilon'_wF_{vw},
 \qquad T_{\epsilon,\epsilon'}^2F_{vw}=F_{vw}.
\]
In particular, if $F=\sum_{v,w}F_{vw}$ is a finite sum over
arbitrary pairs, then
\[
 \|F\|_p=\|T_{\epsilon,\epsilon'}^2 F\|_p
 \lesssim_{p,C}\|T_{\epsilon,\epsilon'}F\|_p
 \lesssim_{p,C}\|F\|_p .
\]
Let $(\epsilon_v)_v$ and $(\epsilon'_w)_w$ be two families of
random signs, all mutually independent. The products
$\epsilon_v\epsilon'_w$ need not be mutually independent. For a
finite scalar matrix $(a_{vw})$ we therefore first fix the column
signs and apply Khintchine's inequality in the row signs. We then
apply the Hilbert space estimate from the proof of
Lemma~\ref{square} to the vectors $(a_{vw})_v$ indexed by $w$.
This gives
\begin{align*}
 \E_{\epsilon,\epsilon'}\Big|\sum_{v,w}\epsilon_v\epsilon'_w a_{vw}\Big|^p
 &\asymp_p\E_{\epsilon'}\Big(\sum_v
                    \Big|\sum_w\epsilon'_w a_{vw}\Big|^2\Big)^{p/2}\\
 &=\E_{\epsilon'}\Big\|\sum_w\epsilon'_w(a_{vw})_v\Big\|_2^p
 \asymp_p\Big(\sum_{v,w}|a_{vw}|^2\Big)^{p/2}.
\end{align*}
Putting $a_{vw}=F_{vw}(\omega,\omega')$, integrating over $\Omega$
and using the preceding two-sided estimate for $T_{\epsilon,\epsilon'}$,
we obtain
\begin{equation}\label{all-pairs}
 \begin{aligned}
 \norm{\sum_{v,w}F_{vw}}_p
 &\asymp_{p,C}\left(\E_{\epsilon,\epsilon'}
             \|T_{\epsilon,\epsilon'}F\|_p^p\right)^{1/p}\\
 &\asymp_p\norm{\Big(\sum_{v,w}|F_{vw}|^2\Big)^{1/2}}_p .
 \end{aligned}
\end{equation}
For a trigonometric polynomial $h$ on $\Omega$, let $F_{vw}$ be
its Fourier projection onto $\Sigma_v+\Sigma_w$ for every
$(v,w)\in\mathcal V\times\mathcal W$. By disjointness of these
sets, only finitely many $F_{vw}$ are nonzero. We have
\[
 Q_{\rm all}h=\sum_{v,w}F_{vw},\qquad
 Q_Ah=\sum_{(v,w)\in\mathcal E_A}F_{vw},\qquad
 \mathcal E_A=\bigcup_{n\in A}G_n,
\]
where the second identity follows from \eqref{productsets}.
Applying \eqref{all-pairs} first to $Q_Ah$ and then to $Q_{\rm all}h$,
we obtain
\begin{align*}
 \|Q_Ah\|_p
 &\lesssim_{p,C}\norm{\Big(\sum_{(v,w)\in\mathcal E_A}|F_{vw}|^2\Big)^{1/2}}_p
 \le\norm{\Big(\sum_{v,w}|F_{vw}|^2\Big)^{1/2}}_p\\
 &\lesssim_{p,C}\|Q_{\rm all}h\|_p\lesssim_{p,C}\|h\|_p .
\end{align*}
This proves the uniform bound on the polynomials, and hence on
$L_p(\Omega)$ by density. The multiplier identity shows that the
extension has range $\mathcal Y_p(A)$. Given $F\in\mathcal Y_p(A)$,
choose trigonometric polynomials $h_j$ converging to $F$ in
$L_p(\Omega)$. Then $Q_Ah_j\to Q_AF=F$, so the polynomials with
spectrum in $\Sigma(A)$ are dense in $\mathcal Y_p(A)$. By
\eqref{prod-equivalence} the coefficient map and its inverse on
finitely supported arrays are bounded with constants depending only
on $p$ and $C$. Both maps therefore extend by continuity to the
respective completions, and their compositions are the identity
by density. This proves the asserted isomorphism.
\end{proof}

The proof also shows that all the spaces $\mathcal Y_p(A)$ are complemented
in the same tensor product. Indeed, for any finitely supported family
$(f_v)_{v\in\mathcal V}$ with $f_v\in D_v$, \eqref{ros} and
\eqref{pixels} give
\[
 \norm{\sum_{v\in\mathcal V}f_v}_p\asymp_{p,C}
 \max\left\{\Big(\sum_v\|S_vf_v\|_p^p\Big)^{1/p},
            \Big(\sum_v\delta_v^2\|S_vf_v\|_2^2\Big)^{1/2}\right\}
 .
\]
The same estimate holds for the column variables. Let $X$ and $Z$
be the closed spans of the $D_v$, $v\in\mathcal V$, and of the
$D_w$, $w\in\mathcal W$, in $L_p(\Omega_1)$ and $L_p(\Omega_2)$,
respectively. The preceding lower bound shows that if
$\sum_v f_v=0$, then $S_v f_v=0$ for every $v$, so each $f_v=0$.
Thus the map $\sum_v f_v\mapsto(S_v f_v)_v$ is well defined, and
its range consists of all finitely supported scalar arrays since
each $S_v$ is onto. The two bounds identify $X$ with the completion of these
arrays in the maximum of the
$\ell_p$-norm and the weighted $\ell_2$-norm with weights
$w_{vu}=\delta_v$. This space is isomorphic to Rosenthal's $X_p$,
since the weights satisfy Rosenthal's condition \cite{R}
\[
 \sum_{(v,u):\,w_{vu}<\epsilon} w_{vu}^r=\infty
 \qquad(\epsilon>0).
\]
To see this, choose $n$ with $\delta_n<\epsilon$. There are
infinitely many row vertices at level $n$, each contributing $h_n$
terms equal to $\delta_n^r>0$. The same argument for the column
vertices gives $Z\simeq X_p$.

The closed linear span in $L_p(\Omega)$ of the products $fg$,
$f\in X$, $g\in Z$, is precisely $\ran Q_{\rm all}$
(see also \cite[Section~1]{A}). Indeed, all the products spanning
$\ran Q_{\rm all}$ belong to this space. Conversely, approximate
$f$ and $g$ by finite sums $f_j$ and $g_j$ from the respective
families. By independence,
\[
 \|fg-f_jg_j\|_p
 \le \|f-f_j\|_p\|g\|_p+\|f_j\|_p\|g-g_j\|_p\longrightarrow0 .
\]
As $f_jg_j\in\ran Q_{\rm all}$, this proves the converse inclusion.
Finally $Q_{\rm all}Q_A=Q_A$ on polynomials and hence on $L_p(\Omega)$.
Thus $Q_A$ restricts to a bounded projection of this closed span
onto $\mathcal Y_p(A)$.

We now give two choices of the groups $\Omega_v$ and the sets
$\Sigma_v$. In both constructions the frequencies are independent of
$p$. We shall use the first construction when $\widehat G$ has
unbounded exponent and the second when it has bounded exponent.

\begin{proposition}\label{models}
For each of the following two choices of $\Omega_v$, $N_n$ and
$h_n$ at level $n$, there are symmetric sets $\Sigma_v$ independent
of $p$ for which the hypotheses of Lemma~\ref{product} hold for
every $2<p<\infty$. In the second case the prime $q$ is fixed.
\[
\begin{array}{c|c|c}
 \Omega_v & N_n & h_n\\ \hline
 \T^2 & 2^{n^2}+1 & 2N_n\\
 (\Z/q\Z)^{1+n^2}\quad(q\text{ prime}) & q^{n^2} &
                       \min\{q-1,2\}N_n
\end{array}
\]
In either case the projections determined by these sets satisfy
$\sup_{A\subseteq\N}\|Q_A\|_{\B(L_s(\Omega))}<\infty$
for every $1<s<\infty$.
\end{proposition}
\begin{proof}
Fix $2<p<\infty$ and put $1/r=1/2-1/p$. We first estimate the
Fourier projections over $\mathbb C$. The symmetry of the frequency
sets then allows us to restrict these projections to real functions.
In both cases we use a real orthonormal system
$(\varphi_\alpha)_{\alpha=1}^b$ with
$\sum_\alpha|\varphi_\alpha(x)|^2=b\le2$. For $a\in\K^b$,
orthonormality and the Cauchy--Schwarz inequality give
\begin{equation}\label{twodim}
 \|a\|_p\le\|a\|_2
 =\norm{\sum_\alpha a_\alpha\varphi_\alpha}_2
 \le\norm{\sum_\alpha a_\alpha\varphi_\alpha}_p
 \le\sqrt b\,\|a\|_2\le b^{1-1/p}\|a\|_p .
\end{equation}
 
Suppose first that $\Omega_v=\T^2$. Put $b=2$, $N=N_n$,
$M=(N-1)/2$, and
\[
 \begin{gathered}
 \Sigma_v=\{-1,1\}\times([-M,M]\cap\Z),
 \varphi_1(x)=\sqrt2\cos(2\pi x),\qquad
 \varphi_2(x)=\sqrt2\sin(2\pi x),\\
 D_v=\left\{\sum_{\alpha=1}^2\varphi_\alpha(x)P_\alpha(y):
                   \deg P_\alpha\le M\right\}.
 \end{gathered}
\]
Here the $P_\alpha$ are trigonometric polynomials. The two functions
$\varphi_1,\varphi_2$ form an orthonormal basis of the first-variable
space with frequencies $\{-1,1\}$ over either scalar field. Thus the
representation is unique, with real $P_\alpha$ when $f$ is real.
Over $\mathbb C$, the projection in the first variable has norm at
most two, since each projection onto a single frequency has norm
one. In the second variable, let
$M_kf(t)=e^{2\pi\mathrm i kt}f(t)$ and let $\Pi_+$ be the projection
onto the nonnegative frequencies. Testing on characters gives
\[
 \Pi_{[-M,M]}=M_{-M}\Pi_+M_M-M_{M+1}\Pi_+M_{-M-1}.
\]
Each $M_k$ is an isometry. Thus the M.~Riesz theorem \cite{Z} gives
$\sup_M\|\Pi_{[-M,M]}\|_{\B(L_s(\T))}\le2\|\Pi_+\|_{\B(L_s(\T))}<\infty$
for every $1<s<\infty$. Applying the two projections successively
and using Fubini's theorem gives a bound for $\|Q_v\|$ independent
of $M$. The sets $\{-1,1\}$ and $[-M,M]\cap\Z$ are symmetric,
so both coordinate projections preserve real-valued functions.
The same bound therefore holds over $\mathbb R$.
To verify \eqref{pixels}, we use the following sampling estimate
for $\deg P\le M$ and $1<s<\infty$.
\begin{equation}\label{mz}
       \left(N^{-1}\sum_{j=0}^{N-1}|P(j/N)|^s\right)^{1/s}
                              \asymp_s\|P\|_s .
\end{equation}
For $0\le j<N$, put $I_j=[j/N,(j+1)/N]$. Since $s>1$, the
function $|P|^s$ is continuously differentiable, with derivative
zero at every zero of $P$. Its derivative is bounded in absolute
value by $s|P|^{s-1}|P'|$. Thus, for $t\in I_j$,
\[
 |P(j/N)|^s\le |P(t)|^s+s\int_{I_j}|P(u)|^{s-1}|P'(u)|\,du.
\]
Integrating over $I_j$ and using $|I_j|=1/N$, we get
\[
 \frac1N|P(j/N)|^s\le\int_{I_j}|P(t)|^s\,dt
    +\frac{s}{N}\int_{I_j}|P(u)|^{s-1}|P'(u)|\,du .
\]
Summing over $j$ and applying H\"older's inequality followed by
Bernstein's inequality \cite{Z}, we obtain
\begin{align*}
 \frac1N\sum_j|P(j/N)|^s
 &\le\|P\|_s^s+\frac{s}{N}\int_\T |P|^{s-1}|P'|\\
 &\le\|P\|_s^s+\frac{s}{N}\|P\|_s^{s-1}\|P'\|_s\\
 &\le\Big(1+\frac{2\pi Ms}{N}\Big)\|P\|_s^s
 \le(1+\pi s)\|P\|_s^s,
\end{align*}
where we have used $2M<N$ in the last inequality.
For the reverse inequality, let $1/s+1/s'=1$, take $g\in L_{s'}(\T)$
and let $g_M$ be its Fourier projection onto $[-M,M]$. Since $P$ has
degree at most $M$, pairing it with $g$ uses only the Fourier
coefficients of $g_M$. Moreover, $P\overline{g_M}$ has degree at
most $2M<N$. As $N^{-1}\sum_{j=0}^{N-1}\exp(2\pi\mathrm i kj/N)=0$
for $0<|k|<N$, its integral equals its average over the sampling
points. Thus, using the interval projection bound obtained above
from the M.~Riesz theorem, we have
\[
 \int_\T P\overline g
 =\int_\T P\overline{g_M}
 =N^{-1}\sum_jP(j/N)\overline{g_M(j/N)},\qquad
 \|g_M\|_{s'}\lesssim_s\|g\|_{s'} .
\]
By H\"older's inequality and the upper bound at $s'$,
\begin{align*}
 \left|\int_\T P\overline g\right|
 &\le\left(\frac1N\sum_j|P(j/N)|^s\right)^{1/s}
      \left(\frac1N\sum_j|g_M(j/N)|^{s'}\right)^{1/s'}\\
 &\lesssim_s \left(\frac1N\sum_j|P(j/N)|^s\right)^{1/s}\|g\|_{s'}.
\end{align*}
Taking the supremum over $\|g\|_{s'}\le1$ proves \eqref{mz}. Define
\[
 S_v f=\big(N^{-1/p}P_\alpha(j/N)\big)_{\alpha=1,2;\ 0\le j<N}.
\]
Since $-M,\ldots,M$ form a complete system of residues modulo $N$,
for any scalars $c_0,\ldots,c_{N-1}$ there is a unique trigonometric
polynomial $P$ of degree at most $M$ with $P(j/N)=c_j$. Indeed,
discrete Fourier inversion gives
\[
 \widehat P(k)=\frac1N\sum_{j=0}^{N-1}c_j\exp(-2\pi\mathrm i kj/N)
 \qquad (|k|\le M).
\]
For real data, $\widehat P(-k)=\overline{\widehat P(k)}$, so $P$ is
real. Applying this to the two sets of samples after multiplying
the prescribed coordinates by $N^{1/p}$ proves that $S_v$ is
bijective over either field. By \eqref{twodim} and \eqref{mz},
\[
 \|f\|_p^p\asymp_p\sum_\alpha\|P_\alpha\|_p^p
 \asymp_p\frac1N\sum_{\alpha,j}|P_\alpha(j/N)|^p=\|S_vf\|_p^p .
\]
Since $|P_\alpha|^2$ has degree at most $2M<N$, its integral
equals its average over the $N$ sampling points. By orthonormality,
\begin{align*}
 \|f\|_2^2&=\sum_\alpha\|P_\alpha\|_2^2
 =\frac1N\sum_{\alpha,j}|P_\alpha(j/N)|^2\\
 &=N^{2/p-1}\|S_vf\|_2^2=\delta_n^2\|S_vf\|_2^2 .
\end{align*}

Now let $H=\Z/q\Z$ and $\Omega_v=H\times H^{n^2}$.
Identifying $\widehat H$ with $H$, put
\[
 \Sigma_v=\{-1,1\}\times H^{n^2},\qquad b=\min\{q-1,2\} .
\]
For $q=2$ take $\varphi_1(x)=(-1)^x$. For $q>2$ take
$\varphi_1(x)=\sqrt2\cos(2\pi x/q)$ and
$\varphi_2(x)=\sqrt2\sin(2\pi x/q)$. For $q=2$ the two frequencies
coincide, whereas for $q>2$ the characters of frequencies $1$ and
$-1$ are orthogonal. In the latter case their normalized sum and
their normalized difference divided by $\mathrm i$ give
$\varphi_1$ and $\varphi_2$, respectively. In either case the
system is orthonormal and $\sum_\alpha|\varphi_\alpha(x)|^2=b$.
For each allowed frequency in the first variable, $\Sigma_v$
contains every frequency in the second. Thus the coefficients
$P_\alpha$ in the expansion below may be arbitrary functions on
$H^{n^2}$. In terms of this expansion we define $S_v$ by
\[
 f(x,y)=\sum_{\alpha=1}^b\varphi_\alpha(x)P_\alpha(y),\qquad
 S_v f=\big(N_n^{-1/p}P_\alpha(y)\big)_{\alpha,y},
\]
where $|H^{n^2}|=q^{n^2}=N_n$. The expansion is unique by
orthonormality. Conversely, multiplying the $(\alpha,y)$-coordinate
by $N_n^{1/p}$ recovers $P_\alpha(y)$, so every vector in
$\K^{bN_n}$ determines a unique $f\in D_v$. Thus $S_v$ is bijective.
The set $\{-1,1\}$ has $b$ elements in $H$. By H\"older's inequality,
the projection onto the span of each character has norm one. Since
$Q_v$ acts only in the first variable, Fubini's theorem gives
$\|Q_v\|\le b$. Applying \eqref{twodim} for each $y$, we obtain
\[
 \|f\|_p^p=\frac1{N_n}\sum_y
      \Big\|\sum_{\alpha=1}^b\varphi_\alpha P_\alpha(y)\Big\|_{L_p(H)}^p
 \asymp_p\frac1{N_n}\sum_{\alpha,y}|P_\alpha(y)|^p.
\]
The last expression equals $\|S_vf\|_p^p$. By orthonormality of
$(\varphi_\alpha)_{\alpha=1}^b$ in $L_2(H)$, we also have
\begin{align*}
 \|f\|_2^2
 &=\frac1{N_n}\sum_y\Big\|\sum_{\alpha=1}^b
                 \varphi_\alpha P_\alpha(y)\Big\|_{L_2(H)}^2\\
 &=\frac1{N_n}\sum_{\alpha,y}|P_\alpha(y)|^2
 =N_n^{2/p-1}\|S_vf\|_2^2=\delta_n^2\|S_vf\|_2^2 .
\end{align*}
This proves \eqref{pixels} with constants independent of $n$ and $q$.

Since $p>2$ was arbitrary and the sets $\Sigma_v$ are independent
of $p$, Lemma~\ref{product} gives the uniform bound for every
$2<s<\infty$ by taking $p=s$. For $s=2$ the projections are
orthogonal. Let $1<s<2$ and put $s'=s/(s-1)$. For trigonometric
polynomials $f,g$ the symmetry of $\Sigma(A)$ gives
\[
 \int_\Omega (Q_A f)g
 =\sum_{\gamma\in\Sigma(A)}\widehat f(\gamma)\widehat g(-\gamma)
 =\int_\Omega f(Q_A g).
\]
By density, the trigonometric polynomials of $L_{s'}$-norm at most
one are dense in the unit ball of $L_{s'}(\Omega)$. Indeed, if
$g_j\to g$ in $L_{s'}$ and $\|g\|_{s'}\le1$, then
$g_j/\max\{1,\|g_j\|_{s'}\}\to g$ as well. Thus for any
trigonometric polynomial $f$, duality gives
\[
 \|Q_A f\|_s
 =\sup_{\substack{g\ {\rm polynomial}\\\|g\|_{s'}\le1}}
      \Big|\int_\Omega f(Q_A g)\Big|
 \le \|f\|_s\|Q_A\|_{\B(L_{s'}(\Omega))}.
\]
The bound on $L_{s'}(\Omega)$ is uniform in $A$. Extending by
density from the polynomials to $L_s(\Omega)$ proves the assertion.
\end{proof}

\section{Proof of Theorem~\ref{main}}\label{sec:transfer}

We transfer the constructions of Section~\ref{sec:product} to an
arbitrary infinite compact abelian group $G$. When $\widehat G$ has
unbounded exponent, the following lemma allows us to replace the
circle variables in the first construction, one at a time, by
characters of $G$. A single choice of characters works for all
$1<s<\infty$. When $\widehat G$ has bounded exponent, we shall
realize the product group in the second construction as a quotient
of $G$.
Write $\Omega=\T^\N$ and identify its dual with the group
$\Z^{(\N)}$ of finitely supported integer sequences. For $m\in\Z$
put $e_m(u)=\exp(2\pi\mathrm i mu)$. Then
$\chi_k(t)=\prod_j e_{k_j}(t_j)$ for $k\in\Z^{(\N)}$.
For $\gamma\in\widehat G$ write $\chi_\gamma=e_1\circ\theta_\gamma$,
where $\theta_\gamma:G\to\T$ is a continuous homomorphism.

\begin{lemma}\label{transfer}
Let $G$ be a compact abelian group whose dual has unbounded exponent,
and let $(a_j)_{j\ge1}$ be a sequence of positive integers. Put
\[
 \F=\{k\in\Z^{(\N)}:|k_j|\le a_j\text{ for all }j\}.
\]
There exist $\gamma_j\in\widehat G$ such that the homomorphism
$\Phi:\Z^{(\N)}\to\widehat G$ given by $\Phi(k)=\sum_j k_j\gamma_j$
is injective on $\F$ and has the following property. Define $U$
on complex trigonometric polynomials by linear extension of
$U\chi_k=\chi_{\Phi(k)}$. Then
\begin{equation}\label{trans}
 \|Uf\|_{L_s(G)}\asymp_s\|f\|_{L_s(\Omega)}
 \quad(1<s<\infty,\ \supp\widehat f\subseteq\F)
\end{equation}
for every trigonometric polynomial $f$ with the indicated spectrum.
Since $\Phi(-k)=-\Phi(k)$, the operator $U$ preserves real-valued
polynomials. For $1<s<\infty$ put $s'=s/(s-1)$. If
$\Sigma=-\Sigma\subseteq\F$ and $Q=\Pi_\Sigma$ is
bounded on $L_s(\Omega)$ and $L_{s'}(\Omega)$, then
\begin{align}
 L_s(G;\Phi(\Sigma))&\simeq L_s(\Omega;\Sigma), \label{range}\\
 \|\Pi_{\Phi(\Sigma)}\|_{\B(L_s(G))}
 &\lesssim_s\|Q\|_{\B(L_s(\Omega))}\|Q\|_{\B(L_{s'}(\Omega))}.
                                                        \label{dualproj}
\end{align}
\end{lemma}
\begin{proof}
We first work over $\mathbb C$. Given a finite set
$D\subseteq\widehat G$ and an integer $m\ge1$, we claim that there
exists $\gamma\in\widehat G$ such that
\begin{equation}\label{gap}
           k\gamma\notin D\qquad(0<|k|\le m).
\end{equation}
Indeed, if $m!\widehat G$ were finite, say of cardinality $b$, then
$bm!\gamma=0$ for every $\gamma\in\widehat G$, contrary to the
assumption on $\widehat G$. Hence $m!\widehat G$ is infinite.
Since the following union is finite, we may choose
\[
        m!\gamma\notin\bigcup_{0<|k|\le m}(m!/k)D .
\]
If $k\gamma\in D$ for some $0<|k|\le m$, multiplication by the
integer $m!/k$ contradicts the choice of $\gamma$.

For $h\in C(G\times\T)$ put
\[
 I_\gamma h=\int_G h(x,\theta_\gamma(x))\,dx,\qquad
 Ih=\int_{G\times\T}h(x,u)\,dx\,du .
\]
Given a compact set $\mathcal K\subseteq C(G\times\T)$ and
$\rho>0$, we may choose $\gamma$ so that \eqref{gap} holds and
\begin{equation}\label{net}
             \sup_{h\in\mathcal K}|I_\gamma h-Ih|<\rho .
\end{equation}
Indeed, choose a finite $\rho/6$-net in $\mathcal K$ and approximate each
member of the net in the uniform norm to within $\rho/6$ by a trigonometric
polynomial \cite{Ru}. For each frequency $(\eta,k)$ occurring in these
polynomials, adjoin $-\eta$ to $D$ and increase $m$ if necessary so that
$m\ge|k|$. For $\gamma$ chosen as above with these enlarged parameters,
\[
 I_\gamma(\chi_\eta e_k)=\one_{\{\eta+k\gamma=0\}}
 =\one_{\{\eta=0,\ k=0\}}=I(\chi_\eta e_k).
\]
For $h\in\mathcal K$, choose a point $h_0$ of the net within
$\rho/6$ of $h$ and let $P$ be the polynomial approximating $h_0$.
Then $\|h-P\|_\infty\le\|h-h_0\|_\infty+\|h_0-P\|_\infty<\rho/3$.
Hence
\[
 |I_\gamma h-Ih|\le |I_\gamma(h-P)|+|I_\gamma P-IP|+|I(P-h)|
 \le2\rho/3<\rho,
\]
which proves \eqref{net}.

We choose $(\gamma_j)_{j\ge1}$ inductively. For $j\ge1$, let
$\epsilon_j=2^{-j-2}$ and $r_j=j+2+\max_{i\le j}a_i$. Having chosen
$\gamma_1,\ldots,\gamma_{j-1}$, put
\[
 \begin{aligned}
 D_j&=\Big\{\sum_{i<j}h_i\gamma_i:h_i\in\Z,\ |h_i|\le2a_i\Big\},\\
 \mathcal P_j&=\spn\Big\{\chi_{\sum_{i<j}k_i\gamma_i}(x)e_{k_j}(u):
                        k_i\in\Z,\ |k_i|\le a_i,\ 1\le i\le j\Big\},\\
 \mathcal K_j&=\{|P|^s:P\in\mathcal P_j,\ \|P\|_2=1,\ 1\le s\le r_j\}.
 \end{aligned}
\]
Since $\mathcal P_j$ is finite dimensional, its $L_2$-unit sphere
is compact in the uniform norm as well. In particular, the uniform
norms of its members are bounded by some $M_j$. The map
$(z,s)\mapsto |z|^s$ is uniformly continuous on
$\{z\in\mathbb C:|z|\le M_j\}\times[1,r_j]$. Hence $(P,s)\mapsto|P|^s$
is continuous from the product of this sphere with $[1,r_j]$ into
$C(G\times\T)$, so $\mathcal K_j$ is compact. As $\|P\|_2=1$
implies $I(|P|^s)>0$ for every $s\in[1,r_j]$, the continuous
functional $I$ is strictly positive on $\mathcal K_j$. By
compactness, $c_j=\min_{h\in\mathcal K_j}Ih>0$.

By the preceding approximation argument, we may choose $\gamma_j$
so that \eqref{gap} holds for $D=D_j$ and $m=2a_j$, and
\eqref{net} holds for $\mathcal K=\mathcal K_j$ and
$\rho=\epsilon_jc_j$. If $P\in\mathcal P_j$, $\|P\|_2=1$ and
$1\le s\le r_j$, then
\[
 |I_{\gamma_j}(|P|^s)-I(|P|^s)|
 \le\epsilon_j c_j\le\epsilon_j I(|P|^s).
\]
For nonzero $P\in\mathcal P_j$, apply this inequality to
$P/\|P\|_2$ and multiply by $\|P\|_2^s$. The result is
\[
 (1-\epsilon_j)I(|P|^s)\le I_{\gamma_j}(|P|^s)
 \le (1+\epsilon_j)I(|P|^s).
\]
It also holds for $P=0$. Taking $s$th roots and using
$1-\epsilon_j\le(1-\epsilon_j)^{1/s}$ and
$(1+\epsilon_j)^{1/s}\le1+\epsilon_j$, we obtain
\begin{equation}\label{step}
 (1-\epsilon_j)\|P\|_{L_s(G\times\T)}
 \le\|P(\cdot,\theta_{\gamma_j}(\cdot))\|_{L_s(G)}
 \le(1+\epsilon_j)\|P\|_{L_s(G\times\T)}
\end{equation}
for $P\in\mathcal P_j$ and $1\le s\le r_j$.

If $k\ne k'$ in $\F$ and $j=\max\{i:k_i\ne k'_i\}$, then
\[
 \Phi(k)=\Phi(k')\ \Longrightarrow\
 (k_j-k'_j)\gamma_j=\sum_{i<j}(k'_i-k_i)\gamma_i\in D_j ,
\]
contrary to \eqref{gap}, since $0<|k_j-k'_j|\le2a_j$. Thus $\Phi$
is injective on $\F$.
 
In particular, the substitution $u=\theta_{\gamma_j}(x)$ preserves
the distinctness of the characters spanning $\mathcal P_j$.
Indeed, extend each tuple $(k_1,\ldots,k_j)$ by zeros to obtain an
element of $\F$. The substituted character has frequency $\Phi(k)$,
so equality of two such frequencies forces equality of the tuples.
By orthogonality before and after the substitution, we obtain
$\|P(\cdot,\theta_{\gamma_j}(\cdot))\|_2=\|P\|_2$.
Suppose that $s>r_j$. Then $s>2$, $j<s$ and $a_i<s$ for $i\le j$.
The number of frequencies on either side of \eqref{step} is at most
$\prod_{i=1}^j(2a_i+1)\le(2s+1)^s$.
Let $P_*$ denote either $P$ or $P(\cdot,\theta_{\gamma_j}(\cdot))$,
and let $D$ be its spectrum. By Cauchy--Schwarz and Parseval,
\begin{align*}
 \|P_*\|_2\le\|P_*\|_s\le\|P_*\|_\infty
 &\le\sum_{\nu\in D}|\widehat P_*(\nu)|\\
 &\le |D|^{1/2}\Big(\sum_{\nu\in D}|\widehat P_*(\nu)|^2\Big)^{1/2}
 \le(2s+1)^{s/2}\|P\|_2 .
\end{align*}
Thus, if $s>r_j$, the quotient of the two $L_s$-norms for $P\ne0$
lies between $(2s+1)^{-s/2}$ and $(2s+1)^{s/2}$.

Fix $1<s<\infty$ and a trigonometric polynomial $f$ with spectrum
in $\F$. Put $f_0(x,t_1,t_2,\ldots)=f(t_1,t_2,\ldots)$ and, for $j\ge1$,
\[
 f_j(x,t_{j+1},\ldots)
 =f(\theta_{\gamma_1}(x),\ldots,\theta_{\gamma_j}(x),t_{j+1},\ldots).
\]
We take the norm of $f_j$ with respect to Haar probability measure
on $G\times\prod_{i>j}\T$. In particular, $\|f_0\|_s=\|f\|_s$.
For fixed $t'=(t_{j+1},t_{j+2},\ldots)$, the function
$(x,t_j)\mapsto f_{j-1}(x,t_j,t')$ belongs to $\mathcal P_j$.
Indeed, each character $\chi_k$ in $f$ contributes a scalar multiple
of $\chi_{\sum_{i<j}k_i\gamma_i}(x)e_{k_j}(t_j)$, with the scalar
depending only on $t'$. For $s\le r_j$, \eqref{step} gives
\begin{align*}
 \|f_j\|_s^s
 &=\int\!\int_G|f_{j-1}(x,\theta_{\gamma_j}(x),t')|^s\,dx\,dt'\\
 &\le(1+\epsilon_j)^s
       \int\!\int_{G\times\T}|f_{j-1}(x,t_j,t')|^s\,dx\,dt_j\,dt'\\
 &=(1+\epsilon_j)^s\|f_{j-1}\|_s^s .
\end{align*}
Using the lower estimate in \eqref{step} in the same integral, we get
$\|f_j\|_s\ge(1-\epsilon_j)\|f_{j-1}\|_s$. If $s>r_j$, integrating
the estimates for $P_*$ instead gives
\[
 (2s+1)^{-s/2}\|f_{j-1}\|_s\le\|f_j\|_s
 \le (2s+1)^{s/2}\|f_{j-1}\|_s .
\]
Choose $m$ so that $f$ depends only on the first $m$ coordinates.
Then $f_m=Uf$. Since $r_j\ge j+2$, there are fewer than $s$ indices
$j\le m$ for which $s>r_j$. The product of the upper bounds for
these indices is at most $C_s=(2s+1)^{s^2/2}$, and that of the lower
bounds is at least $C_s^{-1}$. For all other indices the bounds
are $1+\epsilon_j$ and $1-\epsilon_j$, respectively. Multiplying
the estimates and using $0<1-\epsilon_j<1<1+\epsilon_j$, we obtain
\[
 C_s^{-1}\prod_{j=1}^\infty(1-\epsilon_j)\|f\|_s
 \le\|Uf\|_s\le C_s\prod_{j=1}^\infty(1+\epsilon_j)\|f\|_s.
\]
Since $\sum_j\epsilon_j<\infty$ and $0<\epsilon_j<1$, the first
product is positive and the second is finite. This proves
\eqref{trans} with constants depending only on $s$. In particular,
the sequence $(\gamma_j)$ was chosen without fixing $s$.

It remains to prove \eqref{range} and \eqref{dualproj}. Fix
$1<s<\infty$ and put $s'=s/(s-1)$. For $t\in\{s,s'\}$ define
$B_t=UQ$ on trigonometric polynomials. Since the spectrum of
$Qf$ is contained in $\Sigma\subseteq\F$, we can apply
\eqref{trans} to $Qf$ to obtain
\[
 \|B_t f\|_{L_t(G)}\le C(t)\|Q f\|_{L_t(\Omega)}
 \le C(t)\|Q\|_{\B(L_t(\Omega))}\|f\|_{L_t(\Omega)}.
\]
Thus $B_t$ has a bounded extension from $L_t(\Omega)$ into $L_t(G)$.
We use the pairing $\langle f,g\rangle=\int f\overline g$ and
write $B_{s'}^*:L_s(G)\to L_s(\Omega)$ for the adjoint determined by
\[
 \langle f,B_{s'}^*g\rangle=\langle B_{s'}f,g\rangle
 \qquad(f\in L_{s'}(\Omega),\ g\in L_s(G)).
\]
The identification of $L_s$ with the dual of $L_{s'}$ under this
pairing is conjugate linear on each of the two groups. Thus
$B_{s'}^*$ is complex linear and $\|B_{s'}^*\|=\|B_{s'}\|$.
For $k\in\Z^{(\N)}$ and $\gamma\in\widehat G$ we have
\[
 \langle\chi_k,B_{s'}^*\chi_\gamma\rangle
 =\langle B_{s'}\chi_k,\chi_\gamma\rangle
 =\one_\Sigma(k)\one_{\{\Phi(k)=\gamma\}}.
\]
With our convention for the pairing, the left-hand side is
$\overline{\widehat{B_{s'}^*\chi_\gamma}(k)}$. The right-hand
side is real and vanishes for $k\notin\Sigma$, even if
$\Phi(k)\in\Phi(\Sigma)$. For $k\in\Sigma$, the injectivity of
$\Phi$ on $\F$ gives at most one solution of $\Phi(k)=\gamma$.
Thus uniqueness of Fourier coefficients yields
\[
 B_{s'}^*\chi_\gamma=
 \begin{cases}
  \chi_k,&\gamma=\Phi(k),\ k\in\Sigma,\\
  0,&\gamma\notin\Phi(\Sigma).
 \end{cases}
\]
If $k\in\Sigma$, this formula gives $B_{s'}^*\chi_{\Phi(k)}=\chi_k$.
If $k\notin\Sigma$, then $B_s\chi_k=0$, regardless of whether
$\Phi(k)$ belongs to $\Phi(\Sigma)$. Thus for $k\in\Z^{(\N)}$ and
$\gamma\in\widehat G$ we have
\begin{align*}
 B_{s'}^*B_s\chi_k
 &=\one_\Sigma(k)B_{s'}^*\chi_{\Phi(k)}
   =\one_\Sigma(k)\chi_k=Q\chi_k,\\
 B_sB_{s'}^*\chi_\gamma
 &=\one_{\Phi(\Sigma)}(\gamma)\chi_\gamma .
\end{align*}
Thus $B_{s'}^*B_s=Q$ by density, and $B_sB_{s'}^*$ is a bounded
extension of $\Pi_{\Phi(\Sigma)}$. In particular,
\begin{align*}
 \|\Pi_{\Phi(\Sigma)}\|_{\B(L_s(G))}
 &\le\|B_s\|\|B_{s'}^*\|=\|B_s\|\|B_{s'}\|\\
 &\le C(s)C(s')\|Q\|_{\B(L_s(\Omega))}\|Q\|_{\B(L_{s'}(\Omega))}.
\end{align*}
On trigonometric polynomials $B_sQ=UQ^2=UQ=B_s$, so $B_sQ=B_s$
on $L_s(\Omega)$ by continuity. It follows that
$\Pi_{\Phi(\Sigma)}B_s=B_sB_{s'}^*B_s=B_sQ=B_s$.
Also, for $g\in\ran \Pi_{\Phi(\Sigma)}$,
\[
 QB_{s'}^*g=B_{s'}^*B_sB_{s'}^*g=B_{s'}^*\Pi_{\Phi(\Sigma)}g
 =B_{s'}^*g .
\]
Thus $B_s$ maps $\ran Q$ into $\ran \Pi_{\Phi(\Sigma)}$, and
$B_{s'}^*$ maps $\ran \Pi_{\Phi(\Sigma)}$ into $\ran Q$. For
$f\in\ran Q$ and $g\in\ran \Pi_{\Phi(\Sigma)}$ we have
\[
 B_{s'}^*B_sf=Qf=f,\qquad B_sB_{s'}^*g=\Pi_{\Phi(\Sigma)}g=g.
\]
These restrictions are therefore inverse isomorphisms between
$L_s(\Omega;\Sigma)$ and $L_s(G;\Phi(\Sigma))$. This proves
\eqref{range} and \eqref{dualproj} over $\mathbb C$. For a real
multiplier $Q$ as in the statement, its complexification satisfies,
for $t=s,s'$ and real $u,v$,
\[
 \|Qu+\mathrm i Qv\|_t\le\|Q\|(\|u\|_t+\|v\|_t)
 \le2\|Q\|\|u+\mathrm i v\|_t .
\]
Since $\Sigma=-\Sigma$ and $\Phi(-k)=-\Phi(k)$, the formulas on
characters show that $B_s$ and $B_{s'}^*$ commute with conjugation.
Their restrictions to the real ranges are therefore still inverses.
Applying the preceding estimate for the complexification at $s$ and
$s'$ introduces a factor of at most four on the right of
\eqref{dualproj}. This proves both assertions over $\mathbb R$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
First observe that $\widehat G$ is infinite. Otherwise every
character would have finite order and hence finite image. Since the
characters separate points of $G$, this would force $G$ to be finite.
In either construction of Proposition~\ref{models}, $\Sigma(\{n\})$
is a countably infinite union of pairwise disjoint nonempty finite
sets. Each frequency in this union is nonzero in exactly two vertex
coordinates, both at level $n$. Hence these unions are pairwise
disjoint and avoid zero. They are symmetric because each $\Sigma_v$
is symmetric. The parameters $N_n,h_n,d_n,m_n$ and all the sets
$\Sigma_v$ are independent of $p$.

We distinguish two cases according to the exponent of $\widehat G$.
In each case we form $Y_p(A)$ using the sequences $(N_n)$ and
$(h_n)$ from the corresponding construction in
Proposition~\ref{models}. We shall choose the sets $\Lambda_n$
independently of $p$ and $s$ so that
\begin{equation}\label{realize}
 \sup_{A\subseteq\N}\|P_A\|_{\B(L_s(G))}<\infty\quad(1<s<\infty),
 \qquad X_A^p\simeq Y_p(A)\quad(A\subseteq\N,\ 2<p<\infty).
\end{equation}
 
Suppose first that $\widehat G$ has unbounded exponent. In the
first construction of Proposition~\ref{models}, enumerate the
circle coordinates by $j$. At each vertex of level $n$ put
$a_j=1$ for the $x$ coordinate and $a_j=(N_n-1)/2$ for the $y$
coordinate. Each $k\in\Sigma(\{n\})$ is the sum of two frequencies
supported on distinct vertices of level $n$. Their supports are
disjoint, so $|k_j|\le a_j$ for every $j$. Thus $\Sigma(\N)\subseteq\F$,
and we may use the same map $\Phi$ from Lemma~\ref{transfer} for
all $A\subseteq\N$. Set $\Lambda_n=\Phi(\Sigma(\{n\}))$. Then
\[
 \Lambda(A)=\bigcup_{n\in A}\Phi(\Sigma(\{n\}))
 =\Phi\Big(\bigcup_{n\in A}\Sigma(\{n\})\Big)=\Phi(\Sigma(A)).
\]
Since $\Phi$ is injective on $\F$ and $\Phi(0)=0$, the sets
$\Lambda_n$ are pairwise disjoint, countably infinite and do not
contain zero. They are symmetric because $\Phi(-k)=-\Phi(k)$.
For $1<s<\infty$ put $s'=s/(s-1)$. By Lemma~\ref{transfer},
\begin{align*}
 \sup_A\|P_A\|_{\B(L_s(G))}
 &\overset{\text{\eqref{dualproj}}}{\lesssim}_s
 \sup_A\|Q_A\|_{\B(L_s(\Omega))}
 \sup_A\|Q_A\|_{\B(L_{s'}(\Omega))}<\infty
\end{align*}
by Proposition~\ref{models}. For $p>2$, we have
\[
 X_A^p=L_p(G;\Phi(\Sigma(A)))
 \overset{\text{\eqref{range}}}{\simeq}
 L_p(\Omega;\Sigma(A))=\mathcal Y_p(A)\simeq Y_p(A),
\]
where the last isomorphism follows from Lemma~\ref{product}.
This proves \eqref{realize} in the first case.

Suppose now that $\Gamma=\widehat G$ has finite exponent $M$.
Since $\Gamma$ is infinite, some prime $q\mid M$ satisfies
\[
               |\Gamma[q]|=\infty,\qquad
               \Gamma[q]=\{\gamma\in\Gamma:q\gamma=0\}.
\]
Indeed, if $M$ annihilates an abelian group $\Gamma$ and
$\Gamma[q]$ is finite for every prime $q\mid M$, then $\Gamma$
is finite. To see this, assume that all these
subgroups are finite. We argue by induction on the number of prime
factors of $M$, counted with multiplicity. For $M=1$ the group is
trivial. Otherwise fix a prime $q\mid M$. The group $q\Gamma$ is
annihilated by $M/q$ and $(q\Gamma)[t]\subseteq\Gamma[t]$ for every
prime $t\mid M/q$. Thus $q\Gamma$ is finite by induction. Since the
map $\Gamma\to q\Gamma$ given by multiplication by $q$ has finite
kernel $\Gamma[q]$, $\Gamma$ is finite as well. This proves the
claim and gives the desired contradiction.

Fix such a prime $q$. Since $\Gamma[q]$ is a vector space over
$\mathbb F_q$ and the span of each finite subset is finite, we can
choose a linearly independent sequence $(\gamma_j)_{j\ge1}$ in
$\Gamma[q]$. Identify $\mathbb F_q$ additively with the $q$th
roots of unity by $a\mapsto\exp(2\pi\mathrm i a/q)$. Each
$\chi_{\gamma_j}$ then defines a continuous homomorphism
$\pi_j:G\to\mathbb F_q$. Put $H=(\Z/q\Z)^\N$ and
$\pi(x)=(\pi_j(x))_{j\ge1}$. For every finite $F\subseteq\N$ the
projection of $\pi(G)$ onto $\mathbb F_q^F$ is an additive subgroup.
Since $q$ is prime, scalar multiplication amounts to repeated
addition, so this subgroup is a linear subspace. If it were proper,
there would be coefficients $c_j\in\mathbb F_q$,
$j\in F$, not all zero, with $\sum_{j\in F}c_j\pi_j(x)=0$ for
every $x\in G$. Then $\chi_{\sum_{j\in F}c_j\gamma_j}=1$ on $G$,
contrary to linear independence. Thus $\pi(G)$ meets every nonempty
basic open set of $H$. Since $\pi(G)$ is compact, it equals $H$.
The product group in the second construction of Proposition~\ref{models}
has countably infinitely many scalar coordinates. Reindexing these
coordinates, we identify the group with $H$. Since $\pi$ is onto, the
dual map $\widehat\pi:\widehat H\to\widehat G$ is injective. Hence the
sets $\Lambda_n=\widehat\pi(\Sigma(\{n\}))$ are countably infinite,
symmetric, pairwise disjoint and do not contain zero. Fix $1<s<\infty$.
Since $\pi$ is onto, the image of Haar probability measure
under $\pi$ is translation invariant and hence is Haar
probability measure on $H$. It follows that $Jf=f\circ\pi$ defines
an isometry $J:L_s(H)\to L_s(G)$. Put $K=\ker\pi$. For a
trigonometric polynomial $g$ on $G$ define
\[
 Wg(x)=\int_K g(x+y)\,dy .
\]
Integration over $K$ with respect to Haar probability measure gives
\[
 \int_K\chi_\gamma(x+y)\,dy
 =\chi_\gamma(x)\int_K\chi_\gamma(y)\,dy
 =\begin{cases}
    \chi_\gamma(x),&\chi_\gamma|_K=1,\\
    0,&\text{otherwise}.
   \end{cases}
\]
The map $x+K\mapsto\pi(x)$ is a continuous bijection from the
compact group $G/K$ onto the Hausdorff group $H$, hence a
homeomorphism. If $\chi_\gamma$ is trivial on $K$, it induces a
continuous character on $G/K$ and thus has the form $\chi_\nu\circ\pi$
for a unique $\nu\in\widehat H$. It follows that $W$ maps
trigonometric polynomials into $\ran J$. By Jensen's inequality
and translation invariance of Haar measure,
\[
 \|Wg\|_s^s\le\int_K\int_G|g(x+y)|^s\,dx\,dy=\|g\|_s^s.
\]
The interchange of the two integrals is justified by continuity
of the integrand on $G\times K$, as in Section~\ref{sec:product}.
By density, $W$ extends to a contraction on $L_s(G)$ with range
contained in the closed subspace $\ran J$. Put $V=J^{-1}W$.
For $\nu\in\widehat H$, the character
$J\chi_\nu=\chi_{\widehat\pi(\nu)}$ is trivial on $K$, so
$WJ\chi_\nu=J\chi_\nu$. Hence $VJ=\Id_{L_s(H)}$ by density.
Moreover,
\[
 JQ_AV\chi_\gamma=
 \begin{cases}
 \one_{\Sigma(A)}(\nu)\chi_{\widehat\pi(\nu)},
                    &\gamma=\widehat\pi(\nu),\\
 0,                 &\gamma\notin\widehat\pi(\widehat H).
 \end{cases}
\]
By the definition of $\Lambda(A)$ this is
$\one_{\Lambda(A)}(\gamma)\chi_\gamma$. Consequently $P_A=JQ_AV$ and
\[
 \|P_A\|_{\B(L_s(G))}\le\|J\|\|Q_A\|\|V\|\le\|Q_A\|_{\B(L_s(H))}.
\]
These computations on characters were made over $\mathbb C$.
Since $J$ and $W$ commute with complex conjugation, so does $V$.
The symmetry of $\Sigma(A)$ implies that $Q_A$ also commutes
with conjugation. Restricting the identity $P_A=JQ_AV$ to real
functions gives the same factorization. Since $J$ is an isometry
and $V$ is contractive also on real functions, the estimate
$\|P_A\|\le\|Q_A\|$ holds with both norms taken over $\mathbb R$.
Taking $s=p>2$ gives $X_A^p\subseteq J\mathcal Y_p(A)$. Conversely, for
$f\in\mathcal Y_p(A)$ we have $P_AJf=JQ_AVJf=JQ_Af=Jf$.
Hence $X_A^p=J\mathcal Y_p(A)$, and \eqref{realize} follows from
Lemma~\ref{product} and Proposition~\ref{models}.

In either case \eqref{realize} gives \eqref{main:proj} for every
$1<s<\infty$. The sets $\Lambda_n$ were chosen independently of $s$.
For $p>2$ the spaces $Y_p(A)$ in \eqref{realize} are all formed
with the same sequences $(N_n)$ and $(h_n)$, which satisfy
\eqref{growth}. We may therefore apply Corollary~\ref{order} to
$Y_p(A)$ and $Y_p(B)$, proving \eqref{main:ord} and \eqref{main:iso}
in this range.

Finally, let $1<p<2$ and put $p'=p/(p-1)$. For $A\in\Ainf$
we now identify the dual of $X_A^p$. Here we use the bilinear
integral pairing, so that the map below is linear in $g$ over
either scalar field.
\begin{equation}\label{range-dual}
 X_A^{p'}\longrightarrow (X_A^p)^*,\qquad
 g\longmapsto\ell_g,\qquad \ell_g(f)=\int_G fg .
\end{equation}
If $f$ and $g$ are trigonometric polynomials, only finitely many
terms in the sums below are nonzero. Since $\Lambda(A)=-\Lambda(A)$,
we have
\begin{align*}
 \int_G f(P_Ag)
 &=\sum_{\gamma\in\Lambda(A)}\widehat f(-\gamma)\widehat g(\gamma)\\
 &=\sum_{\gamma\in\Lambda(A)}\widehat f(\gamma)\widehat g(-\gamma)
 =\int_G(P_Af)g .
\end{align*}
By \eqref{realize}, H\"older's inequality and density, the identity
holds for $f\in L_p(G)$ and $g\in L_{p'}(G)$. Let $g\in X_A^{p'}$.
Since $P_Ag=g$,
\begin{align*}
 \|\ell_g\|\le\|g\|_{p'}
 &=\sup_{\|f\|_p\le1}\Big|\int_G f(P_Ag)\Big|
 =\sup_{\|f\|_p\le1}\Big|\int_G(P_Af)g\Big|\\
 &=\sup_{\|f\|_p\le1}|\ell_g(P_Af)|
 \le\|P_A\|_{\B(L_p(G))}\|\ell_g\|.
\end{align*}
For surjectivity, extend $\ell\in(X_A^p)^*$ to $L_p(G)$ by the
Hahn--Banach theorem. By $L_p$ duality the extension has the form
$f\mapsto\int_G fh$ with $h\in L_{p'}(G)$. Over $\mathbb C$ we
have absorbed the conjugation into $h$. Thus for $f\in X_A^p$,
\[
 \ell(f)=\int_G fh=\int_G(P_Af)h=\int_G f(P_Ah)=\ell_{P_Ah}(f).
\]
Since $P_Ah\in X_A^{p'}$, the map in \eqref{range-dual} is onto
and, by the preceding norm estimates, is an isomorphism. Now let
$E$ and $F$ be reflexive Banach spaces. If $T:E\to F$ and $R:F\to E$
satisfy $RT=\Id_E$, then $R^*:E^*\to F^*$ and $T^*:F^*\to E^*$
satisfy $T^*R^*=\Id_{E^*}$. Conversely, if $E^*\comp F^*$, applying
the preceding implication to $E^*$ and $F^*$ yields $E^{**}\comp F^{**}$.
By reflexivity, $E\comp F$. The same argument applies to isomorphisms.
Since $X_A^p$ and $X_B^p$ are closed subspaces of the reflexive
space $L_p(G)$, they are reflexive. Applying \eqref{range-dual} and
the result at $p'>2$ gives
\begin{align*}
 X_A^p\comp X_B^p
 &\Longleftrightarrow (X_A^p)^*\comp (X_B^p)^*
 \Longleftrightarrow X_A^{p'}\comp X_B^{p'}
 \Longleftrightarrow A\subseteq^* B,\\
 X_A^p\simeq X_B^p
 &\Longleftrightarrow (X_A^p)^*\simeq (X_B^p)^*
 \Longleftrightarrow X_A^{p'}\simeq X_B^{p'}
 \Longleftrightarrow A=^* B.
\end{align*}
This completes the proof of Theorem~\ref{main}.
\end{proof}

\section{Embeddings, quotients, and closed operator ideals}\label{sec:ideals}

Let $G$ be an infinite compact abelian group. Throughout this
section we use the projections $(P_A)_{A\subseteq\N}$ constructed
in the proof of Theorem~\ref{main}. In particular, we shall use
the representation \eqref{realize} of their ranges for $p>2$.
Fix $1<p<\infty$, $p\ne2$, and write $X_A=X_A^p$. We use
$\hookrightarrow$ to denote an isomorphic embedding and
$\twoheadrightarrow$ to denote a bounded linear surjection.

Theorem~\ref{main} characterizes the pairs $A,B\in\Ainf$ for which
$X_A\comp X_B$. If $2<p<\infty$ and we do not require the range of the
embedding to be complemented, then $X_A$ embeds into $X_B$ for every
$A,B\in\Ainf$. For $1<p<2$ we obtain the corresponding result for quotients.

For $2<p<\infty$, Haydon, Odell, and Schlumprecht
\cite[Theorem~B]{HOS} proved that if a subspace of $L_p(0,1)$
does not embed into $\ell_p\oplus\ell_2$, then it contains a copy
of $\ell_p(\ell_2)$ complemented in $L_p(0,1)$. For the spaces
$X_A$, $A\in\Ainf$, we shall prove directly that
$\ell_p(\ell_2)\comp X_A$. When $p>2$, the matrix norm in
\eqref{ynorm} also gives an embedding of $X_A$ into
$\ell_p(\ell_2)$.

\begin{proposition}\label{ordinary}
Let $1<p<\infty$, $p\ne2$, and $A,B\in\Ainf$. Then
$\ell_p(\ell_2)\comp X_A$. Moreover,
\[
 \begin{aligned}
 X_A&\hookrightarrow\ell_p(\ell_2)\hookrightarrow X_B
                                           &&(2<p<\infty),\\
 X_B&\twoheadrightarrow\ell_p(\ell_2)\twoheadrightarrow X_A
                                           &&(1<p<2).
 \end{aligned}
\]
\end{proposition}
\begin{proof}
Suppose first that $p>2$. By \eqref{realize}, it suffices to prove the
assertions for the spaces $Y_p(A)$. It follows from \eqref{ynorm} that the map
\[
 z\longmapsto
 \left(z,\big((\delta_n z_{nuv})_v\big)_{n,u},
          \big((\delta_n z_{nuv})_u\big)_{n,v},
          (\delta_n^2 z_{nuv})_{n,u,v}\right)
\]
is a linear isometry into $\ell_p\oplus_\infty\ell_p(\ell_2)\oplus_\infty
\ell_p(\ell_2)\oplus_\infty\ell_2$. Indeed, the norms of the four
coordinates are exactly $\|z\|_p$, $\|b(z)\|_p$, $\|c(z)\|_p$ and
$H(z)$. Replacing their maximum by their $\ell_p$-norm changes
the norm by a factor of at most $4^{1/p}$. To embed the resulting
$\ell_p$-sum isometrically into $\ell_p(\ell_2)$, partition the
outer index set into four infinite sets. Use one scalar coordinate
in each block of the first set for $\ell_p$, the blocks of the next
two sets for the two copies of $\ell_p(\ell_2)$, and one block of
the last set for $\ell_2$. This gives $X_A\hookrightarrow\ell_p(\ell_2)$.

To show that $\ell_p(\ell_2)\comp Y_p(A)$, fix a row $u_n$ of
$\widetilde G_n$ for each $n\in A$. Extend its underlying $d_n$-tuple
to a tuple $b$ by appending $m_n-1$ larger integers in increasing order.
By \eqref{graph}, the first copy of $(b,t)$ is incident to $u_n$
for every $t\in\N$. Partition these columns into disjoint sets
$V_{nk}$, $k\in\N$, of cardinality $N_n$. For a finitely supported
array $a=(a_{nk})$ and $1/r=1/2-1/p$, put
\[
 z=\sum_{n\in A}\sum_{k\ge1} a_{nk}N_n^{-1/p}
                     \one_{\{(n,u_n)\}\times V_{nk}} .
\]
For $v\in V_{nk}$, $c(z)_{nv}=\delta_n N_n^{-1/p}|a_{nk}|$,
since the column has only one possible nonzero entry. Thus
\begin{align*}
 \|z\|_p^p&=\sum_{n,k}N_n N_n^{-1}|a_{nk}|^p=\|a\|_p^p,\\
 \|c(z)\|_p^p&=\sum_{n,k}\delta_n^p|a_{nk}|^p\le\|a\|_p^p .
\end{align*}
On the other hand, since $\delta_n^2 N_n^{1-2/p}=1$,
\[
 b(z)_{nu_n}^2=\delta_n^2\sum_k N_n^{1-2/p}|a_{nk}|^2
 =\|a_{n,\cdot}\|_2^2 .
\]
It follows that $\|b(z)\|_p=\|a\|_{\ell_p(A;\ell_2)}$.
Using H\"older's inequality with $1/2=1/r+1/p$, we get
\begin{align*}
 H(z)&=\Big(\sum_{n\in A}\delta_n^4\sum_v|z_{nu_nv}|^2\Big)^{1/2}
 =\Big(\sum_{n\in A}\delta_n^2 b(z)_{nu_n}^2\Big)^{1/2}\\
 &\le\Big(\sum_{n\in A}\delta_n^r\Big)^{1/r}
      \Big(\sum_{n\in A}\|a_{n,\cdot}\|_2^p\Big)^{1/p}
 =\Big(\sum_{n\in A}N_n^{-1}\Big)^{1/r}\|a\|_{\ell_p(A;\ell_2)} .
\end{align*}
Since $\|a\|_p\le\|a\|_{\ell_p(A;\ell_2)}$ and
$\sum_{n\ge1}N_n^{-1}\le\sum_{n\ge1}2^{-n}=1$, the row term
attains the maximum in \eqref{ynorm}. Thus $a\mapsto z$ extends
to an isometry from $\ell_p(A;\ell_2)$ into $Y_p(A)$.
For $x$ finitely supported define $P$ by
\[
 (Px)_{nu_nv}=\frac1{N_n}\sum_{w\in V_{nk}}x_{nu_nw}
       \quad(v\in V_{nk}),
\]
and let the remaining entries be zero. For $s=2,p$,
\[
 \sum_{v\in V_{nk}}|(Px)_{nu_nv}|^s
 =N_n\left|\frac1{N_n}\sum_{w\in V_{nk}}x_{nu_nw}\right|^s
 \le\sum_{w\in V_{nk}}|x_{nu_nw}|^s.
\]
Summing over $n,k$ with $s=p$, we obtain $\|Px\|_p\le\|x\|_p$.
Multiplying first by $\delta_n^p$ and then summing, we get
\[
 \|c(Px)\|_p^p\le\sum_{n,k}\sum_{v\in V_{nk}}\delta_n^p|x_{nu_nv}|^p
 \le\sum_{n,v}\delta_n^p\Big(\sum_u|x_{nuv}|^2\Big)^{p/2}=\|c(x)\|_p^p .
\]
Taking $s=2$ and summing in $k$ for fixed $n$, we have
$b(Px)_{nu_n}^2\le b(x)_{nu_n}^2$. Hence
\[
 \|b(Px)\|_p^p\le\sum_n b(x)_{nu_n}^p\le\|b(x)\|_p^p,\qquad
 H(Px)^2\le\sum_n\delta_n^2 b(x)_{nu_n}^2\le H(x)^2 .
\]
Thus $P$ extends to a contraction. Denote the isometry $a\mapsto z$
by $J$. For finitely supported $x$, $Px=Ja$ with
\[
 a_{nk}=N_n^{1/p-1}\sum_{w\in V_{nk}}x_{nu_nw}.
\]
Since $\ran J$ is closed, it follows by density that
$\ran P\subseteq\ran J$. For every finitely supported $a$, the
array $Ja$ is constant on each of the selected blocks and zero
elsewhere, so $PJa=Ja$. By density in $\ell_p(A;\ell_2)$ we have
$PJ=J$. Hence $\ran P=\ran J$ and $(J^{-1}P)J=\Id$. As $A$ is
countably infinite,
$\ell_p(A;\ell_2)$ is isometric to $\ell_p(\ell_2)$. It follows
from \eqref{realize} that $\ell_p(\ell_2)\comp X_A$. Applying
the same argument to $B$ and using the embedding obtained
above, we have $X_A\hookrightarrow\ell_p(\ell_2)\comp X_B$.

Now let $1<p<2$ and $p'=p/(p-1)$. Applying \eqref{range-dual}
and taking adjoints, we get
\[
 (X_A^{p'})^*\simeq (X_A^p)^{**}\simeq X_A^p,
\]
where the second isomorphism follows from reflexivity. By the case
$p'>2$, there exist $U:\ell_{p'}(\ell_2)\to X_A^{p'}$ and
$V:X_A^{p'}\to\ell_{p'}(\ell_2)$ with $VU=\Id_{\ell_{p'}(\ell_2)}$.
Hence $U^*V^*=\Id_{\ell_{p'}(\ell_2)^*}$. The dual of the
$\ell_{p'}$-sum is the $\ell_p$-sum of the duals. Using the
bilinear pairing $(x,y)\mapsto\sum_j x_j y_j$ to identify
$\ell_2^*$ linearly and isometrically with $\ell_2$ over either
scalar field, we obtain
\[
 \ell_p(\ell_2)\simeq\ell_{p'}(\ell_2)^*
 \comp (X_A^{p'})^*\simeq X_A^p .
\]
Let $J:E\to F$ be an isomorphic embedding. For each $e^*\in E^*$,
the functional $e^*J^{-1}$ on $J(E)$ has norm at most
$\|e^*\|\|J^{-1}\|$. By the Hahn--Banach theorem it extends to
some $f^*\in F^*$. Then $J^*f^*=e^*$, so $J^*$ is onto.
Apply this observation to the embeddings
$J:X_A^{p'}\to\ell_{p'}(\ell_2)$ and
$K:\ell_{p'}(\ell_2)\to X_B^{p'}$ obtained for $p'>2$.
Identifying $\ell_{p'}(\ell_2)^*$ with $\ell_p(\ell_2)$ as above
and using \eqref{range-dual} and reflexivity, we obtain
\[
 X_B^p\simeq(X_B^{p'})^*
 \overset{K^*}{\twoheadrightarrow}\ell_p(\ell_2)
 \overset{J^*}{\twoheadrightarrow}(X_A^{p'})^*\simeq X_A^p .
\]
\end{proof}

We now turn to the closed two-sided ideals generated by the
projections $P_A$. For $1<p<\infty$, $p\ne2$, Johnson and
Schechtman \cite[Theorem~4.1]{JS} proved that $\B(L_p[0,1])$ has
exactly $2^\cc$ closed two-sided ideals. See also
\cite[Corollary~10]{FSZ}. For every infinite compact abelian group
$G$, we obtain $2^\cc$ distinct proper closed two-sided ideals of
$\B(L_p(G))$ using only the projections $P_A$ as generators.

For $A\in\Ainf$, let $i_A:X_A\to L_p(G)$ be the inclusion and let
$\pi_A:L_p(G)\to X_A$ be given by $\pi_A f=P_Af$. Then
$i_A\pi_A=P_A$, $\pi_Ai_A=\Id_{X_A}$ and $\|\pi_A\|=\|P_A\|$.
For $\mathcal C\subseteq\Ainf$, denote by $\I(\mathcal C)$ the closed
two-sided ideal generated by $\{P_B:B\in\mathcal C\}$. Thus
\[
 \I(\mathcal C)=
 \overline{\spn\{S P_B T:B\in\mathcal C,\ S,T\in\B(L_p(G))\}}^{\|\cdot\|}.
\]

\begin{proposition}\label{ideals}
Let $1<p<\infty$, $p\ne2$, $A\in\Ainf$, and $\mathcal C\subseteq\Ainf$.
Then
\begin{equation}\label{finiteunion}
 P_A\in\I(\mathcal C)
 \quad\Longleftrightarrow\quad
 A\subseteq^*\bigcup_{B\in\mathcal F_0}B
 \quad\text{for some finite }\mathcal F_0\subseteq\mathcal C .
\end{equation}
In particular, for $A,B\in\Ainf$,
\[
 \I(\{A\})\subseteq\I(\{B\})\quad\Longleftrightarrow\quad A\subseteq^*B .
\]
\end{proposition}
\begin{proof}
Equip finite direct sums with the maximum norm. We first show that,
for every $B\in\Ainf$ and $k\in\N$,
\begin{equation}\label{powers}
                        X_B^{\oplus k}\comp X_B .
\end{equation}
Let $p>2$. Write $\N$ as the disjoint union of infinite sets
$H_1,\ldots,H_k$. For $1\le j\le k$ let $\rho_j$ be the increasing
bijection from $\N$ onto $H_j$. Apply $\rho_j$ coordinatewise to
each tuple. Since
\[
 W_{d_n}(\rho_j(a))=\{\rho_j(i):i\in W_{d_n}(a)\},
\]
the map $(i,(a,t))\mapsto(\rho_j(i),(\rho_j(a),t))$ preserves
incidence in $G_n$. For every $n\in B$, the induced map on the edges of
$\widetilde G_n$ is
\[
 ((i,\alpha),((a,t),\beta))
 \longmapsto
 ((\rho_j(i),\alpha),((\rho_j(a),t),\beta)).
\]
Let $J_j$ carry each entry to the corresponding image edge, with
all other entries set equal to zero. The row and column maps are
injective and preserve levels. Thus $J_j$ preserves all four terms
in \eqref{ynorm}. Define $D_j$ by restricting to the image edges
and reindexing by the inverse map. Coordinate restriction is
contractive, and reindexing on this image preserves the four norms.
Moreover, the images for distinct $j$ have disjoint row sets, since
the underlying tuples have positive length and the $H_j$ are
pairwise disjoint. Consequently,
$\|D_j\|\le1$ and $D_jJ_i=\one_{\{i=j\}}\Id_{Y_p(B)}$. Put
\[
 J(x_1,\ldots,x_k)=\sum_{i=1}^k J_ix_i,\qquad
 Dz=(D_1z,\ldots,D_kz).
\]
For $x=(x_i)_{i=1}^k\in Y_p(B)^{\oplus k}$, we have
\[
 (DJx)_j=\sum_{i=1}^kD_jJ_ix_i=x_j,\qquad
 \|Jx\|\le\sum_{i=1}^k\|x_i\|\le k\|x\|,\qquad \|D\|\le1 .
\]
Hence $Y_p(B)^{\oplus k}\comp Y_p(B)$, proving \eqref{powers}
for $p>2$ by \eqref{realize}. Now let $1<p<2$ and $p'=p/(p-1)$.
Apply the result just proved at $p'$ and take adjoints in the
factorization of the identity on $(X_B^{p'})^{\oplus k}$ through
$X_B^{p'}$. The dual of a finite sum with the maximum norm is the
$\ell_1$-sum of the duals. Thus, by \eqref{range-dual} and reflexivity,
\[
 (X_B^p)^{\oplus k}\simeq
 \Big(\bigoplus_{j=1}^k (X_B^{p'})^*\Big)_{\ell_1}
 =\big((X_B^{p'})^{\oplus k}\big)^*
 \comp (X_B^{p'})^*\simeq X_B^p,
\]
where the first isomorphism uses the equivalence of the maximum
and sum norms on a finite direct sum. Indeed,
$\max_j\|x_j\|\le\sum_j\|x_j\|\le k\max_j\|x_j\|$.
The equivalence constant may depend on $k$, since \eqref{powers}
is used only for a fixed finite sum.

Since $A$ is infinite, we may choose $\gamma\in\Lambda(A)$.
Then $P_A$ fixes the nonzero function $\Rea\chi_\gamma$ over
either scalar field, so $\|P_A\|\ge1$. If $\mathcal C=\varnothing$,
then $\I(\mathcal C)=\{0\}$ and the only possible union on the
right of \eqref{finiteunion} is empty. Thus both sides are false.
Assume henceforth that $\mathcal C\ne\varnothing$.

Suppose that $P_A\in\I(\mathcal C)$. By the definition of
$\I(\mathcal C)$, there exist $k\ge1$, sets $B_1,\ldots,B_k\in
\mathcal C$ (not necessarily distinct) and operators
$S_j,T_j\in\B(L_p(G))$ such that
\[
       \left\|P_A-\sum_{j=1}^k S_jP_{B_j}T_j\right\|<\|P_A\|^{-1}.
\]
We have absorbed the scalar coefficients into the $S_j$. Since
$\|P_A\|\ge1$, the zero operator cannot satisfy this strict
inequality. Let $Z=\bigoplus_{j=1}^k X_{B_j}$ and define
\[
 U:X_A\to Z,\quad Ux=(\pi_{B_j}T_ji_Ax)_j,\qquad
 V:Z\to X_A,\quad V(y_j)=\pi_A\sum_{j=1}^k S_ji_{B_j}y_j .
\]
In the maximum norm,
\[
 \|U\|\le\max_{1\le j\le k}\|P_{B_j}\|\|T_j\|,\qquad
 \|V\|\le\|P_A\|\sum_{j=1}^k\|S_j\|.
\]
Since $i_{B_j}\pi_{B_j}=P_{B_j}$ and $\pi_A P_A i_A=\Id_{X_A}$,
we have, for $x\in X_A$,
\begin{align*}
 \|(\Id_{X_A}-VU)x\|
 &=\left\|\pi_A\Big(P_A-\sum_{j=1}^k S_jP_{B_j}T_j\Big)i_Ax\right\|\\
 &\le\|P_A\|\left\|P_A-\sum_{j=1}^k S_jP_{B_j}T_j\right\|\|x\|.
\end{align*}
Taking the supremum over $\|x\|\le1$ and using the strict
approximation inequality gives $\|D_0\|<1$, where
$D_0=\Id_{X_A}-VU$. Hence $L=\sum_{m=0}^\infty D_0^m$ converges
in operator norm. Since
\[
 \Big(\sum_{m=0}^n D_0^m\Big)VU
 =\Big(\sum_{m=0}^n D_0^m\Big)(\Id_{X_A}-D_0)
 =\Id_{X_A}-D_0^{n+1}\longrightarrow\Id_{X_A},
\]
we have $(LV)U=\Id_{X_A}$ and hence $X_A\comp Z$.
Put $D=\bigcup_{j=1}^k B_j$. Since $k\ge1$ and each $B_j$ is
infinite, $D$ is infinite.
For every $j$, $\Lambda(B_j)\subseteq\Lambda(D)$ and therefore
$X_{B_j}\subseteq X_D$. Hence the coordinatewise inclusion
$J:Z\to X_D^{\oplus k}$ is an isometry. The map
$R:X_D^{\oplus k}\to Z$ given by
$R(y_1,\ldots,y_k)=(\pi_{B_j}i_Dy_j)_{j=1}^k$ satisfies
$\|R\|\le\max_j\|P_{B_j}\|$ and $RJ=\Id_Z$, since each $P_{B_j}$
fixes $X_{B_j}$. Hence $Z\comp X_D^{\oplus k}$. Combining this
with \eqref{powers} and using transitivity, we obtain
\[
 X_A\comp Z\comp X_D^{\oplus k}\comp X_D .
\]
Since $A$ and $D$ are both infinite, \eqref{main:ord} gives
$A\subseteq^*D$.

Conversely, suppose that $A\subseteq^*D$ for some
finite union $D=\bigcup_{j=1}^k B_j$ with
$B_1,\ldots,B_k\in\mathcal C$. Since $A$ is infinite, $D$ is
infinite and $k\ge1$. By definition,
$\Lambda(D)=\bigcup_{j=1}^k\Lambda(B_j)$. Thus, even if the $B_j$
overlap, we have for every $\gamma\in\widehat G$
\[
 \one_{\Lambda(D)}(\gamma)
 =1-\prod_{j=1}^k(1-\one_{\Lambda(B_j)}(\gamma)).
\]
It follows, first on trigonometric polynomials and then by density,
that
\[
 P_D=\Id-\prod_{j=1}^k(\Id-P_{B_j})
 =\sum_{\varnothing\ne F\subseteq\{1,\ldots,k\}}
       (-1)^{|F|+1}\prod_{j\in F}P_{B_j}.
\]
The projections commute, and each product in the sum contains a
generator of $\I(\mathcal C)$. Thus $P_D\in\I(\mathcal C)$.
By \eqref{main:ord}, there exist $T:X_A\to X_D$ and $R:X_D\to X_A$
such that $RT=\Id_{X_A}$. The operators $i_AR\pi_D$ and $i_DT\pi_A$
belong to $\B(L_p(G))$. Since $\pi_D P_D i_D=\Id_{X_D}$, we have
\[
 (i_AR\pi_D)P_D(i_DT\pi_A)
 =i_AR(\pi_D P_D i_D)T\pi_A
 =i_ART\pi_A=P_A .
\]
As $P_D\in\I(\mathcal C)$, this gives $P_A\in\I(\mathcal C)$,
proving \eqref{finiteunion}.
The last assertion follows by taking $\mathcal C=\{B\}$ and observing
that $\I(\{A\})\subseteq\I(\{B\})$ if and only if $P_A\in\I(\{B\})$.
\end{proof}

\begin{corollary}\label{idealcard}
For $1<p<\infty$, $p\ne2$, there is a family $\mathcal D\subseteq\Ainf$
of cardinality $\cc$ such that
\[
 \I(\mathcal C_1)\subseteq\I(\mathcal C_2)
   \quad\Longleftrightarrow\quad \mathcal C_1\subseteq\mathcal C_2
             \qquad(\mathcal C_1,\mathcal C_2\subseteq\mathcal D).
\]
In particular, $\B(L_p(G))$ contains $2^\cc$ distinct proper closed
two-sided ideals generated by families of translation-invariant
projections. Each nonzero ideal in this family contains a projection
whose range is isomorphic to $\ell_p(\ell_2)$.
\end{corollary}
\begin{proof}
Let $\mathcal D=\{A_\sigma:\sigma\in\{0,1\}^\N\}$ be the almost
disjoint family constructed in the proof of Corollary~\ref{cardinality}.
Fix $\mathcal C\subseteq\mathcal D$. If $A\in\mathcal D\setminus
\mathcal C$, then for every finite $\mathcal F_0\subseteq\mathcal C$,
\[
 \Big|A\cap\bigcup_{B\in\mathcal F_0}B\Big|
 \le\sum_{B\in\mathcal F_0}|A\cap B|<\infty .
\]
Since $A$ is infinite, $A\not\subseteq^*\bigcup_{B\in\mathcal F_0}B$.
By \eqref{finiteunion}, $P_A\notin\I(\mathcal C)$. If $A\in\mathcal C$,
then $P_A$ is one of the generators of $\I(\mathcal C)$. Thus
\begin{equation}\label{membership}
 P_A\in\I(\mathcal C)\quad\Longleftrightarrow\quad A\in\mathcal C
 \qquad(A\in\mathcal D).
\end{equation}
Suppose that $\I(\mathcal C_1)\subseteq\I(\mathcal C_2)$. If
$A\in\mathcal C_1$, then $P_A\in\I(\mathcal C_1)\subseteq\I(\mathcal
C_2)$ and hence $A\in\mathcal C_2$ by \eqref{membership}. The converse
follows from the definition of the ideal generated by a family of
operators. Since $|\mathcal D|=\cc$, we obtain $2^\cc$ distinct ideals.

For finite $\mathcal F_0\subseteq\mathcal D$, choose
$A\in\mathcal D\setminus\mathcal F_0$. Then
$A\setminus\bigcup_{B\in\mathcal F_0} B$ is infinite.
Thus no finite union of members of $\mathcal D$ contains all but
finitely many elements of $\N$. Applying \eqref{finiteunion} with
$A=\N$ gives $P_\N\notin\I(\mathcal D)$. Since $P_\N$ belongs to
$\B(L_p(G))$ and every ideal under consideration is contained in
$\I(\mathcal D)$, all these ideals are proper.

Finally, suppose that $\mathcal C\ne\varnothing$ and fix $B\in\mathcal C$.
By Proposition~\ref{ordinary} there are operators
$T:\ell_p(\ell_2)\to X_B$ and $R:X_B\to\ell_p(\ell_2)$ with $RT=\Id$.
Put $E=i_BTR\pi_B\in\B(L_p(G))$. Since $\pi_BP_B=\pi_B$ and
$P_B\in\I(\mathcal C)$, we have $E=EP_B\in\I(\mathcal C)$.
Moreover, $\pi_Bi_B=\Id_{X_B}$, so
\[
 E^2=i_BTR(\pi_Bi_B)TR\pi_B=i_BT(RT)R\pi_B=E .
\]
Clearly $\ran E\subseteq i_BT(\ell_p(\ell_2))$. Conversely,
$E(i_BTx)=i_BT(RT)x=i_BTx$ for every $x\in\ell_p(\ell_2)$.
Thus $\ran E=i_BT(\ell_p(\ell_2))\simeq\ell_p(\ell_2)$, since
$R\pi_B$ is a bounded left inverse of $i_BT$.
\end{proof}

\needspace{38\baselineskip}
\section*{AI Declaration}
During the preparation of this work, the authors used GPT-6 Astra to assist with language editing and the refinement of mathematical arguments. The authors take full responsibility for the content of this paper.

\end{document}